\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage[letterpaper,margin=1.15in]{geometry}
\usepackage{amssymb,mathtools}
\usepackage[all,cmtip]{xy}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black]{hyperref}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{maincorollary}[maintheorem]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{quoted}[theorem]{Quoted result}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\setlist[enumerate]{leftmargin=2.4em,topsep=3pt,itemsep=2pt}
\setlist[itemize]{leftmargin=2em,topsep=3pt,itemsep=2pt}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Zp}{\mathbb{Z}_p}
\newcommand{\Qp}{\mathbb{Q}_p}
\newcommand{\Fp}{\mathbb{F}_p}
\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cK}{\mathcal{K}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\Hhp}{\widehat{H}^{+}}
\newcommand{\gfun}{\mathsf{g}}
\newcommand{\Rbar}{\overline{R}}
\newcommand{\LL}{\mathbb{L}}              
\newcommand{\rel}{\mathfrak{r}}           
\newcommand{\vh}{\hat v}
\newcommand{\eps}{\varepsilon}
\newcommand{\vth}{\vartheta}
\newcommand{\tvth}{\tilde\vartheta}
\newcommand{\DD}{\mathfrak{D}}
\newcommand{\dd}{\mathfrak{d}}
\newcommand{\fa}{\mathfrak{a}}

\newcommand{\Hhat}{\widehat{H}}

\newcommand{\Gam}{\widehat{\Gamma}_p}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Fitt}{\operatorname{Fitt}}

\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\gr}{\operatorname{gr}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\pt}{\mathrm{pt}}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\hyp}[1]{\textup{(#1)}}

\newcommand{\Oq}{\mathcal{O}_q}
\newcommand{\Kq}{K_q}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\Fr}{\mathrm{Fr}}

\newcommand{\Gm}{\mathbb{G}_m}
\newcommand{\Af}{\mathbb{A}}
\newcommand{\Ql}{\mathbb{Q}_\ell}

\newcommand{\Eo}{\mathsf{E}}              

\expandafter\def\csname I@sec:intro\endcsname{1}
\expandafter\def\csname I@eq:intro-gamma\endcsname{1.1}
\expandafter\def\csname I@thm:A\endcsname{A}
\expandafter\def\csname I@thm:B\endcsname{B}
\expandafter\def\csname I@thm:C\endcsname{C}
\expandafter\def\csname I@ss:known\endcsname{1.4}
\expandafter\def\csname I@ss:not-proved\endcsname{1.5}
\expandafter\def\csname I@ss:ai\endcsname{1.7}
\expandafter\def\csname I@sec:conv\endcsname{2}
\expandafter\def\csname I@ss:padic\endcsname{2.1}
\expandafter\def\csname I@lem:dwork-bound\endcsname{2.1}
\expandafter\def\csname I@eq:kappa\endcsname{2.1}
\expandafter\def\csname I@q:gamma\endcsname{2.2}
\expandafter\def\csname I@eq:zetap\endcsname{2.2}
\expandafter\def\csname I@ss:polytope\endcsname{2.2}
\expandafter\def\csname I@eq:f\endcsname{2.3}
\expandafter\def\csname I@hyp:U\endcsname{2.3}
\expandafter\def\csname I@rem:U-restrictive\endcsname{2.4}
\expandafter\def\csname I@ss:relations\endcsname{2.3}
\expandafter\def\csname I@eq:rel\endcsname{2.4}
\expandafter\def\csname I@def:admissible\endcsname{2.5}
\expandafter\def\csname I@eq:nu\endcsname{2.5}
\expandafter\def\csname I@eq:z\endcsname{2.6}
\expandafter\def\csname I@ss:R\endcsname{2.4}
\expandafter\def\csname I@eq:R\endcsname{2.7}
\expandafter\def\csname I@eq:niNk\endcsname{2.8}
\expandafter\def\csname I@ss:quoted\endcsname{2.5}
\expandafter\def\csname I@q:CM\endcsname{2.6}
\expandafter\def\csname I@q:hsop\endcsname{2.7}
\expandafter\def\csname I@q:fitting\endcsname{2.8}
\expandafter\def\csname I@sec:ring\endcsname{3}
\expandafter\def\csname I@lem:rho\endcsname{3.1}
\expandafter\def\csname I@lem:psi\endcsname{3.2}
\expandafter\def\csname I@eq:rsi\endcsname{3.1}
\expandafter\def\csname I@lem:U3\endcsname{3.3}
\expandafter\def\csname I@lem:rel\endcsname{3.4}
\expandafter\def\csname I@lem:boundary\endcsname{3.5}
\expandafter\def\csname I@lem:open-cone\endcsname{3.7}
\expandafter\def\csname I@thm:T1\endcsname{3.8}
\expandafter\def\csname I@rem:skew\endcsname{3.9}
\expandafter\def\csname I@lem:cocycle\endcsname{3.10}
\expandafter\def\csname I@def:SB\endcsname{3.11}
\expandafter\def\csname I@thm:SB\endcsname{3.12}
\expandafter\def\csname I@ss:operators\endcsname{3.3}
\expandafter\def\csname I@def:H\endcsname{3.13}
\expandafter\def\csname I@lem:R1\endcsname{3.14}
\expandafter\def\csname I@lem:koszul\endcsname{3.15}
\expandafter\def\csname I@lem:lift\endcsname{3.16}
\expandafter\def\csname I@thm:T2a\endcsname{3.17}
\expandafter\def\csname I@thm:T2b\endcsname{3.18}
\expandafter\def\csname I@def:bases\endcsname{3.19}
\expandafter\def\csname I@cor:B0\endcsname{3.20}
\expandafter\def\csname I@thm:T3\endcsname{3.22}
\expandafter\def\csname I@rem:shifted\endcsname{3.23}
\expandafter\def\csname I@ss:connection\endcsname{3.6}
\expandafter\def\csname I@eq:DD\endcsname{3.2}
\expandafter\def\csname I@lem:conn\endcsname{3.24}
\expandafter\def\csname I@lem:falling\endcsname{3.25}
\expandafter\def\csname I@eq:box\endcsname{3.3}
\expandafter\def\csname I@thm:T4\endcsname{3.26}
\expandafter\def\csname I@eq:eu\endcsname{3.4}
\expandafter\def\csname I@ss:ring-examples\endcsname{3.8}
\expandafter\def\csname I@sec:dwork\endcsname{4}
\expandafter\def\csname I@eq:Lbc\endcsname{4.1}
\expandafter\def\csname I@ss:twist\endcsname{4.2}
\expandafter\def\csname I@lem:twist\endcsname{4.1}
\expandafter\def\csname I@eq:phi-pull\endcsname{4.2}
\expandafter\def\csname I@eq:DDphi-comm\endcsname{4.3}
\expandafter\def\csname I@eq:pullback-conn\endcsname{4.4}
\expandafter\def\csname I@eq:F\endcsname{4.5}
\expandafter\def\csname I@prop:estimates\endcsname{4.2}
\expandafter\def\csname I@eq:alpha-est\endcsname{4.6}
\expandafter\def\csname I@eq:alpha-em\endcsname{4.7}
\expandafter\def\csname I@prop:commute\endcsname{4.3}
\expandafter\def\csname I@rem:points-noconn\endcsname{4.4}
\expandafter\def\csname I@ss:comparison\endcsname{4.4}
\expandafter\def\csname I@lem:splitting\endcsname{4.5}
\expandafter\def\csname I@eq:splitting\endcsname{4.8}
\expandafter\def\csname I@eq:reduce\endcsname{4.9}
\expandafter\def\csname I@eq:gain\endcsname{4.10}
\expandafter\def\csname I@lem:koszul-est\endcsname{4.6}
\expandafter\def\csname I@thm:T5\endcsname{4.7}
\expandafter\def\csname I@eq:H-as-L\endcsname{4.11}
\expandafter\def\csname I@thm:T6\endcsname{4.8}
\expandafter\def\csname I@eq:alpha0-em\endcsname{4.12}
\expandafter\def\csname I@prop:alpha0-tri\endcsname{4.9}
\expandafter\def\csname I@lem:ode-unit\endcsname{4.10}
\expandafter\def\csname I@thm:det\endcsname{4.11}
\expandafter\def\csname I@sec:constant\endcsname{5}
\expandafter\def\csname I@eq:G\endcsname{5.1}
\expandafter\def\csname I@lem:G\endcsname{5.1}
\expandafter\def\csname I@prop:G-gamma\endcsname{5.2}
\expandafter\def\csname I@eq:alpha01\endcsname{5.2}
\expandafter\def\csname I@prop:alpha01\endcsname{5.3}
\expandafter\def\csname I@eq:tj\endcsname{5.3}
\expandafter\def\csname I@def:Gam\endcsname{5.4}
\expandafter\def\csname I@thm:T7\endcsname{5.5}
\expandafter\def\csname I@rem:conventions-gamma\endcsname{5.6}
\expandafter\def\csname I@sec:interior\endcsname{6}
\expandafter\def\csname I@prop:frame\endcsname{6.1}
\expandafter\def\csname I@eq:T\endcsname{6.1}
\expandafter\def\csname I@prop:I\endcsname{6.2}
\expandafter\def\csname I@eq:box-J\endcsname{6.2}
\expandafter\def\csname I@eq:rec\endcsname{6.3}
\expandafter\def\csname I@eq:y\endcsname{6.4}
\expandafter\def\csname I@prop:solutions\endcsname{6.3}
\expandafter\def\csname I@prop:rigid\endcsname{6.4}
\expandafter\def\csname I@eq:alpha-frame\endcsname{6.5}
\expandafter\def\csname I@ss:interior\endcsname{6.2}
\expandafter\def\csname I@eq:Hplus\endcsname{6.6}
\expandafter\def\csname I@prop:Hplus-gen\endcsname{6.5}
\expandafter\def\csname I@prop:Tinv-omega\endcsname{6.6}
\expandafter\def\csname I@eq:Iplus-coeff\endcsname{6.7}
\expandafter\def\csname I@prop:Hhp\endcsname{6.7}
\expandafter\def\csname I@lem:fitting-diff\endcsname{6.8}
\expandafter\def\csname I@lem:diff-ideal\endcsname{6.9}
\expandafter\def\csname I@thm:summand\endcsname{6.10}
\expandafter\def\csname I@rem:P\endcsname{6.11}
\expandafter\def\csname I@ss:main\endcsname{6.3}
\expandafter\def\csname I@eq:Tplus\endcsname{6.8}
\expandafter\def\csname I@eq:Iplus\endcsname{6.9}
\expandafter\def\csname I@eq:period\endcsname{6.10}
\expandafter\def\csname I@thm:main\endcsname{6.12}
\expandafter\def\csname I@eq:main\endcsname{6.11}
\expandafter\def\csname I@rem:per-basis\endcsname{6.13}
\expandafter\def\csname I@lem:Rn\endcsname{6.14}
\expandafter\def\csname I@prop:convergence\endcsname{6.15}
\expandafter\def\csname I@eq:growth\endcsname{6.12}
\expandafter\def\csname I@sec:threefolds\endcsname{7}
\expandafter\def\csname I@ss:chern\endcsname{7.1}
\expandafter\def\csname I@q:toric\endcsname{7.1}
\expandafter\def\csname I@prop:chern\endcsname{7.2}
\expandafter\def\csname I@eq:chi\endcsname{7.1}
\expandafter\def\csname I@cor:threefold\endcsname{7.3}
\expandafter\def\csname I@eq:U0\endcsname{7.2}
\expandafter\def\csname I@eq:Uz\endcsname{7.3}
\expandafter\def\csname I@ss:dictionary\endcsname{7.3}
\expandafter\def\csname I@rem:lift\endcsname{7.4}
\expandafter\def\csname I@ss:examples\endcsname{7.4}
\expandafter\def\csname I@tab:examples\endcsname{1}
\expandafter\def\csname I@sec:points\endcsname{8}
\expandafter\def\csname I@q:initial\endcsname{8.1}
\expandafter\def\csname I@prop:dd\endcsname{8.2}
\expandafter\def\csname I@def:nondeg\endcsname{8.3}
\expandafter\def\csname I@lem:abar\endcsname{8.4}
\expandafter\def\csname I@lem:orbits\endcsname{8.5}
\expandafter\def\csname I@prop:nondeg\endcsname{8.6}
\expandafter\def\csname I@lem:faces-smooth\endcsname{8.8}
\expandafter\def\csname I@prop:Bh\endcsname{8.9}
\expandafter\def\csname I@eq:alpha-a\endcsname{8.1}
\expandafter\def\csname I@ss:banach\endcsname{8.4}
\expandafter\def\csname I@eq:inclusions\endcsname{8.2}
\expandafter\def\csname I@lem:banach\endcsname{8.10}
\expandafter\def\csname I@q:serre\endcsname{8.11}
\expandafter\def\csname I@lem:alpha-banach\endcsname{8.12}
\expandafter\def\csname I@q:splitting\endcsname{8.13}
\expandafter\def\csname I@eq:char-sum\endcsname{8.3}
\expandafter\def\csname I@lem:monomial-model\endcsname{8.14}
\expandafter\def\csname I@prop:trace\endcsname{8.15}
\expandafter\def\csname I@thm:trace\endcsname{8.16}
\expandafter\def\csname I@ss:interior-module\endcsname{8.6}
\expandafter\def\csname I@prop:interior-module\endcsname{8.17}
\expandafter\def\csname I@lem:face-traces\endcsname{8.18}
\expandafter\def\csname I@thm:trace-interior\endcsname{8.19}
\expandafter\def\csname I@eq:Ups-closed\endcsname{8.4}
\expandafter\def\csname I@sec:continuation\endcsname{9}
\expandafter\def\csname I@q:affinoid\endcsname{9.1}
\expandafter\def\csname I@lem:Ah\endcsname{9.2}
\expandafter\def\csname I@lem:off-hyperplanes\endcsname{9.3}
\expandafter\def\csname I@prop:key\endcsname{9.4}
\expandafter\def\csname I@cor:key\endcsname{9.5}
\expandafter\def\csname I@thm:Hh\endcsname{9.6}
\expandafter\def\csname I@thm:points\endcsname{9.7}
\expandafter\def\csname I@lem:frames\endcsname{9.8}
\expandafter\def\csname I@thm:Uplus\endcsname{9.9}
\expandafter\def\csname I@eq:Uplus\endcsname{9.1}
\expandafter\def\csname I@eq:product\endcsname{9.2}
\expandafter\def\csname I@rem:wronskian\endcsname{9.10}
\expandafter\def\csname I@rem:apparent\endcsname{9.11}
\expandafter\def\csname I@ss:g-examples\endcsname{9.4}
\expandafter\def\csname I@eq:octic-h\endcsname{9.3}
\expandafter\def\csname I@lem:octic-frame\endcsname{9.12}
\expandafter\def\csname I@eq:oct1\endcsname{9.4}
\expandafter\def\csname I@eq:oct2\endcsname{9.5}
\expandafter\def\csname I@sec:zeta\endcsname{10}
\expandafter\def\csname I@ss:quoted-ext\endcsname{10.1}
\expandafter\def\csname I@q:ladic\endcsname{10.1}
\expandafter\def\csname I@q:char0\endcsname{10.2}
\expandafter\def\csname I@prop:closure\endcsname{10.3}
\expandafter\def\csname I@prop:exact\endcsname{10.4}
\expandafter\def\csname I@eq:exact-seq\endcsname{10.1}
\expandafter\def\csname I@thm:cohom\endcsname{10.5}
\expandafter\def\csname I@lem:weight-ss\endcsname{10.6}
\expandafter\def\csname I@lem:euler-cones\endcsname{10.7}
\expandafter\def\csname I@prop:open-trace\endcsname{10.8}
\expandafter\def\csname I@thm:duality\endcsname{10.9}
\expandafter\def\csname I@thm:purity\endcsname{10.10}
\expandafter\def\csname I@lem:genus\endcsname{10.11}
\expandafter\def\csname I@ss:cy3\endcsname{10.6}
\expandafter\def\csname I@prop:mpcp\endcsname{10.12}
\expandafter\def\csname I@prop:Xhat\endcsname{10.13}
\expandafter\def\csname I@eq:H1-inj\endcsname{10.2}
\expandafter\def\csname I@lem:surfaces\endcsname{10.14}
\expandafter\def\csname I@lem:Rbar1\endcsname{10.15}
\expandafter\def\csname I@thm:fourfold\endcsname{10.16}
\expandafter\def\csname I@ss:alln\endcsname{10.7}
\expandafter\def\csname I@q:hodge\endcsname{10.17}
\expandafter\def\csname I@thm:alln\endcsname{10.18}
\expandafter\def\csname I@lem:specialise\endcsname{10.19}
\expandafter\def\csname I@lem:hodge-split\endcsname{10.20}
\expandafter\def\csname I@lem:rho-bound\endcsname{10.21}
\expandafter\def\csname I@eq:van\endcsname{10.3}
\expandafter\def\csname I@lem:graded-filtered\endcsname{10.22}
\expandafter\def\csname I@cor:complex-weight\endcsname{10.23}
\expandafter\def\csname I@thm:zeta\endcsname{10.24}
\expandafter\def\csname I@ss:zeta-examples\endcsname{10.9}
\expandafter\def\csname I@eq:octic-count\endcsname{10.4}
\expandafter\def\csname I@eq:K3\endcsname{10.5}
\expandafter\def\csname I@sec:computed\endcsname{11}
\expandafter\def\csname I@tab:external\endcsname{2}
\expandafter\def\csname I@sec:open\endcsname{12}

\newcommand{\I}[1]{\ifcsname I@#1\endcsname\textup{I.\csname I@#1\endcsname}\else\textbf{I.??#1}\errmessage{unknown label #1}\fi}
\newcommand{\Ieq}[1]{\textup{(}\I{#1}\textup{)}}

\newcommand{\Ap}{A_{h'}}                       
\newcommand{\Bp}{B_{h'}}
\newcommand{\Ab}{A_h^{\flat}}                  
\newcommand{\Ad}{A_h^{\dagger}}                

\newcommand{\OS}{\mathcal{O}_S}
\newcommand{\DS}{\mathcal{D}_S}
\newcommand{\cD}{\mathcal{P}}
\newcommand{\Lf}{\mathsf{L}}                   
\newcommand{\La}{\mathsf{L}^{\mathrm{an}}}     
\newcommand{\Tl}{\mathsf{T}}                   
\newcommand{\cE}{\mathcal{E}}                  
\newcommand{\cEp}{\mathcal{E}^{+}}             
\newcommand{\cEb}{\mathcal{E}^{\partial}}      
\newcommand{\cX}{\mathcal{X}}
\newcommand{\cZ}{\mathcal{Z}}
\newcommand{\cDD}{\mathcal{D}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\rig}{\mathrm{rig}}
\newcommand{\End}{\operatorname{End}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\ad}{\operatorname{ad}}

\newcommand{\dlog}{d\log}
\newcommand{\hw}{\mathsf{hw}}
\newcommand{\Frf}{\mathsf{F}}                  
\newcommand{\Gin}{\mathsf{G}}                  
\newcommand{\Tg}{\mathfrak{T}}                 

\newcommand{\HH}{\mathcal{H}}                  

\newcommand{\qq}{\mathsf{q}}                    

\title[The Frobenius of toric Calabi--Yau threefold families]{The Frobenius structure of toric Calabi--Yau threefold families and the constant $\chi\,\zeta_p(3)$}
\author{Joshua Crisafi}
\thanks{The statements and proofs in this paper were produced with Claude, an AI system made by Anthropic, and checked by Claude. GPT-6.3 Astra, an AI model of OpenAI, reviewed an earlier write-up of the proofs of Theorems~\ref{g:thm:D}, \ref{g:thm:E} and~\ref{g:thm:F} in two reports and recommended a revision, which was made by Claude; of the present text it has reviewed only Lemma~\ref{g:lem:rig}, before the last changes (see the end of Section~1). No human expert has verified the paper.}
\date{January 2027}
\hypersetup{pdftitle={The Frobenius structure of toric Calabi-Yau threefold families and the constant chi zeta_p(3)}, pdfauthor={Joshua Crisafi}}

\begin{document}

\begin{abstract}
Candelas, de la Ossa and van Straten conjectured a formula for the inverse Frobenius on the third cohomology of a family of Calabi--Yau threefolds: normalised as $p^3F^{-1}$, where $F$ is the pull-back by Frobenius, it has in the basis given by the Frobenius method at a point of maximal degeneration the constant matrix $\Lambda\,(1+\chi\,\zeta_p(3)\,\mathrm{pt})$, where $\Lambda=\operatorname{diag}(1,p,p^2,p^3)$ for one parameter and $\chi$ is the Euler number of the mirror. In a previous paper we proved this formula for Dwork's operator on the interior part of the Dwork cohomology of the mirror families of anticanonical hypersurfaces in smooth crepant resolutions of toric Fano varieties, for any number of parameters and every odd prime $p$. That paper compared Dwork's operator with the cohomology of the fibres only through characteristic polynomials. Here we show that Dwork's operator, divided by $p$, is the inverse Frobenius on a part of $H^3$. We construct a horizontal isomorphism between the interior part of Dwork's cohomology and the toric part of the relative $H^3$ of the family of compact threefolds, and prove that it carries Dwork's operator, divided by $p$, to $p^3F^{-1}$ for the Frobenius $F$ of relative rigid cohomology. So the formula of the conjecture holds for the inverse Frobenius $p^3F^{-1}$ on the toric part of the relative rigid cohomology, and of the crystalline cohomology of the fibres. The toric part is all of $H^3$ in many cases, for instance for the mirror quintic and for the mirror octic with two parameters. The proof uses a uniqueness theorem: over rings of analytic functions that see both the degenerate point and the Teichm\"uller points, the Frobenius structure is unique up to a constant factor. The constant factor is then found from traces modulo $p$. We also extend the computation of the constant for Dwork's operator to all reflexive polytopes of dimension $4$, with a finite set of primes excluded for each. The results depend on the previous paper.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{g:sec:intro}

\subsection{The question}
Let $p$ be an odd prime. Consider a family of Calabi--Yau threefolds with parameters $z=(z_1,\dots,z_r)$ near a point $z=0$ of maximal degeneration. The Frobenius on the cohomology of the fibres, for the lift $\phi(z_k)=z_k^p$, is a horizontal map between the Picard--Fuchs system and its pull-back. If it extends to a punctured neighbourhood of $z=0$, its matrix in the basis of solutions given by the Frobenius method is therefore constant. Candelas, de la Ossa and van Straten \cite{CdOvS} conjectured for one parameter what this constant is, and Candelas, de la Ossa and Kuusela \cite{CdOK} found the same form for several parameters in all the examples that they computed. For the inverse Frobenius it should be
\begin{equation}\label{g:eq:conj}
  U(0)=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr),
\end{equation}
where $\Lambda$ multiplies the classes of degree $d$ in the cohomology of the mirror $X$ by $p^d$, $\pt$ is the class of a point, and $\chi$ is the Euler number of $X$. In this paper \emph{the inverse Frobenius} on $H^3$ is always $p^3F^{-1}$, where $F$ is the pull-back by Frobenius. Like $F$, it multiplies the cup product by $p^3$. On a smooth fibre over $\Fq$, $q=p^a$, the composite of its $a$ steps is $q^3\Phi_q^{-1}$, where $\Phi_q$ is the Frobenius over $\Fq$, and by Poincar\'e duality the characteristic polynomial of this composite is the numerator of the zeta function. In \cite{CdOvS,CdOK} the factor $p^3$ is not written, but the formulas there, and in particular \eqref{g:eq:conj}, are those for $p^3F^{-1}$ and not those for $F^{-1}$ (Section~\ref{g:ss:dictionary}). Formula \eqref{g:eq:conj} is the basis of an efficient method for the computation of zeta functions.

In \cite{Cr1}, which we call Part~I, the formula was proved for Dwork's operator. To a reflexive polytope $\Delta$ of dimension $n$ with a regular unimodular triangulation $\cT$ one attaches the family $f=\sum_ia_ix^{v_i}$, where the $v_i$ are the lattice points of $\Delta$, with the coordinates $z_k=a^{\ell^{(k)}}$ for a suitable basis of the lattice of relations. Dwork's exponential module on the cone over $\Delta$ has an interior part $H^+$, generated by the class $\omega$ of the holomorphic form, and Dwork's operator $\alpha\colon H^+\to\phi^*H^+$. Theorem~A and Corollary~B of Part~I say that $p^{-1}\alpha$ is \eqref{g:eq:conj} in the frame of the Frobenius method if $n=4$, and give the analogous formula for every $n$. By Theorem~C there, the values of $p^{-1}\alpha$ at the Teichm\"uller points give the correct factor of the zeta function of each non-degenerate fibre. But this was proved by counting points, for one fibre at a time. It was left open whether $p^{-1}\alpha$ is the inverse Frobenius on the cohomology of the fibres, and whether the constant is determined by the differential equation at all (Section~\I{sec:open}, questions 1 and 2, and Section~\I{ss:not-proved}(a), (b)). For $n=4$ we answer the first question for the toric part of $H^3$ of a family of compact threefolds, and we answer the second one for all $n\ge2$. It remains open whether the extension to $z=0$ is a logarithmic structure of geometric origin (Section~\ref{g:sec:open}, question~6).

\subsection{Results}
Let $\Delta$ be a reflexive polytope of dimension $n$ and $\cT$ a regular unimodular triangulation as in Hypothesis~\hyp{U} of Part~I: all lattice points of $\Delta$ are vertices of $\cT$, and all maximal simplices contain $0$. We fix an admissible basis of the lattice of relations. Let $\pi^{p-1}=-p$, $K=\Qp(\pi)$, and let $\phi$ be the lift of Frobenius with $\phi(z_k)=z_k^p$. Let $h\in\Z[z]$ be an element of the ideal $\dd$ of Part~I with $p\nmid h(0)$. If $h\ne0$ and all $z_k\neq0$, then $f$ is non-degenerate, and every non-degenerate fibre over a finite field, with non-zero coordinates, is covered by such an $h$ (Proposition~\I{prop:Bh}(d)). Let $A_h$ be the ring of analytic functions on $\{|z_k|\le1,\ |h|=1\}$ over $K$. By Part~I there are a projective $A_h$-module $H_h^+$ with connection and an isomorphism $\alpha\colon H_h^+\to\phi^*H_h^+$. In Section~\ref{g:ss:Ab} we define a ring $\Ab$ of functions on $\{|z_k|=1,\,|h|=1\}$ that extend a little towards $z_k=0$. It contains $A_h$ and the dagger algebra $\Ad$ of the smooth affine scheme $U_h=\Spec\Zp[\pi][z^{\pm1},1/h]$.

\begin{maintheorem}[Theorem~\ref{g:thm:unique}]\label{g:thm:D}
Let $n\ge2$ and $p$ odd, and let $\mathsf S$ be $A_h$, its field of fractions, or $\Ab$. Every horizontal $\mathsf S$-linear map $H_h^+\otimes\mathsf S\to\phi^*H_h^+\otimes\mathsf S$ is $c\,p^{-1}\alpha$ with a constant $c\in K$. Every horizontal endomorphism of $H_h^+\otimes\mathsf S$ is the multiplication by a constant.
\end{maintheorem}

Over $\Zp[[z]]\otimes K$ this is false in general. For the family of cubic curves, $n=2$, Part~I gives other horizontal maps (Section~\ref{g:ss:cubic}). For $n=4$ and every $\Delta$, $\cT$ there are horizontal isomorphisms over $\Zp[[z]]\otimes K$ with the constant $\Lambda(1+c\,\pt)$ for every $c\in K$ (Proposition~\ref{g:prop:bounded}). So the differential equation and the boundedness of the coefficients at $z=0$ do not determine the coefficient $\chi\,\zeta_p(3)$. This phenomenon was known from computations and for quantum connections (Section~\ref{g:ss:known}); we prove it for these families. Section~\I{ss:not-proved}(b) left open whether this happens for $n=4$; the proposition shows that it does. The continuation to the Teichm\"uller points determines the matrix up to a scalar factor.

From now on let $n=4$. The fibres of $\{f=0\}$ in the torus have a natural compactification. In Section~\ref{g:sec:family} we construct a smooth projective family $\cX\to\Spec\Z[z^{\pm1},1/h]$ of Calabi--Yau threefolds that contains the family $\cZ=\{f=0\}$ of affine hypersurfaces as the complement of a relative divisor $\bigcup_u\cDD_u$ with normal crossings. Its fibre at $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\neq0$ is the threefold $\hat X_{\bar z}$ of Part~I. Let $S=\Spec\OS$, $\OS=K[z^{\pm1},1/h]$, and let
\[
  \cEp:=\bigcap_u\ker\bigl(H^3_\dR(\cX/S)\to H^3_\dR(\cDD_u/S)\bigr),\qquad\cEb:=\ker\bigl(H^3_\dR(\cX/S)\to H^3_\dR(\cZ/S)\bigr)
\]
be the \emph{toric part} and the \emph{boundary part}. Let $\Omega$ be the residue of $\frac1f\frac{dx_1\cdots dx_4}{x_1\cdots x_4}$, normalised by $a_0=1$; it is a generator of the relative $3$-forms of $\cX$. Finally let $\Frf\colon\phi^*H^3_\dR(\cX/S)\otimes\Ad\to H^3_\dR(\cX/S)\otimes\Ad$ be the Frobenius of the relative rigid cohomology of the family.

\begin{maintheorem}[Propositions~\ref{g:prop:split} and~\ref{g:prop:Fstable}, Theorems~\ref{g:thm:ident} and~\ref{g:thm:compare}]\label{g:thm:E}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, and let $p$ be odd.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H^3_\dR(\cX/S)=\cEb\oplus\cEp$, orthogonal for the cup product and stable under $\nabla$ and, over $\Ad$, under $\Frf$. The rank of $\cEb$ is $2\sum_\Theta l^*(\Theta)\,l^*(\Theta^*)$, where $\Theta$ runs over the $2$-faces of $\Delta$, $\Theta^*$ is the dual edge, and $l^*$ is the number of lattice points in the relative interior.
\item There is a unique horizontal map $j\colon H^+_S\to H^3_\dR(\cX/S)$ with $j(\omega)=-\Omega$, where $H_S^+$ is the natural model of $H_h^+$ over $\OS$. It is an isomorphism onto $\cEp$.
\item Over $\Ab$ we have $p^3\,\Frf^{-1}\circ j=(\phi^*j)\circ p^{-1}\alpha$ on $H^+$.
\end{enumerate}
\end{maintheorem}

So Dwork's operator, divided by $p$, \emph{is} the inverse Frobenius $p^3\Frf^{-1}$ on the toric part. With Part~I we obtain the constant. Let $T^+$ be the frame of $H^+$ given by the Frobenius method, and $\Tg:=j\circ T^+$. This is the frame of $\cEp$ near $z=0$ in which the periods of $\Omega$ have the usual logarithmic form (Section~\ref{g:sec:constant}).

\begin{maintheorem}[Theorem~\ref{g:thm:constant}, Corollary~\ref{g:cor:matrix}]\label{g:thm:F}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, and let $p$ be odd. The inverse Frobenius $p^3\Frf^{-1}$ on $\cEp$ extends to $\{0<|z_k|\le1,\ |h|=1\}$, and in the frame $\Tg$ it is the constant
\[
  U(0)=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr),\qquad\chi=\int_Xc_3,
\]
where $X\subset\PP_\Sigma$ is a smooth anticanonical hypersurface in the toric variety given by $\cT$. Let $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$, and let $s_1,\dots,s_{r^+}\in H_h^+$ give a basis of the fibre of $H_h^+$ at $\hat z$, as in Theorem~\I{thm:Uplus} and in Theorem~C of Part~I. Then the matrices $U^+(\hat z^{p^i})$ defined there are, in the bases $j(s_1),\dots,j(s_{r^+})$, the matrices of $p^3(\Fr_i^*)^{-1}$ from the toric part of the crystalline cohomology of $\hat X_{\bar z^{p^i}}$ to that of $\hat X_{\bar z^{p^{i+1}}}$, where $\Fr_i$ is the relative Frobenius.
\end{maintheorem}

\begin{maincorollary}\label{g:thm:G}
Let $\Delta$, $\cT$ and $p$ be as in Theorem~\textup{\ref{g:thm:F}}. Suppose that $l^*(\Theta)\,l^*(\Theta^*)=0$ for every $2$-face $\Theta$ of $\Delta$, and that $\Delta$ has no lattice points in the relative interiors of its facets. Then $r$ is the Hodge number $h^{2,1}$ of the fibres of $\cX$ over $S$, the toric part is the whole of $H^3$, and the extension of $p^3\Frf^{-1}$ in Theorem~\textup{\ref{g:thm:F}} is the constant $\Lambda(1+\chi(X)\,\zeta_p(3)\,\pt)$ in the frame $\Tg$. This is the formula \cite[(3.15)]{CdOK} of Candelas, de la Ossa and Kuusela for the inverse Frobenius, normalised as $p^3F^{-1}$, in the coordinates $z_k$, with the values $u=1$, $\alpha_i=0$ and $\gamma=\chi(X)\,\zeta_p(3)$ of \cite[(3.16)]{CdOK}.
\end{maincorollary}

Examples are the quintic ($r=1$, $\chi=-200$), the octic in the resolution of $\PP(1,1,2,2,2)$ ($r=2$, $\chi=-168$), and the hypersurfaces of bidegree $(3,3)$ in $\PP^2\times\PP^2$ and $(2,4)$ in $\PP^1\times\PP^3$ ($r=2$, $\chi=-162$ and $-168$). Without the first condition the statement is about $\cEp$, which is what the Picard--Fuchs system of $\Omega$ sees. Without the second one it is a statement about the family over $U_h$, whose parameters are then partly redundant (Section~\ref{g:ss:dictionary}).

Hypothesis \hyp{U} is a restriction in dimension $4$. In Section~\ref{g:sec:orbifold} we replace it, for Dwork's operator only, by a condition on $p$.

\begin{maintheorem}[Theorem~\ref{g:thm:orbifold}]\label{g:thm:H}
Let $\Delta$ be any reflexive polytope of dimension $4$, and $\cT$ a regular triangulation whose vertices are all the lattice points of $\Delta$ and whose maximal simplices all contain $0$. Such a $\cT$ exists for every $\Delta$. Fix an admissible basis of the lattice of relations. Let $p$ be an odd prime that does not divide any of the normalised volumes of these simplices. Then the analogue of Corollary~B of Part~I holds: the interior part $H^+$ over $\Zp[\pi][[z]]\otimes K$ is projective of rank $\dim\Rbar_\Q$ and is mapped by $\alpha$ to its pull-back, and in the frame of the Frobenius method $p^{-1}\alpha$ is $\Lambda(1+\chi\,\zeta_p(3)\,\pt)$, where $\chi$ is the Euler number of a smooth anticanonical hypersurface in the simplicial toric variety $\PP_\Sigma$.
\end{maintheorem}

An example is the mirror of the sextic in $\PP(1,1,1,1,2)$, with $\chi=-204$ and all odd $p$.

\subsection{Idea of the proofs}
\emph{Uniqueness.} A horizontal endomorphism of $H^+$ over a ring that embeds into Laurent series is, in the frame $T^+$, multiplication by a constant element $\delta$ of $\Rbar\otimes K$, where $\Rbar$ is the cohomology ring of the mirror. Conjugation with $\alpha$ multiplies the part of $\delta$ of degree $d$ by $p^{-d}$. So one may assume that $\delta$ is homogeneous, and then the endomorphism maps, at a Teichm\"uller point of degree $a$, an eigenspace of $q^{-1}\alpha^{(a)}$, $q=p^a$, for the eigenvalue $\beta$ to that for $q^d\beta$. By Part~I all eigenvalues have the weight $n-1$. So the endomorphism is $0$ at all Teichm\"uller points unless $d=0$. The technical point is that one needs one ring with expansions at $z=0$, evaluations at the Teichm\"uller points and an identity principle for both. For the comparison with rigid cohomology this ring must contain the dagger algebra, on which functions need not extend to $z=0$. This is the reason for $\Ab$. The argument by weights is not new: it is contained in the note \cite{PurityNote} for quantum connections of Fano varieties. Section~\ref{g:sec:unique} describes the relation.

\emph{Identification.} The map $j$ is induced by the formal Laplace transform $x_0^kg\mapsto(k-1)!\,(-\pi f)^{-k}g$ followed by the residue. On all of Dwork's module this is not well defined in cohomology, because of the constants. On the interior part it is, for a reason that comes from weights: the ambiguity lies in the image of $H^3$ of the torus, which has weight $6$ and does not meet the part of weight $3$. The forms given by interior lattice points have no poles along the toric boundary, so their residues extend to $\cX$ and vanish on the $\cDD_u$.

\emph{Comparison.} By uniqueness $p^3\Frf^{-1}$ and $p^{-1}\alpha$ differ by a constant $c$. By Part~I they have the same characteristic polynomial at each Teichm\"uller point up to this constant, so $c^a=1$ whenever the trace is not $0$. The trace is computed modulo $p$: it is the norm of the value of the Hasse polynomial, which has the constant term $1$. This gives $c^a=1$ for all large $a$, hence $c=1$.

\subsection{What is known}\label{g:ss:known}
We rely on Part~I, whose method is that of Bai, Pomerleano and Seidel \cite{BPS}. The conjecture \eqref{g:eq:conj} has the following history in cases with one parameter. For the mirror quintic and $p\ne2,5$ Shapiro computed the matrix of Dwork's Frobenius at the degenerate point up to one constant \cite{Shapiro09}, and identified this constant with a multiple of the $p$-adic $L$-value that is $\zeta_p(3)$ here \cite[Thm.\ 4.2]{Shapiro12}. These are statements about Dwork's cohomology; compare the remark of Schwarz and Shapiro \cite[p.~13]{SchwarzShapiro} on the comparison with crystalline cohomology. Asakura and Hagihara \cite{AsakuraHagihara} determined the Frobenius on hypergeometric equations and proved two geometric versions: in rigid cohomology for Katz's generalised Dwork pencils with pairwise coprime weights, up to a root of unity (Theorem~5.1), and in log-crystalline cohomology for families with a totally degenerate fibre and a hypergeometric Picard--Fuchs equation (Theorem~5.4). Theorem~5.1 applies to primes that do not divide the degree and the weights. The pencils that belong to $\PP^4$, $\PP(1,1,1,1,2)$, $\PP(1,1,1,1,4)$ and $\PP(1,1,1,2,5)$ are among them; they are related to the mirror families of the hypersurfaces of degree $5$, $6$, $8$ and $10$ by a finite cover of the parameter space. Beukers and Vlasenko \cite{BV4} treat the simplicial and the hyperoctahedral family in every dimension. For more references on one parameter see Section~\I{ss:known}. For any number of parameters Bai, Lee and Pomerleano \cite{BLP} constructed a Frobenius structure with this constant on the quantum connection of every Calabi--Yau threefold. In the introduction of \cite{BLP} the statement for $H^3$ of the mirror family is described as a conjecture that is verified for the mirror quintic. Two notes of December 2026, generated by AI systems and made available by Bai and Pomerleano, treat related questions about quantum connections. The first one \cite[Thm.\ E(3), Rem.\ 9.8]{PurityNote} finds, under hypotheses that it does not prove, the constant for the Fourier transform of the quantum connection of a Fano variety $X$; this constant restricts to the $p$-adic Gamma class of $Y$ on a smooth anticanonical divisor $Y\subset X$. The second one \cite{IntegralityNote} is about strong divisibility of the Frobenius on the quantum connection of a projective Calabi--Yau variety of dimension less than $p$. Neither of them considers $H^3$ of the mirror family. In a preprint that appeared after Part~I, Kumbham \cite{Kumbham31} constructs a Frobenius operator on the Picard--Fuchs system from Morita's $p$-adic Gamma function, and states for it the constant $\chi\,\zeta_p(3)$ for the fourteen hypergeometric families with one parameter and for three families with two parameters, among them the mirror family of the octic in $\PP(1,1,2,2,2)$. It does not consider the cohomology of the fibres. We know of no earlier proof for the Frobenius on the cohomology of a family with more than one parameter. So, conditionally on Part~I, Theorem~\ref{g:thm:F} and Corollary~\ref{g:thm:G} give, to our knowledge, the first proof of the geometric form of the conjecture for families with more than one parameter. Under Hypothesis \hyp{U}, for odd $p$ and the fibres that are non-degenerate for $\Delta$, it is proved on the toric part, and under the conditions of Corollary~\ref{g:thm:G} on all of $H^3$.

Parts of the argument have known counterparts.
\begin{itemize}
\item \emph{Uniqueness.} Dwork \cite{Dwork89} proved a uniqueness theorem for the Frobenius of irreducible equations in one variable; see Section~\ref{g:sec:unique} for the relation. In the same paper he used uniqueness and one special fibre to find a Frobenius matrix, which is also the strategy of Section~\ref{g:sec:compare}. Doran, Kelly, Salerno, Sperber, Voight and Whitcher \cite[Prop.\ 3.2.2, Thm.\ 4.4.2]{DKSSVW} used Dwork's theorem and the unit roots at ordinary fibres to show that the Frobenius matrices of two families with one parameter are equal, and not only proportional. For quantum connections of Fano varieties in one variable the note \cite[Thm.\ C(3), Cor.\ 4.5]{PurityNote} obtains uniqueness from the weights of Frobenius at a Teichm\"uller point, as we do.
\item \emph{Bounded power series.} It was observed before that integrality at $z=0$ leaves the constant free. Van Straten \cite[\S\S4.2, 4.3]{vanStraten} found by computation, for operators in one variable, that the Frobenius series is integral for every value of the constant, and that for only one value it is a rational function modulo powers of $p$. Blanco G\'omez \cite[pp.~2, 4--5]{BlancoGomez} makes the same remarks for four operators of order $4$. For several parameters Candelas, de la Ossa and Kuusela \cite[\S3]{CdOK} fix the constants by the condition that the matrix is rational modulo $p^n$. For the quantum connection of a Calabi--Yau threefold Bai, Lee and Pomerleano \cite[Lemma 3.9, Rem.\ 3.10]{BLP} show that the constant can be replaced by any $p$-adic integer; compare \cite[Rem.\ 1.5]{IntegralityNote}. Beukers and Vlasenko \cite[Rem.\ 1.2 and \S2]{BV4} prove that uniqueness fails over $\Zp[[t]]$ for suitable operators of order $2$. We have not found a proof for the families considered here; Proposition~\ref{g:prop:bounded} gives one for $n=4$, for coefficients that are bounded. Integrality with respect to a lattice is discussed after it.
\item \emph{Identification.} Over $\C$ the relation between the module of the cone, the hypergeometric system and the cohomology of the hypersurfaces is due to Batyrev \cite{Batyrev93}, Stienstra \cite{Stienstra97} and Iritani \cite{Iritani}. Theorem~6.9 of \cite{Iritani} contains an isomorphism of the ambient part of the quantum connection of $X$ with the classes on the mirror family that vanish on the toric boundary, and Theorem~6.13 identifies these classes with the part of the hypergeometric system that is generated by the interior points of the cone.
\item \emph{Comparison.} For one Laurent polynomial over $\Fq$ Li \cite[Thm.\ 1.1]{LiPeigen} identified Dwork's operator on the torus with $q^n(F^*)^{-1}$ on rigid cohomology with twisted coefficients. Li and Zhang \cite{LiZhang} compared twisted de Rham cohomology with rigid cohomology. Fu, Li, Wan and Zhang \cite{FLWZ} and Liu and Zhang \cite{LiuZhang} studied the $p$-adic hypergeometric systems as overconvergent $F$-isocrystals. These papers do not consider the point $z=0$.
\end{itemize}

\subsection{What is not proved}\label{g:ss:not-proved}
\begin{enumerate}[label=\textup{(\alph*)}]
\item All results are conditional on Part~I in its version~2. We use from it Theorems \I{thm:main}, \I{thm:T3}, \I{thm:T4}, \I{thm:summand}, \I{thm:Hh}, \I{thm:points}, \I{thm:Uplus}, \I{thm:purity}, \I{thm:cohom}, \I{thm:fourfold} and~\I{thm:zeta} (which contain Theorems~A and~C there), Proposition~\I{prop:convergence}, Corollary~\I{cor:threefold}, the comparison of notations in Section~\I{ss:dictionary}, the example in Section~\I{sec:open}, question~2, the results on the strata and the cohomology of the threefolds $\hat X_{\bar z}$ in Section~\I{sec:zeta}, and the more elementary results that are cited in the text. In some places we use the proof of a result of Part~I in a slightly different situation; the text says so each time. For Section~\ref{g:sec:orbifold} this concerns a large part of Sections~4 to~7 of Part~I. No human expert has verified that paper or this one.
\item Theorems~\ref{g:thm:E} and~\ref{g:thm:F} are about the toric part. For the boundary part we give the characteristic polynomials (Proposition~\ref{g:prop:Fstable}(b)), but no limit at $z=0$. We prove nothing about the rigid cohomology of the open family $\cZ$ (Remark~\ref{g:rem:boundary}(ii)).
\item Theorems~\ref{g:thm:D}, \ref{g:thm:E} and~\ref{g:thm:F} need Hypothesis \hyp{U}. In Theorem~\ref{g:thm:H} only Dwork's operator is treated; its relation with the cohomology or with the zeta functions of the fibres is not proved there. Primes that divide one of the volumes are excluded.
\item If $\Delta$ has lattice points in the relative interiors of facets, some of the parameters $z_k$ are redundant, and Theorem~\ref{g:thm:F} is not literally the conjecture, which is formulated for coordinates on the moduli space (Section~\ref{g:ss:dictionary}(4)). If $\Delta$ has no such points but the boundary part is not $0$, the $z_k$ parametrise only a part of the moduli space. That Corollary~\ref{g:thm:G} is the formula of \cite{CdOK} depends on the comparison of notations in Section~\I{ss:dictionary} and on Batyrev's formulas for the Hodge numbers.
\item Theorem~\ref{g:thm:F} extends the inverse Frobenius $p^3\Frf^{-1}$, and hence $\Frf$, to a punctured neighbourhood of $z=0$. We do not identify the extension with a structure on the logarithmic cohomology of a degenerate fibre.
\item The lift is $\phi(z_k)=z_k^p$, and the coordinates are $z_k=a^{\ell^{(k)}}$ up to signs. In other coordinates there are terms linear in the $N_k$ (Remark~\I{rem:lift}). Theorem~\ref{g:thm:D} is proved only for this lift and for the three rings that it names.
\item For $n\ne4$ only Theorem~\ref{g:thm:D} is proved.
\item The prime $2$, points $\bar z$ with some coordinate $0$, and degenerate fibres are excluded, also those that are smooth but degenerate for $\Delta$.
\item The comparison of relative rigid, crystalline and de Rham cohomology is quoted from several sources. That the identifications fit together is Lemma~\ref{g:lem:rig}, which we prove but have not found in the literature in this form.
\item As in Part~I we prove no bounds for denominators or for the degrees of numerators of the entries of $U^+$. So the truncation used in computations is not justified by our results.
\end{enumerate}

\subsection{Organisation, and how this paper was produced}
Section~\ref{g:sec:setting} collects the notation of Part~I, the facts on Gauss--Manin connections that we need, and the results on rigid cohomology that we quote. Theorem~\ref{g:thm:D} is proved in Section~\ref{g:sec:unique}, Theorem~\ref{g:thm:E} in Sections~\ref{g:sec:family}--\ref{g:sec:compare}, Theorem~\ref{g:thm:F} and its corollary in Section~\ref{g:sec:constant}, and Theorem~\ref{g:thm:H} in Section~\ref{g:sec:orbifold}. Section~\ref{g:sec:open} lists open questions and all external results that are used.

As stated on the first page, the statements and proofs in this paper were produced with Claude, an AI system made by Anthropic, and checked by Claude. An earlier write-up of the proofs of Theorems~\ref{g:thm:D}, \ref{g:thm:E} and~\ref{g:thm:F} was reviewed by GPT-6.3 Astra, an AI model of OpenAI, in two reports of 31 December 2026. The first one was about the comparison with the Frobenius of rigid and crystalline cohomology, the second one about uniqueness, the frame and the constant. Both recommended a revision. They found no error that breaks one of these theorems, but a few false intermediate statements and several steps that were not proved as written, and the second one pointed out that the factor $p^3$ has to be stated in the comparison with the conjecture. The first report gave repairs for the comparison of rigid, crystalline and de Rham cohomology; the second one did not certify this comparison from the cited literature. The corrections were checked and applied by Claude, and the proof of the comparison, Lemma~\ref{g:lem:rig}, was written anew. On 1 January 2027 GPT-6.3 Astra reviewed this lemma and its uses in the version of the present paper of that time. It found the lemma proved as written, modulo the cited sources, and asked for changes in the attribution of the base change map and in the wording, which were made. The direct argument that $\Frf$ is an isomorphism was added after that. The second report of 31 December also contains a proof of Proposition~\ref{g:prop:bounded}, which was not in the write-up; it was found independently and is close to the one given here. Theorem~\ref{g:thm:H} was not part of these reviews, and GPT-6.3 Astra has not reviewed the rest of the present text. No human expert has verified it.

\section{Setting and outside results}\label{g:sec:setting}

This paper continues \cite{Cr1}, which we call Part~I. References of the form Theorem~\I{thm:main} or \Ieq{eq:main} are to version~2 of that paper. We keep its notation. The following summary is meant to make the statements readable; the definitions and proofs are in Part~I.

\subsection{Notation from Part I}\label{g:ss:notation}
\emph{Numbers.} $p$ is an odd prime, $\pi^{p-1}=-p$, $\cO=\Zp[\pi]$, $K=\Qp(\pi)$. The $p$-adic zeta values $\zeta_p(k)$, for odd $k\ge3$, are defined by $\log\Gamma_p(x)=\Gamma_p'(0)x-\sum_{k}\zeta_p(k)x^k/k$. For $q=p^a$ let $\Oq=\cO\otimes_{\Zp}W(\Fq)$ and $\Kq=\Oq[1/p]$, with the automorphism $\sigma$ that is the Frobenius on $W(\Fq)$ and the identity on $K$. For $\bar z\in\Fq^r$ let $\hat z$ be the Teichm\"uller lift, and $y_i:=\hat z^{p^i}$, $i\in\Z/a$.

\emph{Polytope.} $\Delta\subset\R^n$ is a reflexive polytope of dimension $n\geq2$, with the lattice points $v_0=0,v_1,\dots,v_N$, and $\vh_i=(1;v_i)$. $\cT$ is a triangulation of $\Delta$ with Hypothesis \hyp{U} (Hypothesis~\I{hyp:U}): every lattice point of $\Delta$ is a vertex, every maximal simplex contains $0$ and is unimodular, and $\cT$ is regular. $M$ is the monoid of the lattice points of the cone over $1\times\Delta$, $\LL$ the lattice of the relations $\sum_i\ell_i\vh_i=0$, of rank $r=N-n$, and $\ell^{(1)},\dots,\ell^{(r)}$ an admissible basis of $\LL$ (Definition~\I{def:admissible}). The family is $f=\sum_ia_ix^{v_i}$, with the parameters $z_k=a^{\ell^{(k)}}$. Write $\vth_k=z_k\partial/\partial z_k$ and $\phi(z_k)=z_k^p$.

\emph{Cohomology ring.} $R$ is the ring \Ieq{eq:R}, the cohomology ring of the toric variety $\PP_\Sigma$ of the fan over the simplices of $\cT$ in $\partial\Delta$. It has classes $n_0,\dots,n_N$ of degree $1$ with $\sum_in_i=0$ and generators $N_1,\dots,N_r$ of degree $1$ with $n_i=\sum_k\ell^{(k)}_iN_k$. Put $\Rbar=R/\Ann_R(n_0)$ and $r^+=\rank\Rbar$. $\Lambda$ is multiplication by $p^d$ on classes of degree $d$, and $\Gam=\prod_i\Gamma_p(n_i)^{-1}$. If $n=4$, then $\Gam=1+\chi\,\zeta_p(3)\,\pt$ on $\Rbar\otimes K$, where $\pt\in\Rbar_3\otimes\Q$ is the class of a point of an anticanonical hypersurface $X\subset\PP_\Sigma$ and $\chi=\int_Xc_3$ its Euler number.

\emph{Dwork cohomology.} For a ring $B$ with elements $z_1,\dots,z_r$, $S_B$ is the free $B$-module with the basis $e_m$, $m\in M$, and the product \Ieq{eq:rel}, \Ieq{eq:nu}, $e_me_{m'}=z^{\nu(\psi(m)+\psi(m'))}e_{m+m'}$. If the $z_k$ are units and $z_k=a^{\ell^{(k)}}$, then $S_B$ is the monoid ring $B[x^M]$ by $e_m\mapsto a^{\psi(m)}x^m$. Put $e_i=e_{\vh_i}$, $W_j=\sum_i\vh_{i,j}e_i$ and $D_j=\delta_j+\pi W_j$, where $\delta_j(e_m)=m_je_m$, $j=0,\dots,n$; for a $K$-algebra, or after inverting $p$, $H_B=S_B/\sum_jD_jS_B$, with the connection $\nabla_k$. The class $\omega=[\pi e_0]$ belongs to the interior lattice point. $H_B^+$ is the image of $e_0S_B$; where the connection is defined, it is the submodule generated by the $\nabla^\beta\omega$. Over $\cA=\cO[[z]]\otimes K$ we write $H$ and $H^+$. The Frobenius method gives the frame
\[
  T^+\colon(\Rbar\otimes K)[[z]]\to H^+\otimes_\cA K[[z]],\qquad\nabla_kT^+=T^+(\vth_k+N_k),\qquad T^+\equiv\id\bmod z
\]
of \Ieq{eq:Tplus}. We have $(T^+)^{-1}\omega=I^+$ with $I^+(0)=1$ \Ieq{eq:Iplus}, and $z^NI^+(z)$ is the vector of the logarithmic solutions of the Picard--Fuchs system with holomorphic component \Ieq{eq:period}. Theorem~\I{thm:main} says that $\alpha$, Dwork's operator, satisfies
\begin{equation}\label{g:eq:I-main}
  (\phi^*T^+)^{-1}\circ p^{-1}\alpha\circ T^+=\Lambda\circ\Gam .
\end{equation}

\emph{The good locus.} $\dd\subset\Z[z]$ is the ideal of Section~\I{sec:points}: for a ring $B$ with elements $z_k$, $\dd B=B$ if and only if $W_0,\dots,W_n$ is a regular sequence on $S_B$ with a finitely generated projective quotient (Proposition~\I{prop:dd}). For a field $k$ and $z\in(k^\times)^r$ this holds if and only if $f$ is non-degenerate for $\Delta$ (Proposition~\I{prop:nondeg}). For $h\in\dd$ with $p\nmid h(0)$ let $B_h$ be the $\pi$-adic completion of $\cO[z,1/h]$ and $A_h=B_h\otimes K\subset\cA$. Over $A_h$ one has $H_h=H_{B_h}$ and its direct summand $H_h^+$, projective of rank $r^+$, and an isomorphism $\alpha\colon H_h^+\to\phi^*H_h^+$ (Theorem~\I{thm:Hh}). For $\bar z\in\Fq^r$ with $h(\bar z)\ne0$ there are the evaluations $\ev_i\colon A_h\to\Kq$, $z\mapsto y_i$, and the base change of $\alpha$ is $\alpha_i\colon H^+_{y_i}\to H^+_{y_{i+1}}$. The composite $\alpha^{(a)}=\alpha_{a-1}\circ\dots\circ\alpha_0$ is an automorphism of $H^+_{\hat z}$, and
\[
  P^+_{\bar z}(t)=\det\bigl(1-t\,q^{-1}\alpha^{(a)}\,|\,H^+_{\hat z}\bigr).
\]

\emph{Pull-back.} For a module $P$ with connection over a ring with $\phi$ and $\vth_k$ let $\phi^*P=P\otimes_\phi$ with the connection $(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$. A linear map is \emph{horizontal} if it is compatible with the connections. If $\ev_i\circ\phi=\ev_{i+1}$, the fibre of $\phi^*P$ at $y_i$ is the fibre of $P$ at $y_{i+1}$.

\subsection{Rings}\label{g:ss:rings}
For the whole paper $\Delta$, $\cT$, an admissible basis and $p$ are fixed, and
\[
  h\in\dd,\qquad p\nmid h(0).
\]
Such $h$ exist, and for every $\bar z$ in the good locus over $\Fq$ one can choose $h$ with $h(\bar z)\neq0$ (Proposition~\I{prop:Bh}(d)). In Section~\ref{g:sec:orbifold}, and only there, \hyp{U} is weakened. We put $B:=K[z,1/h]$ and
\begin{equation}\label{g:eq:bases}
  \mathbb S:=\Spec\Z[z^{\pm1},1/h],\qquad U_h:=\Spec\cO[z^{\pm1},1/h],\qquad S:=\Spec\OS,\quad\OS:=K[z^{\pm1},1/h],
\end{equation}
and $\DS:=\OS[\vth_1,\dots,\vth_r]$. The points $\hat z$, for $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\neq0$, are the \emph{Teichm\"uller points} of $U_h$.

Four $p$-adic rings contain $\OS$. They are described in Section~\ref{g:ss:Ab}: the ring $\Ap$ of analytic functions on $\{|z_k|=1,|h|=1\}$, where $h'=z_1\cdots z_rh$; its subring $\Ab$ of functions that extend a little towards $z_k=0$; the \emph{dagger algebra} $\Ad\subset\Ab$, the image in $\Ap$ of the weak completion of $\cO[z^{\pm1},1/h]$ tensored with $K$; and $A_h[1/(z_1\cdots z_r)]$, which is also contained in $\Ab$. All of them are stable under $\phi$ and the $\vth_k$ and have the evaluations $\ev_i$ at Teichm\"uller points. All inclusions agree on $z$ and $1/h$. So the diagram
\begin{equation}\label{g:eq:rings}
\begin{gathered}
\xymatrix@R=1.1em@C=2.4em{B\ar[r]\ar[d]&\OS\ar[r]\ar[d]&\Ad\ar[d]\\ A_h\ar[r]&A_h[1/z]\ar[r]&\Ab}
\end{gathered}
\end{equation}
commutes. It is used without further mention to compare base changes. The weak completion maps injectively to $\Ap$: it is noetherian and $\pi$ lies in its Jacobson radical \cite[2.2, 2.3]{vanderPut}, \cite{Fulton69}, and its reductions modulo $\pi^t$ are those of $\cO[z^{\pm1},1/h]$; so the kernel is the intersection of the ideals $(\pi^t)$, which is $0$ by Krull's intersection theorem. Hence $\Ad$ is the dagger algebra itself.

The ring $\OS$ is not stable under $\phi$, since in general $1/h(z^p)\notin\OS$. But $h(z^p)$ is a unit in each of the rings $\mathsf S=\Ad$, $A_h[1/z]$, $\Ab$, $\Ap$. For an $\OS$-module $P$, or an $\OS$-linear map, and such a ring we write
\begin{equation}\label{g:eq:phi-pull}
  \phi^*P\otimes\mathsf S:=P\otimes_{\OS,\phi}\mathsf S=(P\otimes_{\OS}\mathsf S)\otimes_{\mathsf S,\phi}\mathsf S .
\end{equation}
If $P$ has a connection, this module has the connection $(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$, and the pull-back of a horizontal map is horizontal. The notation is compatible with the inclusions in \eqref{g:eq:rings}. For $\OS$-modules $\phi^*$ is used only in this sense. When $\mathsf S$ is clear we write $\phi^*P$, also for maps; for $P^\dagger:=P\otimes_{\OS}\Ad$ this is the usual $\phi^*(P^\dagger)$.

\subsection{De Rham cohomology}\label{g:ss:dR}
Let $Q$ be a field of characteristic $0$, $T'$ a smooth affine $Q$-scheme, $g\colon\mathcal Y\to T'$ a smooth morphism, $\mathcal D=\bigcup_u\mathcal D_u\subset\mathcal Y$ a relative divisor with normal crossings and smooth components, possibly empty, and $\mathcal Y^\circ=\mathcal Y\smallsetminus\mathcal D$. We write $H^m_\dR(\mathcal Y^\circ/T')$ for the hypercohomology of the relative de Rham complex. The Gauss--Manin connection is defined as follows \cite{KatzOda}, \cite[(4.0)--(4.6)]{Katz70}. Let $L^i\subset\Omega^\bullet_{\mathcal Y}(\log\mathcal D)$, the complex of forms over $Q$, be the image of $g^*\Omega^i_{T'}\otimes\Omega^{\bullet-i}_{\mathcal Y}(\log\mathcal D)$. Then $L^i/L^{i+1}=g^*\Omega^i_{T'}\otimes\Omega^{\bullet-i}_{\mathcal Y/T'}(\log\mathcal D)$, and
\begin{equation}\label{g:eq:GM}
  \nabla\colon\ \mathbb H^m\bigl(\mathcal Y,\Omega^\bullet_{\mathcal Y/T'}(\log\mathcal D)\bigr)\longrightarrow\Omega^1_{T'}\otimes\mathbb H^m\bigl(\mathcal Y,\Omega^\bullet_{\mathcal Y/T'}(\log\mathcal D)\bigr)
\end{equation}
is the connecting homomorphism of $0\to L^1/L^2\to L^0/L^2\to L^0/L^1\to0$. In terms of representatives one lifts a relative cocycle to a cochain of absolute forms modulo $L^2$ and applies the differential.

\begin{quoted}\label{g:q:dR}
\begin{enumerate}[label=\textup{(D\arabic*)},leftmargin=3.2em]
\item \textup{\cite[(8.10.2), (8.10.3)]{Katz70} for proper $g$, and \cite[3.1.8, 3.1.11]{HodgeII} over $\C$.} The inclusion of $\Omega^\bullet_{\mathcal Y/T'}(\log\mathcal D)$ into the direct image of $\Omega^\bullet_{\mathcal Y^\circ/T'}$ is a quasi-isomorphism. So the source of \eqref{g:eq:GM} is $H^m_\dR(\mathcal Y^\circ/T')$.
\item \textup{\cite[Prop.\ 8.8]{Katz70}.} A finitely generated $\cO(T')$-module with an integrable connection is locally free.
\item \textup{\cite[(3.1.5.2)]{HodgeII}, \cite[Tag 0FMW]{Stacks}.} If $\mathcal D$ is one smooth divisor, the Poincar\'e residue, with the sign $\Res(\dlog g\wedge\beta)=\beta|_{g=0}$, gives an exact sequence of complexes $0\to\Omega^\bullet_{\mathcal Y}\to\Omega^\bullet_{\mathcal Y}(\log\mathcal D)\to\Omega^{\bullet-1}_{\mathcal D}\to0$, where the differential of $\Omega^{\bullet-1}_{\mathcal D}$ is $-d$, and also for the relative forms. Hence there is the exact sequence
\[
  \cdots\to H^m_\dR(\mathcal Y/T')\to H^m_\dR(\mathcal Y\smallsetminus\mathcal D/T')\xrightarrow{\ \Res\ }H^{m-1}_\dR(\mathcal D/T')\to H^{m+1}_\dR(\mathcal Y/T')\to\cdots.
\]
\item \textup{\cite[Thms.\ 1, 1$'$]{Grothendieck66}.} For smooth varieties over $\C$ algebraic de Rham cohomology is the singular cohomology with complex coefficients, compatibly with pull-backs and cup products. Algebraic de Rham cohomology is compatible with extension of the base field. So Poincar\'e duality holds over every field of characteristic $0$: if $X$ is smooth, projective and geometrically connected of dimension $d$, then $H^{2d}_\dR(X)$ has dimension $1$, and the cup product $H^m_\dR(X)\times H^{2d-m}_\dR(X)\to H^{2d}_\dR(X)$ is perfect. Indeed $X$ is defined over a finitely generated subfield, which embeds into $\C$.
\end{enumerate}
\end{quoted}

We use (D1) also when $g$ is not proper, and therefore recall the proof, which is local on $\mathcal Y$. Every point has an affine open neighbourhood with functions $t_1,\dots,t_d$ such that $\mathcal D$ is given by $t_1\cdots t_c=0$ and $\dlog t_1,\dots,\dlog t_c,dt_{c+1},\dots,dt_d$ is a basis of $\Omega^1_{\mathcal Y/T'}(\log\mathcal D)$, because the components of $\mathcal D$ are smooth over $T'$ and cross normally. We consider sections over an affine open subset of this neighbourhood. Put $C_i:=\Omega^\bullet_{\mathcal Y/T'}(\log\mathcal D)[1/(t_1\cdots t_i)]$. Then $C_c$ is the direct image of $\Omega^\bullet_{\mathcal Y^\circ/T'}$, and we have to show that $C_{i-1}\to C_i$ is a quasi-isomorphism for $1\le i\le c$. Write $t=t_i$. As $d(t^{-m}\beta)=t^{-m}(d\beta-m\,\dlog t\wedge\beta)$, the complex $C_i$ is the union of its subcomplexes $t^{-m}C_{i-1}$, $m\ge0$, and for $m\ge1$, since $t$ is not a zero divisor on $C_{i-1}$, multiplication by $t^m$ identifies the quotient $t^{-m}C_{i-1}/t^{-m+1}C_{i-1}$ with $C_{i-1}/tC_{i-1}$ with the differential $d_m:=d-m\,\dlog t\wedge$. Let $\partial$ be the derivation over $T'$ with $\partial t=t$ and $\partial t_j=0$ for $j\neq i$, and $\iota$ the contraction with $\partial$. The operator $d\iota+\iota d$ kills the elements of the basis above and acts on functions as $\partial$, whose values are divisible by $t$; so it is $0$ on $C_{i-1}/tC_{i-1}$. Since $\dlog t\wedge\iota(\beta)+\iota(\dlog t\wedge\beta)=\beta$, we get $d_m\iota+\iota d_m=-m$ on this quotient. As $m$ is invertible, the quotient is acyclic. So the $t^{-m}C_{i-1}/C_{i-1}$ and their union $C_i/C_{i-1}$ are acyclic, and the claim follows. As $\mathcal Y^\circ\to\mathcal Y$ is affine, the hypercohomology of the direct image of $\Omega^\bullet_{\mathcal Y^\circ/T'}$ is $H^m_\dR(\mathcal Y^\circ/T')$.

The connection \eqref{g:eq:GM} depends only on $\mathcal Y^\circ\to T'$: the restriction to $\mathcal Y^\circ$ maps the filtration $L^\bullet$ to the corresponding filtration of the direct image of $\Omega^\bullet_{\mathcal Y^\circ}$, so it commutes with the connecting homomorphisms, and it is an isomorphism on cohomology by (D1). In particular, if $\mathcal Y^\circ$ is affine, the connection can be computed from global forms on $\mathcal Y^\circ$.

The next lemma is well known. For $\mathcal D=\emptyset$ the statement on cup products and part~(b) are in Katz and Oda \cite[Thms.\ 1, 2]{KatzOda}. We know no reference for the residue, and give the short proofs.

\begin{lemma}\label{g:lem:GM}
\begin{enumerate}[label=\textup{(\alph*)}]
\item Pull-backs along morphisms of smooth $T'$-schemes are horizontal, and $\nabla(x\cup y)=\nabla x\cup y+x\cup\nabla y$. In {\normalfont(D3)} the residue is horizontal.
\item Let $\mathcal Y$ be affine and let $x_1,\dots,x_m$ be units on $\mathcal Y$ such that the $\dlog x_j$ are a basis of $\Omega^1_{\mathcal Y/T'}$. For a derivation $\vth$ of $\cO(T')$ let $\tilde\vth$ be the derivation of $\cO(\mathcal Y)$ that extends $\vth$ and kills the $x_j$. Then $H^m_\dR(\mathcal Y/T')$ is a quotient of the global relative $m$-forms, and $\nabla_\vth$ is $[\varphi\,\dlog x_1\wedge\dots\wedge\dlog x_m]\mapsto[\tilde\vth(\varphi)\,\dlog x_1\wedge\dots\wedge\dlog x_m]$.
\item Suppose that $g$ is projective. Then the $H^m_\dR(\mathcal Y^\circ/T')$ are locally free of finite rank, and the fibre at a point $t$ is $H^m_\dR(\mathcal Y^\circ_t)$. If $\mathcal D=\emptyset$, they are compatible with every base change $T''\to T'$, where $T''$ is an affine scheme over $Q$ that need not be smooth. These base change maps commute with pull-backs, cup products, residues and the restriction to $\mathcal Y^\circ$.
\item \emph{(Constant rank.)} Kernel, image and cokernel of a horizontal map between finitely generated modules with integrable connection on $T'$ are locally free. So kernel and image are local direct summands, and their formation commutes with passage to the fibres.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The filtration $L^\bullet$ is functorial, so pull-backs commute with the connecting homomorphisms. It is multiplicative, $L^i\wedge L^{i'}\subset L^{i+i'}$, and $d$ is a derivation; hence the connecting homomorphism is a derivation with values in the module $\Omega^1_{T'}\otimes H^\bullet_\dR$. Here an element of $\Omega^1_{T'}$ passes a class of degree $m$ with the sign $(-1)^m$, which is the sign in $d(x\wedge y)=dx\wedge y+(-1)^mx\wedge dy$. The residue maps $L^i$ to $L^i[-1]$ for the divisor. It satisfies $\Res\circ d=-d\circ\Res$, and $\Res(g^*\eta\wedge\beta)=-g^*\eta\wedge\Res\beta$ for a $1$-form $\eta$ on $T'$. (On a \v Cech cochain of degree $p$ with values in $\Omega^q$ we use $(-1)^p\Res$. With the total differential $\delta+(-1)^pd$, where $\delta$ is the \v Cech differential, the residue then anticommutes with the total differential, and the second formula still holds.) Let $\xi$ be a cochain of absolute forms that lifts a relative cocycle $x$. The residue of $d\xi$ represents $-(1\otimes\Res)(\nabla x)$ by the second formula, and $-\nabla(\Res x)$ by the first one. So $(1\otimes\Res)\nabla x=\nabla\Res x$.

(b) As $\mathcal Y$ is affine, the cohomology is that of the complex of global relative forms, and $m$ is the relative dimension. The absolute forms $\dlog x_j$ split the exact sequence $0\to g^*\Omega^1_{T'}\to\Omega^1_{\mathcal Y}\to\Omega^1_{\mathcal Y/T'}\to0$, so $\tilde\vth$ exists and is unique. The absolute form $\varphi\,\dlog x_1\wedge\dots\wedge\dlog x_m$ is a lift of the relative form, and its differential is $d\varphi\wedge\dlog x_1\wedge\dots\wedge\dlog x_m$. Now $d\varphi=\sum_k\eta_k\tilde\vth_k(\varphi)+\sum_j\varphi_j\dlog x_j$ locally on $T'$, where $\vth_k$ and $\eta_k$ are dual bases of the derivations and of $\Omega^1_{T'}$, and the second sum does not contribute.

(c) The sheaves $\Omega^i_{\mathcal Y/T'}(\log\mathcal D)$ are coherent and $g$ is projective, so $H^m_\dR(\mathcal Y^\circ/T')$ is finitely generated by (D1), and it is locally free by (D2). Let $C^\bullet$ be the total complex of the \v Cech complexes of the $\Omega^i_{\mathcal Y/T'}(\log\mathcal D)$ for a finite affine covering of $\mathcal Y$. It is a bounded complex of flat $\cO(T')$-modules, because the $\Omega^i_{\mathcal Y/T'}(\log\mathcal D)$ are locally free on $\mathcal Y$ and $\mathcal Y$ is flat over $T'$. It computes $H^m_\dR(\mathcal Y^\circ/T')$, and $C^\bullet\otimes_{\cO(T')}\cO(T'')$ computes the corresponding hypercohomology for the pull-back of $(\mathcal Y,\mathcal D)$ to $T''$. By descending induction on $m$, starting with $C^m=0$ for large $m$, the modules of coboundaries and of cocycles in $C^m$ are flat, since the $H^m(C^\bullet)$ are flat. So the exact sequences that define cohomology remain exact after $\otimes_{\cO(T')}N$ for every $N$, and $H^m(C^\bullet\otimes N)=H^m(C^\bullet)\otimes N$. For $\mathcal D=\emptyset$ this is the base change to $T''$. For the fibre at $t$ take $N$ to be the residue field and use (D1) over it. The maps in question are induced by maps of the complexes $C^\bullet$ that commute with base change.

(d) The three modules are finitely generated and carry integrable connections. Use (D2).
\end{proof}

From Hodge theory we use (H1), (H2) and (H3) of Quoted result~\I{q:hodge}: smooth and proper base change and the comparison with singular cohomology; the description of the image and the kernel of the restriction to the complement of a divisor with normal crossings, that is \cite[3.2.13, 3.2.17]{HodgeII}; and the Hodge--Riemann relations for primitive classes.

\subsection{Rigid cohomology and Frobenius}\label{g:ss:rigid}
Let $g\colon\mathcal Y\to U_h$ be smooth and projective, and $\HH^m(\mathcal Y):=H^m_\dR(\mathcal Y_K/S)$. For $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$ let $Y_i$ be the fibre of $\mathcal Y$ over $\bar z^{p^i}$, a smooth projective variety over $\Fq$, and $\mathcal Y_{y_i}$ the fibre over $y_i=\hat z^{p^i}\in U_h(\Oq)$, which is a lift of $Y_i$. In all our applications $\mathcal Y$ is \emph{defined over $\Zp$}, that is, $\mathcal Y=\mathcal Y_0\otimes_{\Zp}\cO$ for a smooth and projective scheme $\mathcal Y_0$ over $U_{h,0}:=\Spec\Zp[z^{\pm1},1/h]$. Then $\mathcal Y_{y_i}$ is defined over $W(\Fq)$. Since the residue field of $\cO$ is $\Fp$, we have $Y_{i+1}=Y_i^{(p)}$. Let $\Fr_i\colon Y_i\to Y_{i+1}$ be the relative Frobenius. The composite $\Fr_{a-1}\circ\dots\circ\Fr_0$ is the $q$-power Frobenius endomorphism of $Y_0$; it induces the linear map $\Phi_q$ on $H^m_\cris(Y_0/W(\Fq))\otimes\Kq$.

\begin{quoted}\label{g:q:rig}
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=3.2em]
\item \textup{Tsuzuki \cite[\S2.1, Prop.\ 3.3.3, Thms.\ 4.1.1, 4.1.4]{Tsuzuki03}, Chiarellotto--Tsuzuki \cite[Prop.\ 10.5.2, 10.5.5]{ChiarellottoTsuzuki}; see also \cite[Thms.\ 5.1--5.3]{Lazda}, \cite[Cor.\ 3.45, 3.46]{ErtlVezzani}.} The relative rigid cohomology $R^mg_{\rig*}\cO$ is an overconvergent $F$-isocrystal on the special fibre of $U_h$. A commutative square of pairs over a morphism of bases induces a base change map for the relative rigid cohomology in every degree. Its construction and its transitivity are recalled below. If the bases are points, it is the pull-back map of rigid cohomology. The Frobenius structure is the base change map for the absolute Frobenius endomorphisms of the special fibres of $\mathcal Y$ and $U_h$.
\item \textup{Asakura--Miyatani \cite[\S2.4]{AsakuraMiyatani}.} Let $\mathcal Y$ be defined over $\Zp$, let $S_0$ be the generic fibre of $U_{h,0}$ and $A_{h,0}^\dagger$ the dagger algebra of $U_{h,0}$ over $\Qp$. The realisation on $A_{h,0}^\dagger$ of the relative rigid cohomology of $\mathcal Y_0$ is $H^m_\dR(\mathcal Y_{0,\Qp}/S_0)\otimes_{\cO(S_0)}A_{h,0}^\dagger$ with the Gauss--Manin connection. The isomorphism is induced by the restriction of the relative de Rham complex of $\mathcal Y_{0,\Qp}$ to the strict neighbourhoods of the tube of the special fibre.
\item \textup{Berthelot \cite[Prop.\ 1.8, 1.9]{Berthelot97}, \cite[Thm.\ 4.7]{Berthelot12}; Bhatt--de Jong \cite[Cor.\ 3.8]{BhattdeJong}.} For $Y$ smooth and projective over $\Fq$ there is an isomorphism $H^m_\rig(Y/\Kq)=H^m_\cris(Y/W(\Fq))\otimes\Kq$, natural in $Y$. If $\mathcal Y_1$ is a smooth projective lift of $Y$ over $W(\Fq)$, then $H^m_\rig(Y/\Kq)=H^m_\dR(\mathcal Y_1)\otimes\Kq$, because rigid cohomology is computed by the de Rham complex of the analytic space $\mathcal Y_1^{\mathrm{an}}$, which is the tube of $Y$ in the completion of $\mathcal Y_1$, and this complex has the cohomology $H^m_\dR(\mathcal Y_1)\otimes\Kq$ by Kiehl \cite[Thm.\ 2.4]{Kiehl67}. This is compatible with cup products and natural for morphisms of lifts. The composite of the two isomorphisms is the comparison of crystalline and de Rham cohomology by the de Rham complex of the $p$-adic completion of $\mathcal Y_1$.
\item \textup{Katz--Messing \cite[Thm.\ 1]{KatzMessing}.} For $Y$ smooth and projective over $\Fq$, $\det(1-t\Phi_q\,|\,H^m_\cris(Y/W(\Fq))\otimes\Q)=\det(1-t\Fr\,|\,H^m(Y_{\overline{\mathbb F}_q},\Ql))$.
\item \textup{\'Etesse \cite[\S1.1]{EtesseII}, after Berthelot; see also Kedlaya \cite[Def.\ 3.3.1, Rem.\ 4.2.5]{KedlayaFiniteness}.} Let $\mathcal U$ be a smooth affine scheme over $\Zp$ and $\phi$ a lift of Frobenius to its dagger algebra $A^\dagger$ over $\Qp$. The realisation on $A^\dagger$ is an equivalence between the overconvergent $F$-isocrystals on the special fibre of $\mathcal U$ and the finitely generated projective $A^\dagger$-modules $M$ with an integrable connection and a horizontal isomorphism $\phi^*M\to M$; the pull-back by Frobenius corresponds to $\phi^*M$. The fibre of an isocrystal at a point with values in a finite field $k'$ is the fibre of $M$ at a lift of the point with values in $W(k')$; for two lifts the fibres are canonically isomorphic \cite[Prop.\ 10.2.3]{ChiarellottoTsuzuki}, \cite[(3.4.6)]{EtesseI}, \cite[p.~57]{EtesseII}. If $k'$ is larger than the residue field of the point, this includes an extension of scalars.
\end{enumerate}
\end{quoted}

Some comments on the hypotheses. Tsuzuki's theorem concerns a proper morphism of formal schemes that is smooth around the part in question. The scheme $U_h$ is open in $\PP^r_{\cO}$: it is the complement of $z_1\cdots z_rh=0$ in the affine space with the coordinates $z_k$. Embed $\mathcal Y$ as a closed subscheme into $\PP^A\times U_h$, and let $\overline{\mathcal Y}$ be its closure in $\PP^A\times\PP^r_{\cO}$. Then $\mathcal Y$ is the inverse image of $U_h$ in $\overline{\mathcal Y}$, and the completion of $\overline{\mathcal Y}\to\PP^r_{\cO}$ is proper, and smooth in a neighbourhood of the special fibre of $\mathcal Y$. Nothing is assumed over $z_k=0$ or $h=0$. As compactification of the special fibre of $\mathcal Y$ we take the whole special fibre of $\overline{\mathcal Y}$, so that the two squares in \cite[Thm.\ 4.1.1]{Tsuzuki03} are Cartesian. The same holds over $\Zp$ for $\mathcal Y_0\to U_{h,0}$.

\emph{On \textup{(F1)}.} We recall the base change maps in the case of one embedding, which is enough for projective families. We need their transitivity also for squares whose upper morphism does not extend to the formal schemes, and have not found it stated for relative cohomology. A \emph{base} is a triple $\mathfrak T=(T,\overline T,\mathcal T)$, where $T$ is open in $\overline T$ and $\overline T$ is closed in the formal scheme $\mathcal T$, which is smooth around $T$. Let $(X,\overline X)$ be a pair over $(T,\overline T)$, and let $\overline X$ be embedded into a formal scheme $P$ over $\mathcal T$ that is smooth over $\mathcal T$ around $X$. Let $\mathcal R^m(P)$ be the $m$-th relative hypercohomology, a sheaf on the tube of $\overline T$ in $\mathcal T$, of the overconvergent relative de Rham complex on the tube of $\overline X$ in $P$. It is the relative rigid cohomology \cite[Prop.\ 10.5.5]{ChiarellottoTsuzuki}. If $P_1\to P$ is a morphism of two such embeddings of the same pair that is smooth around $X$, the pull-back of forms $\mathcal R^m(P)\to\mathcal R^m(P_1)$ is an isomorphism \cite[Prop.\ 8.3.4, 8.3.5, Cor.\ 8.3.6]{ChiarellottoTsuzuki}. Now let $v\colon(X',\overline X{}')\to(X,\overline X)$ be a morphism over a morphism $\mathfrak T'\to\mathfrak T$ of bases, and let $P'$ be an embedding of $\overline X{}'$ over $\mathcal T'$. Embed $\overline X{}'$ into $P'\times_{\mathcal T}P$ by the graph of $v$, and let $s$ and $t$ be the projections to $P'$ and $P$. Let $b$ be the map from the tube of $\overline T{}'$ to the tube of $\overline T$, let $f$ and $f'$ be the maps to these tubes from the tubes of $\overline X$ in $P$ and of $\overline X{}'$ in $P'\times_{\mathcal T}P$, let $\tilde t$ be the map between the latter that is induced by $t$, and write $j^\dagger\Omega^\bullet$ for the overconvergent relative de Rham complexes. The pull-back of forms is a map $\tilde t^{-1}j^\dagger\Omega^\bullet\to j^\dagger\Omega^\bullet$. Together with the base change morphism $b^{-1}Rf_*\to Rf'_*\tilde t^{-1}$ it gives a morphism $b^{-1}Rf_*j^\dagger\Omega^\bullet\to Rf'_*j^\dagger\Omega^\bullet$ in the derived category; compare \cite[\S4.3]{ChiarellottoTsuzuki}. As $b^{-1}$ is exact on abelian sheaves, we get a map $t^*\colon b^{-1}\mathcal R^m(P)\to\mathcal R^m(P'\times_{\mathcal T}P)$ in every degree $m$. The projection $s$ is a morphism between two embeddings of the same pair $(X',\overline X{}')$ over $\mathcal T'$, and it is smooth around $X'$, because $P\to\mathcal T$ is smooth around $X$. So $s^*$ is an isomorphism, and we can define
\[
  \operatorname{bc}(v):=(s^*)^{-1}\circ t^*
\]
from $b^{-1}\mathcal R^m(P)$ to $\mathcal R^m(P')$. This map extends linearly to the pull-back of the module $\mathcal R^m(P)$, in every degree $m$ and without a condition of flatness on $\mathcal T'\to\mathcal T$. We do not claim that it is an isomorphism in this generality. It is the map that the homomorphism in the derived category of \cite[Prop.\ 10.5.2, first assertion]{ChiarellottoTsuzuki} induces in degree $m$. A map in a single degree is stated there only if $\mathcal T'\to\mathcal T$ is flat around $T'$. This does not hold for the Teichm\"uller points below, so we use the definition just given. If the bases are points, it is the definition of the pull-back in \cite[after Cor.\ 1.5]{Berthelot97}. If $v$ extends to a morphism $\hat v\colon P'\to P$ over $\mathcal T'\to\mathcal T$, then $\operatorname{bc}(v)$ is the pull-back of forms along $\hat v$: the graph $\gamma$ of $\hat v$ satisfies $\gamma^*s^*=\id$, so $\operatorname{bc}(v)=\gamma^*t^*=\hat v^*$.

The maps $\operatorname{bc}(v)$ are horizontal. Indeed the Gauss--Manin connection on $\mathcal R^m(P)$ is defined by the filtration $L^\bullet$ of the complex of absolute forms \cite[\S3.2]{Tsuzuki03}, as in \eqref{g:eq:GM}. The pull-back of absolute forms along $t$ and $s$ respects these filtrations and is, on the forms of the bases, the pull-back along $\mathcal T'\to\mathcal T$. So $t^*$ and $s^*$ commute with the connecting homomorphisms. For the lift $\phi$ of Frobenius we have $\phi^*(dz_k/z_k)=p\,dz_k/z_k$, so this says that $\operatorname{bc}(v)$ is horizontal for $\nabla$ and the connection $\phi^*\nabla$ of Section~\ref{g:ss:rings}.

These maps are transitive. Let $v'\colon(X'',\overline X{}'')\to(X',\overline X{}')$ be a second morphism, over $\mathfrak T''\to\mathfrak T'$, and $P''$ an embedding of $\overline X{}''$ over $\mathcal T''$. Let $q_0,q_1,q_2$ be the projections of $P''\times_{\mathcal T'}P'\times_{\mathcal T}P$ to $P''$, $P'$ and $P$, where $\overline X{}''$ is embedded by $(\id,v',vv')$. All formal schemes here are separated, so the graphs are closed immersions. The triple product is smooth over $P''$ around $X''$, because $P'\to\mathcal T'$ and $P\to\mathcal T$ are smooth around $X'$ and $X$, and $v'$ and $v$ map $X''$ to $X'$ and $X'$ to $X$. The $q_i$ factor through the products of two factors, and the pull-back of forms is functorial also for the projection to $P'\times_{\mathcal T}P$, which lies over $v'$ and $\mathfrak T''\to\mathfrak T'$. So the definition gives $q_1^*\operatorname{bc}(v)=q_2^*$, $q_0^*\operatorname{bc}(v')=q_1^*$ and $q_0^*\operatorname{bc}(vv')=q_2^*$, hence $q_0^*\operatorname{bc}(v')\operatorname{bc}(v)=q_0^*\operatorname{bc}(vv')$. As $q_0^*$ is injective,
\begin{equation}\label{g:eq:bc-trans}
  \operatorname{bc}(v')\circ\operatorname{bc}(v)=\operatorname{bc}(v\circ v'),
\end{equation}
where on the left the map $\operatorname{bc}(v)$ is pulled back to the tube of $\overline T{}''$. For the identity of a pair and two embeddings of it, \eqref{g:eq:bc-trans} shows that the maps $\operatorname{bc}(\id)$ between the two sheaves $\mathcal R^m$ are inverse to each other, because $\operatorname{bc}(\id)=\id$ if the two embeddings are equal, and that they are compatible with the maps $\operatorname{bc}(v)$. So the latter do not depend on the embeddings. In \cite[\S12.2]{ChiarellottoTsuzuki} the Frobenius structure is constructed in two steps, by the base change along the Frobenius endomorphism of the base and by the relative Frobenius. For the lift of Frobenius to $\widehat\PP{}^r$ that raises the homogeneous coordinates to the $p$-th powers the first step is flat, and by \eqref{g:eq:bc-trans} the composite is $\operatorname{bc}(v)$ for the absolute Frobenius endomorphism $v$. We need this agreement only to call $\operatorname{bc}(v)$ the Frobenius structure of the relative rigid cohomology. The proofs below use $\operatorname{bc}(v)$.

\emph{On \textup{(F2)}.} The proof in \cite{AsakuraMiyatani} is short. We give the argument in the case that we need. Let $M=H^m_\dR(\mathcal Y_{0,\Qp}/S_0)$, let $N$ be the realisation of the relative rigid cohomology on $A_{h,0}^\dagger$, and let $c\colon M\otimes A_{h,0}^\dagger\to N$ be given by the restriction of forms. Let $A'$ and $\widehat A$ be the weak completion and the $p$-adic completion of $\cO(U_{h,0})$, so $A_{h,0}^\dagger=A'\otimes\Q$. The ring $\widehat A$ is the $p$-adic completion of the noetherian ring $A'$, because $A'/p^t=\cO(U_{h,0})/p^t$, and it is faithfully flat over $A'$, since $p$ lies in the Jacobson radical of $A'$ (\cite[Thm.\ 8.14]{Matsumura}, \cite[Tag 00MC]{Stacks}). So it is enough that $c$ becomes an isomorphism after $\otimes_{A'}\widehat A$. As $U_{h,0}$ is open in $\PP^r_{\Zp}$ and affine, the tube of its special fibre is the affinoid space $V_0$ of $\widehat A\otimes\Q$. Let $x_0,\dots,x_r$ be the homogeneous coordinates of $\PP^r$, and let $G$ be the product of the $x_i$ and of the homogenisation of $h$. The complement of the special fibre of $U_{h,0}$ in $\PP^r_{\Fp}$ is $\{G=0\}$. For $\lambda\in p^\Q$, $\lambda<1$, near $1$ let $V_\lambda$ be the affinoid space $\{|G|\ge\lambda\max_i|x_i|^{\deg G}\}$. The $V_\lambda$ are a fundamental system of strict neighbourhoods of $V_0$, they lie in the analytic space of $S_0$, and the functions on them have the direct limit $A_{h,0}^\dagger$. Let $W_\lambda$ be the inverse image of $V_\lambda$ in the analytic space of the projective closure of $\mathcal Y_0$. The $W_\lambda$ are a fundamental system of strict neighbourhoods of the tube of the special fibre of $\mathcal Y_0$. Let $E^m$ be the $m$-th relative hypercohomology sheaf on $V_\lambda$ of the relative de Rham complex of $W_\lambda$; for smaller neighbourhoods one gets its restrictions, since restriction to admissible open subsets commutes with direct images. As $W_\lambda\to V_\lambda$ is proper, $E^m$ is coherent, by Kiehl's theorem for the single sheaves of forms and the spectral sequence of hypercohomology. The overconvergent complex is the direct limit, for $\lambda'\to1$, of the direct images of the complexes on the $W_{\lambda'}$. The inclusions of the $W_{\lambda'}$ and of the $V_{\lambda'}$ are affinoid morphisms, so the higher direct images of coherent sheaves under them vanish; and $W_\lambda\to V_\lambda$ is quasi-compact and separated, so its direct images commute with the direct limit. By the spectral sequence of hypercohomology the relative rigid cohomology is the direct limit of the direct images of the $E^m|_{V_{\lambda'}}$; compare \cite[proof of Thm.\ 4.1.1]{Tsuzuki03}. As $\PP^r$ is quasi-compact, $N$ is the direct limit of the $E^m(V_{\lambda'})$. Fix $\lambda$, and let $B'$ be the ring of functions on $V_\lambda$ and $N':=E^m(V_\lambda)$, a finitely generated $B'$-module. Hence $N=N'\otimes_{B'}A_{h,0}^\dagger$, and the module of sections of $E^m$ on the affinoid subspace $V_0$ is $N'\otimes_{B'}(\widehat A\otimes\Q)=N\otimes_{A'}\widehat A$. Restriction to the open subset $V_0$ commutes with direct images. As $\mathcal Y_0$ is the inverse image of $U_{h,0}$ in the projective closure, the inverse image of $V_0$ is the tube of the special fibre of $\mathcal Y_0$, which is the generic fibre $\mathfrak Y_K$ of the $p$-adic completion $\mathfrak Y$ of $\mathcal Y_0$. Since the $E^b$ are coherent and coherent sheaves on $V_0$ have no higher cohomology, the sections of $E^m$ on $V_0$ are the hypercohomology of the relative de Rham complex of $\mathfrak Y_K$ over $V_0$. For a finite affine covering of $\mathfrak Y$ and the corresponding affinoid covering of $\mathfrak Y_K$ the \v Cech complexes agree after $\otimes\Q$. So $N\otimes_{A'}\widehat A$ is the hypercohomology of the relative de Rham complex of $\mathfrak Y$, tensored with $\Q$, and $c\otimes\widehat A$ is induced by $\mathfrak Y\to\mathcal Y_0$. By \cite[Cor.\ 4.1.7]{EGAIII1} the cohomology groups $H^q$ of the single sheaves $\Omega^i$ on this completion are those on $\mathcal Y_0$, tensored with the flat $\cO(U_{h,0})$-algebra $\widehat A$. So $c\otimes\widehat A$ is an isomorphism on the first page of the spectral sequences $H^q(\Omega^i)\Rightarrow H^{i+q}$, hence on the abutments, and $N\otimes_{A'}\widehat A=M\otimes_{\cO(U_{h,0})}\widehat A$. Finally $c$ is horizontal, because the Gauss--Manin connection of rigid cohomology is defined in \cite[\S3.2]{Tsuzuki03} by the filtration of the complex of absolute forms that is used in \eqref{g:eq:GM}, and the restriction of forms respects this filtration.

In \cite{AsakuraMiyatani} the Frobenius endomorphism $\sigma$ of the ring of coefficients $V$ has to satisfy $\sigma(x)\equiv x^p$ modulo $pV$. This holds for $V=\Zp$ and $\sigma=\id$, but not for the ramified ring $\cO$ and $\sigma=\id$. For this reason (F2) is stated over $\Zp$, and we pass to $\cO$ by extension of scalars. This is possible because $\Ad=A_{h,0}^\dagger\otimes_{\Qp}K$: an element of $\Ad$ is a series in $z$, $1/z_k$ and $1/h$ whose coefficients satisfy a growth condition (Proposition~\ref{g:prop:Ab}(b)); the powers $1,\pi,\dots,\pi^{p-2}$ are an orthogonal basis of $K$ over $\Qp$, so the components of the coefficients satisfy the same condition; and $A_{h,0}^\dagger\otimes K\to\Ap$ is injective, since the completions satisfy $\Ap=A_{h',0}\otimes_{\Qp}K$ with the obvious notation. Corollary~3.8 of \cite{BhattdeJong} is stated for schemes over $\Zp$; it applies to $\mathcal Y_1$, because $W(\Fq)$ is finite \'etale over $\Zp$. The theorem of Katz and Messing is stated for absolutely irreducible $Y$. For a connected $Y$ let $\mathbb F_{q^b}$ be the algebraic closure of $\Fq$ in $H^0(Y,\cO_Y)$. Then $Y$ is smooth and geometrically connected over $k':=\mathbb F_{q^b}$, hence absolutely irreducible. As $W(k')$ is finite \'etale over $W(\Fq)$, the crystalline cohomology of $Y$ over $W(\Fq)$ is the one over $W(k')$, regarded as a $W(\Fq)$-module. After $\otimes_{W(\Fq)}W(k')$ it is the sum of $b$ conjugates, which $\Phi_q$ permutes cyclically, and $\Phi_q^b$ is $\Phi_{q^b}$ on each of them. In the same way $Y\otimes_{\Fq}\overline{\mathbb F}_q$ is the disjoint union of $b$ conjugates of $Y\otimes_{k'}\overline{\mathbb F}_q$. So on both sides of (F4) the characteristic polynomial for $Y$ over $\Fq$ is the one for $Y$ over $k'$ at $t^b$. If $Y$ is not connected, one takes the product over its components.

The first isomorphism of (F3) is constructed in the proof of \cite[Prop.\ 1.9]{Berthelot97}; Proposition~1.8 there allows the extension of the field to $\Kq$. Let $P\supset Y$ be a formal scheme that is smooth near $Y$. The isomorphism comes from a homomorphism of $\cO_P$-algebras from the functions on the tube of $Y$ in $P$ to the completed divided power envelope of $Y$ in $P$, tensored with $\Q$. It commutes with the derivations and is functorial in $(Y,P)$. For a morphism $Y'\to Y$ with $Y'\subset P'$ the pull-back in rigid cohomology is defined by the graph embedding $Y'\subset P'\times P$ and the two projections, and it is the pull-back of forms if the morphism extends to $P'\to P$ \cite[after Cor.\ 1.5]{Berthelot97}. It is multiplicative, since both projections act by the pull-back of forms. The pull-back in crystalline cohomology is computed in the same way: the cohomology of $Y'$ is that of the de Rham complex of the completed divided power envelope of $Y'$ in $P'\times P$, which is smooth near $Y'$ (Berthelot--Ogus \cite[Thm.\ 7.23]{BerthelotOgus}, as it is used in \cite[proof of Prop.\ 1.9]{Berthelot97}; see also \cite[(3.1.2), (3.1.4)]{Berthelot12}); the projection to $P'$ induces an isomorphism, and the projection to $P$ induces the pull-back. As the homomorphism from functions on tubes to divided power envelopes is functorial for the two projections, the isomorphism is natural in $Y$. This is also contained in \cite[Thm.\ 4.7]{Berthelot12}. On crystalline cohomology we use the cup product that corresponds to the cup product of rigid cohomology; that it is the usual one is not needed.

Now let $P$ be the completion of a smooth lift of $Y$ over $W(\Fq)$; here we work over $W(\Fq)$, before the extension of the field to $\Kq$. Then the ideal of $Y$ in $P$ is generated by $p$ and has divided powers, the envelope is $P$, and the homomorphism is the identity after $\otimes\Q$. This gives the last statement of (F3), if we also compare the two maps from the de Rham cohomology of $\mathcal Y_1$ to that of $\mathcal Y_1^{\mathrm{an}}$ and to that of the completion. Embed $\mathcal Y_1$ into $\PP^A$ over $W(\Fq)$. For a non-empty set $J$ of indices let $\Spec C_J\subset\mathcal Y_1$ be given by $x_j\ne0$ for all $j\in J$, where the $x_j$ are the homogeneous coordinates, and let $\widehat C_J$ be the $p$-adic completion of $C_J$. The affinoid spaces of the $\widehat C_{\{j\}}\otimes\Q$ are the parts of $\mathcal Y_1^{\mathrm{an}}$ where $|x_i|\le|x_j|$ for all $i$. They form an admissible covering of $\mathcal Y_1^{\mathrm{an}}$, and their intersections belong to the $\widehat C_J$. Coherent sheaves have no higher cohomology on affinoid spaces and on affine formal schemes. So the de Rham cohomology of $\mathcal Y_1^{\mathrm{an}}$, and that of the completion of $\mathcal Y_1$ tensored with $\Q$, are both the cohomology of the \v Cech complex of the $\Omega^\bullet_{C_J}\otimes_{C_J}\widehat C_J\otimes\Q$, and both maps are induced by $C_J\to\widehat C_J$. We use the last statement of (F3) only to say that the identification of $\HH^m(\mathcal Y)_{\hat z}$ with crystalline cohomology is the usual one. The proofs below do not depend on it. They can be read in the rigid cohomology of the fibres, together with (F4) and the first statement of (F3).

The sources quoted in (F1)--(F3) and (F5) do not state together that the isomorphisms are compatible with each other and with Frobenius. We need this in the following form.

\begin{lemma}\label{g:lem:rig}
Let $\mathcal Y\to U_h$ be smooth and projective, defined over $\Zp$, and $\HH^m(\mathcal Y)^\dagger:=\HH^m(\mathcal Y)\otimes_{\OS}\Ad$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a horizontal isomorphism $\Frf\colon\phi^*\HH^m(\mathcal Y)^\dagger\to\HH^m(\mathcal Y)^\dagger$ such that $(\HH^m(\mathcal Y)^\dagger,\nabla,\Frf)$ is obtained by extension of scalars from $\Qp$ to $K$ from the realisation on $A_{h,0}^\dagger$ of the relative rigid cohomology of $\mathcal Y_0$, for the lift $\phi$ of Frobenius. For every Teichm\"uller point and every $i$ its fibre at $y_i$ is
\[
  \Fr_i^*\colon H^m_\cris(Y_{i+1}/W(\Fq))\otimes\Kq\to H^m_\cris(Y_i/W(\Fq))\otimes\Kq ,
\]
where the fibres $\HH^m(\mathcal Y)_{y_i}=H^m_\dR(\mathcal Y_{y_i})$ are identified with crystalline cohomology by \textup{(F3)} for the lifts $\mathcal Y_{y_i}$. The map $\Frf$ is determined by these fibres.
\item $\Frf$ is multiplicative for the cup product. If $u\colon\mathcal Y'\to\mathcal Y$ is a morphism of such $U_h$-schemes, also defined over $\Zp$, then $u^*\circ\Frf=\Frf\circ\phi^*(u^*)$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The existence is (F1) and (F2) for $\mathcal Y_0$, together with (F5) and the extension of scalars from $\Qp$ to $K$, on which $\phi$ and Frobenius act trivially. Everything in the proof is defined over $\Zp$ before this extension; we do not indicate this in the notation. Let $\bar g\colon\bar Y\to\bar U$ be the special fibre of $g$. We take for $\Frf$ the base change map $\operatorname{bc}(v)$ for the absolute Frobenius endomorphism $v$ of $\bar Y$ over that of $\bar U$. It is the Frobenius structure in (F1), and it is horizontal, as we have seen. By (F5) the realisation of the pull-back by the Frobenius endomorphism $\mathrm{Frob}$ of $\bar U$ is $\phi^*$ of the realisation.

Let $\Spec\Fq\to\bar U$ be the point $\bar z^{p^i}$ with values in $\Fq$, and let $\varkappa_i\colon Y_i\to\bar Y$ be the projection of the fibre. (It need not be a closed immersion, because the residue field of the point can be smaller than $\Fq$.) The Teichm\"uller point $y_i\colon\operatorname{Spf}W(\Fq)\to\widehat\PP{}^r_{\Zp}$ is a lift of it, and by (F5) the fibre of an isocrystal at $\bar z^{p^i}$ is the fibre of its realisation at $y_i$. As $W(\Fq)$ is finite \'etale over $\Zp$, the relative differentials over $W(\Fq)$ and over $\Zp$ agree. So the point with its lift is a base of finite type over $\Zp$ as considered in \cite[\S2.1]{Tsuzuki03}, and no change of the base field is involved. Let
\[
  \operatorname{bc}_i\colon N_{y_i}\otimes_{\Qp}K\to H^m_\rig(Y_i/\Kq)
\]
be the base change map $\operatorname{bc}(\varkappa_i)$ over this point, extended to $\Kq$. Here $N$ is the realisation as in the comments on (F2), and $N_{y_i}$ is its fibre at $y_i$, a vector space over $W(\Fq)\otimes\Q$; near the point $y_i$ of $V_0$ the relative rigid cohomology is the coherent sheaf $E^m$, so the linear extension of $\operatorname{bc}(\varkappa_i)$ is defined on $N_{y_i}$. The map $y_i$ is not flat, but this does not matter, since the maps $\operatorname{bc}(v)$ are defined in every single degree. The morphism $\varkappa_i$ extends to the formal schemes: the completion of $\mathcal Y_{0,y_i}$ maps to the formal scheme chosen above. So $\operatorname{bc}_i$ sends the value at $y_i$ of a class $[\eta]$ to the class of the pull-back of $\eta$ to the fibre. The completion of $\mathcal Y_{0,y_i}$ is proper and smooth over $W(\Fq)$. So $H^m_\rig(Y_i/\Kq)$ is computed by the de Rham complex of the analytic space $\mathcal Y^{\mathrm{an}}_{y_i}$. Consider the square
\[
\xymatrix@C=3em@R=1.4em{\HH^m(\mathcal Y)\otimes_{\OS,y_i}\Kq\ar[r]\ar[d]&N_{y_i}\otimes_{\Qp}K\ar[d]^{\operatorname{bc}_i}\\ H^m_\dR(\mathcal Y_{y_i})\ar[r]&H^m_\rig(Y_i/\Kq)}
\]
of $\Kq$-linear maps. The first row is the fibre at $y_i$ of the isomorphism $c$ of (F2), the second row is the isomorphism in (F3), and the left column is the base change along $y_i$; here $H^m_\dR(\mathcal Y_{y_i})$ and $\mathcal Y_{y_i}^{\mathrm{an}}$ belong to the generic fibre of the lift. The square commutes. It is enough to see this for the classes $[\eta]$ in $\HH^m(\mathcal Y)$, since they generate the first module. Let $V$ be a strict neighbourhood of the tube of $\bar Y$ in $\mathcal Y_K^{\mathrm{an}}$. The composites $\mathcal Y_{y_i}^{\mathrm{an}}\to V\to\mathcal Y_K$ and $\mathcal Y_{y_i}^{\mathrm{an}}\to\mathcal Y_{y_i}\to\mathcal Y_K$ are equal, and along both ways $[\eta]$ is mapped to the class of the pull-back of $\eta$. In the \v Cech complexes used above for (F3) this is the map that is induced by the homomorphisms from the coordinate rings of the affine pieces of $\mathcal Y$ to the completed coordinate rings of the corresponding pieces of $\mathcal Y_{y_i}$. The left column is an isomorphism by Lemma~\ref{g:lem:GM}(c), with the base change to $\Spec\Kq$ along $y_i$, and so are the two rows. Hence $\operatorname{bc}_i$ is an isomorphism, and it identifies the fibre at $y_i$ of the isomorphism in (F2) with the isomorphism in (F3). By means of $c$ we regard $\operatorname{bc}_i$ as a map on the fibre of $\HH^m(\mathcal Y)^\dagger$ at $y_i$.

It remains to compute the fibre of $\Frf$ at $y_i$. The lift $\phi$ extends to the endomorphism $\hat\phi$ of $\widehat\PP{}^r_{\Zp}$ that raises the homogeneous coordinates to the $p$-th powers, and $\hat\phi\circ y_i=y_{i+1}$. The projection $\varkappa_i$, followed by the Frobenius endomorphism of $\bar Y$, is equal to $\Fr_i\colon Y_i\to Y_{i+1}$, followed by $\varkappa_{i+1}$. The first composite lies over the point $(\bar z^{p^i},y_i)$ followed by $(\mathrm{Frob},\hat\phi)$, the second one over the identity of $(\Spec\Fq,\operatorname{Spf}W(\Fq))$ followed by the point $(\bar z^{p^{i+1}},y_{i+1})$, and these are the same morphism of bases. Neither the Frobenius endomorphism of $\bar Y$ nor $\Fr_i$ extends to the formal schemes in general, but \eqref{g:eq:bc-trans} does not require this. It gives
\[
  \operatorname{bc}_i\circ\Frf_{y_i}=\Fr_i^*\circ\operatorname{bc}_{i+1}.
\]
So, if the fibres at $y_i$ and $y_{i+1}$ are identified with rigid cohomology by $\operatorname{bc}_i$ and $\operatorname{bc}_{i+1}$, the fibre of $\Frf$ at $y_i$ is the linear map $\Fr_i^*$. Since the first isomorphism in (F3) is natural in $Y$, and not only for morphisms that lift, it is the map $\Fr_i^*$ in crystalline cohomology.

That $\Frf$ is an isomorphism is part of \cite[Thm.\ 4.1.4]{Tsuzuki03}. It can also be seen directly; the computation of the fibres did not use it. The composite of $a$ consecutive maps $\Fr_i^*$ is the Frobenius $\Phi_q$ over $\Fq$ on the cohomology of one of the $Y_i$. We show that it is bijective, and we work over $W(\Fq)\otimes\Q$, before the extension to $\Kq$. The $q$-power Frobenius endomorphism of $Y_i$ maps every connected component $Z$ of $Y_i$ to itself, so we may consider one $Z$, of dimension $d$. Let $\mathcal Z$ be the connected component of $\mathcal Y_{0,y_i}$ with the special fibre $Z$. Its generic fibre is smooth and connected, so $L:=H^0_\rig(Z)=H^0_\dR(\mathcal Z_\Q)$ is a field, finite over $W(\Fq)\otimes\Q$, and the generic fibre is geometrically connected over $L$. By (F3) and (D4), applied over $L$, $H^{2d}_\rig(Z)$ has the dimension $1$ over $L$, and an $x\in H^m_\rig(Z)$ with $x\cup y=0$ for all $y\in H^{2d-m}_\rig(Z)$ is $0$. The map $\Phi_q$ is multiplicative. So it acts on $L$ by an automorphism over $W(\Fq)\otimes\Q$, of some finite order $b$, and $\Phi_q^b$ is $L$-linear. By (F4) the characteristic polynomial of $\Phi_q$ on $H^{2d}_\rig(Z)$ is the one in $\ell$-adic cohomology. So $\Phi_q$ is not nilpotent there, and $\Phi_q^b$ is the multiplication by an element of $L^\times$. If $\Phi_q^bx=0$ for an $x\in H^m_\rig(Z)$, then $\Phi_q^b(x\cup y)=0$ and hence $x\cup y=0$ for all $y$, so $x=0$. Thus $\Phi_q$ is injective, and it is bijective, since the spaces have finite dimension.

Each $\Fr_i^*$ is the first factor of one such composite and the last factor of another one. So the maps $\Fr_i^*$, and hence the fibres $\Frf_{y_i}$, are bijective. Since $\Frf$ is horizontal, its image is stable under the $\nabla_k$, and the cokernel of $\Frf$ is a finitely generated $\Ad$-module with a connection. Such a module is projective \cite[Lemma 3.3.4]{KedlayaFiniteness}; here $\Ad$ is regular, because its completion is regular and faithfully flat over it \cite[\S2.2]{KedlayaFiniteness}. The fibre of the cokernel at $y_0$ is the cokernel of $\Frf_{y_0}$, which is $0$. As $\Ad$ is a domain, the cokernel is $0$. So $\Frf$ is surjective. The modules $\HH^m(\mathcal Y)^\dagger$ and $\phi^*\HH^m(\mathcal Y)^\dagger$ are projective of the same constant rank, because $\OS$ is a domain. Hence $\Frf$ is an isomorphism.

The modules $\HH^m(\mathcal Y)^\dagger$ are finitely generated and projective over $\Ad\subset\Ap$ by Lemma~\ref{g:lem:GM}(c). A linear map between such modules is determined by its fibres at the points $y_0=\hat z$, by Lemma~\ref{g:lem:identity} below, which is independent of this section.

(b) Both sides of $u^*\circ\Frf=\Frf\circ\phi^*(u^*)$ are $\Ad$-linear maps between finitely generated projective modules, and so are the two maps $x\otimes y\mapsto\Frf(x\cup y)$ and $x\otimes y\mapsto\Frf(x)\cup\Frf(y)$. By Lemma~\ref{g:lem:identity} it is enough to compare the fibres at Teichm\"uller points. By Lemma~\ref{g:lem:GM}(c) the fibres of $u^*$ and of the cup product at $y_i$ are the pull-back $u_{y_i}^*$ and the cup product in the de Rham cohomology of the lifts $\mathcal Y_{y_i}$, $\mathcal Y'_{y_i}$. By (F3) they are $u_i^*$ and the cup product in rigid cohomology, where $u_i\colon Y_i'\to Y_i$ is the reduction of $u$. By (a) the fibre of $\Frf$ is $\Fr_i^*$ in rigid cohomology. So the equalities at $y_i$ say that $\Fr_i^*$ is multiplicative and that $u_i^*\circ\Fr_i^*=\Fr_i'^{\,*}\circ u_{i+1}^*$, where $\Fr_i'$ is the relative Frobenius of $Y_i'$. The first is a property of pull-backs in rigid cohomology, and the second holds because $u_{i+1}=u_i^{(p)}$ and the relative Frobenius is natural.
\end{proof}

It is essential here that $\Frf$ is defined over $\Ad$ and not only over $\Ap$. Over $\Ap$ we know no uniqueness statement that would connect $\Frf$ with $\alpha$, since $\Ap$ does not map to a ring of power or Laurent series.

By Lemma~\ref{g:lem:rig}(a), and since the fibre of $\phi^*P$ at $y_i$ is the fibre of $P$ at $y_{i+1}$,
\begin{equation}\label{g:eq:cycle}
  \Phi_q=\Frf_{y_0}\circ\Frf_{y_1}\circ\dots\circ\Frf_{y_{a-1}}\qquad\text{on }\HH^m(\mathcal Y)_{\hat z},\qquad\Frf_{y_i}\colon\HH^m(\mathcal Y)_{y_{i+1}}\to\HH^m(\mathcal Y)_{y_i}.
\end{equation}

\section{Uniqueness}\label{g:sec:unique}

In this section $n\ge2$ is arbitrary, $\Delta$, $\cT$ satisfy \hyp{U}, an admissible basis is fixed, $p$ is odd, $h\in\dd$ and $p\nmid h(0)$. We show that $p^{-1}\alpha$ is, up to a constant factor, the only horizontal map $H_h^+\to\phi^*H_h^+$, over $A_h$, over its field of fractions, and over a larger ring $\Ab$ that contains the dagger algebra $\Ad$ of $U_h=\{z_1\cdots z_rh\ne0\}$, an open part of the locus where $f$ is non-degenerate. The idea is short. The Frobenius method at $z=0$ shows that a horizontal endomorphism of $H_h^+$ is multiplication by an element of $\Rbar\otimes K$ in the frame $T^+$. Conjugation with $\alpha$ splits it into parts of degree $d$, and a part of degree $d$ would map eigenspaces of Frobenius at the Teichm\"uller points to eigenspaces of another weight, unless $d=0$. This needs a ring in which one can expand at $z=0$ and also evaluate at Teichm\"uller points with $|z_k|=1$. Over $\cO[[z]]\otimes K$ the second is impossible, and for $n=2$ uniqueness fails there (Section~\ref{g:ss:cubic}).

In one variable Dwork \cite[Lemma, pp.~89--90]{Dwork89} proved that a Frobenius matrix that is analytic outside finitely many discs, each smaller than a residue class, is unique up to a constant factor, if the equation is irreducible with regular singularities, exponents in $\Q\cap\Zp$ and at most one singularity in each residue class; see also \cite[Lemma~2.3.6]{Kedlaya}. The principle is the same here: two Frobenius structures differ by a horizontal endomorphism, and one has to show that it is a scalar. The reason is different. Irreducibility is not assumed; it is replaced by the frame at $z=0$ and by the weights of Frobenius at the Teichm\"uller points. No overconvergence is needed over $A_h$. Neither statement contains the other.

The argument by weights is not new either. It is contained in the note \cite[Thm.\ C(3), Cor.\ 4.5]{PurityNote}, which is dated 21 December 2026, was generated by AI systems and is available on the web page of S.~Bai. The note is about the quantum connection of a Fano variety, in one variable $q$. Conjugation with Frobenius acts on the horizontal endomorphisms with eigenvalues that are powers of $p$, as one sees in the fibre at $q=0$; and at a Teichm\"uller point purity excludes all powers except $p^0$. Under the assumptions that the Frobenius structure is overconvergent and pure, the note concludes that the horizontal endomorphisms commute with Frobenius, and that the Frobenius structure is determined by a normalisation at $q=0$. The second half of its Theorem~C(3) contains uniqueness up to a scalar without a normalisation, if the small quantum cohomology is semisimple, $p$ is good and the quantum multiplication by $c_1$ at $q=1$ has a simple spectrum; for $\PP^1\times\PP^1$ it finds Frobenius structures that are not proportional. We learned of the note after the proof below had been written. Its preface asks readers not to build on its arguments before they have been checked, and we do not use them. The differences are the following. There are several parameters here. Purity is a theorem of Part~I and not an assumption. The horizontal endomorphisms of $H_h^+$ are given in the frame $T^+$ by elements of the graded ring $\Rbar\otimes K$, whose part of degree $0$ is $K$. So the exclusion of the other degrees leaves only the scalars, and uniqueness up to a factor needs no normalisation and no condition on a spectrum. Finally, the theorem holds over $A_h$ and its field of fractions without overconvergence, and over the ring $\Ab$, which contains both $A_h$ and the dagger algebra.

\subsection{The ring \texorpdfstring{$\Ab$}{A\_h flat}}\label{g:ss:Ab}
Put
\[
  h':=z_1\cdots z_r\,h,\qquad A_0:=\cO[z,1/h']=\cO[z_1^{\pm1},\dots,z_r^{\pm1},1/h].
\]
We have $h'\in\dd$ and $h'\notin p\Z[z]$. So Proposition~\I{prop:Bh}(a), (b) applies to $h'$. The $\pi$-adic completion $\Bp$ of $A_0$ is a domain, flat over $\cO$, separated and complete; it has $\phi$ and $\vth_k$ with $\vth_k\phi=p\phi\vth_k$, and $\Bp/\pi^t=A_0/\pi^t$ for all $t$. Put $\Ap:=\Bp\otimes_\cO K$. Part (c) of that proposition does not apply, since $h'(0)=0$.

The map $A_0\to\Bp$ is injective: its kernel is $\bigcap_t\pi^tA_0$, which is $0$ by Krull's intersection theorem, because $A_0$ is a noetherian domain and $\pi$ is not a unit in it. Moreover
\begin{equation}\label{g:eq:sat}
  A_0[1/\pi]\cap\pi^t\Bp=\pi^tA_0\qquad(t\in\Z).
\end{equation}
Indeed, if $x=\pi^{-s}a$ with $a\in A_0$ lies in $\pi^t\Bp$, then $a\in\pi^{t+s}\Bp\cap A_0=\pi^{t+s}A_0$, where we may assume $t+s\ge0$. For $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$ we have the homomorphisms $\ev_i\colon\Ap\to\Kq$ with $\ev_i(z)=y_i=\hat z^{p^i}$, $\ev_i\circ\phi=\ev_{i+1}$ and $\ev_i=\sigma^i\circ\ev_0$. They are $K$-linear.

The inclusion $\cO[z,1/h]\subset A_0$ extends to a continuous map $B_h\to\Bp$. Modulo $\pi$ it is the inclusion $\Fp[z,1/\bar h]\subset\Fp[z^{\pm1},1/\bar h]$; since $B_h$ is separated and $\Bp$ is flat, it is injective, as in the proof of Proposition~\I{prop:Bh}(c). It commutes with $\phi$, the $\vth_k$ and the $\ev_i$, because these maps are continuous and agree on $\cO[z,1/h]$. So $A_h\subset\Ap$ with all structures.

\begin{lemma}\label{g:lem:identity}
Let $f\in\Ap$ with $\ev_0(f)=0$ for all $q$ and all $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$. Then $f=0$.
\end{lemma}
\begin{proof}
Suppose $f\ne0$. We may multiply $f$ by a power of $\pi$ and assume $f\in\Bp\smallsetminus\pi\Bp$. Its reduction is $\bar f=a/(z^b\bar h^c)$ with $0\ne a\in\Fp[z]$. The polynomial $a\,\bar h\,z_1\cdots z_r$ is not zero, so it does not vanish at some $\bar z\in\overline{\mathbb F}{}_p^r$, which lies in some $\Fq^r$. Then $\bar z\in(\Fq^\times)^r$, $h(\bar z)\neq0$ and $\bar f(\bar z)\ne0$. Since $\ev_0$ reduces modulo $\pi$ to the evaluation at $\bar z$, we get $\ev_0(f)\notin\pi\Oq$, a contradiction.
\end{proof}

\emph{Laurent series.} For $\varrho\in(0,1)^r$ let $\Lf^\varrho$ be the set of the families $f=\sum_{m\in\Z^r}a_mz^m$, $a_m\in K$, with $|a_m|\varrho^m\to0$, where $\varrho^m=\prod_k\varrho_k^{m_k}$, and $\|f\|_\varrho:=\max_m|a_m|\varrho^m$. As $m\mapsto\varrho^m$ is multiplicative, $\Lf^\varrho$ is a commutative Banach algebra over $K$ for the convolution product, and the coefficient maps $c_m(f):=a_m$ are continuous. For $0<\lambda<1$ put
\[
  \Lf_\lambda:=\bigcap_{\varrho\in(\lambda,1)^r}\Lf^\varrho,\qquad\La:=\bigcup_{\lambda<1}\Lf_\lambda,\qquad
  \cD:=\Bigl\{\sum_{d\in\N^r}t_dz^d:\ |t_d|\,\epsilon^{|d|}\to0\text{ for all }\epsilon<1\Bigr\}.
\]
$\La$ is a ring, $\vth_k(\sum a_mz^m):=\sum m_ka_mz^m$ are derivations of it, and $\phi(\sum a_mz^m):=\sum a_mz^{pm}$ is an endomorphism, which maps $\Lf_\lambda$ into $\Lf_{\lambda^{1/p}}$. The ring $\cD$ of power series that converge on the open unit polydisc contains $\cA=\cO[[z]]\otimes K$ and is contained in every $\Lf_\lambda$, compatibly with $\vth_k$ and $\phi$. A formal counterpart of $\La$ is the field
\[
  \Lf:=K((z_1))((z_2))\cdots((z_r))\supset K[[z]].
\]
Its elements also have coefficients $c_m\in K$, $m\in\Z^r$, which determine them, and $\vth_k$ and $\phi$ extend to it coefficientwise as derivations and as an endomorphism. (Use induction on $r$: a derivation or an endomorphism of a ring $C$ extends coefficientwise to $C((t))$, and $t\,d/dt$ and $t\mapsto t^p$ define a derivation and an endomorphism of $C((t))$.)

\emph{The definition of $\Ab$.} For $m\in\Z^r$ put $\mu(m):=\sum_k\max(0,-m_k)$, so $\mu(m+m')\le\mu(m)+\mu(m')$. For $0<\lambda\le1$ let
\[
  \Tl_\lambda:=\Bigl\{F=\sum_{m\in\Z^r,\,j\ge0}c_{m,j}\,z^mu^j:\ c_{m,j}\in K,\ |c_{m,j}|\,\lambda^{-\mu(m)}\to0\Bigr\},\quad\|F\|_\lambda:=\max|c_{m,j}|\lambda^{-\mu(m)} .
\]
This is a Banach algebra in which $K[z^{\pm1},u]$ is dense, and $\Tl_\lambda\subset\Tl_{\lambda'}\subset\Tl_1=K\langle z^{\pm1},u\rangle$ for $\lambda\le\lambda'$. Put $\Tl^\circ:=\bigcup_{\lambda<1}\Tl_\lambda$. There are two homomorphisms. The first one is
\[
  \rho_1\colon\Tl_1\to\Ap,\qquad\rho_1(F)=\sum c_{m,j}\,z^mh^{-j};
\]
it is continuous and maps series with coefficients in $\pi^t\cO$ into $\pi^t\Bp$. For the second one write $h^{-j}=\sum_{d\in\N^r}\eta_{j,d}z^d\in\Zp[[z]]$, which is possible as $h(0)\in\Zp^\times$. If $\varrho\in(\lambda,1)^r$, then $\|z^m\|_\varrho\le\lambda^{-\mu(m)}$ and $\|h^{-1}\|_\varrho\le1$. So the homomorphism $K[z^{\pm1},u]\to\Lf^\varrho$, $u\mapsto h^{-1}$, is a contraction for $\|\ \|_\lambda$ and extends to $\Tl_\lambda$. The coefficients of the image,
\begin{equation}\label{g:eq:rho2}
  c_m(\rho_2F)=\sum_{m'\le m,\ j\ge0}c_{m',j}\,\eta_{j,m-m'} ,
\end{equation}
do not depend on $\varrho$ or $\lambda$. We get a ring homomorphism $\rho_2\colon\Tl^\circ\to\La$. We define
\[
  \Ab:=\rho_1(\Tl^\circ)\subset\Ap .
\]

\begin{lemma}\label{g:lem:val}
Let $F\in\Tl^\circ$ and $s\in\Z$. If $\rho_1(F)\in\pi^s\Bp$, then $c_m(\rho_2F)\in\pi^s\cO$ for all $m$. If moreover $\rho_1(F)\notin\pi^{s+1}\Bp$, then $c_m(\rho_2F)\notin\pi^{s+1}\cO$ for some $m$. Hence $\ker\rho_2=\ker(\rho_1|_{\Tl^\circ})$.
\end{lemma}
\begin{proof}
We may take $s=0$. Since $|c_{m,j}|\le|c_{m,j}|\lambda^{-\mu(m)}\to0$, only finitely many $c_{m,j}$ are not in $\pi\cO$. Let $F'$ be the sum of the corresponding terms and $F'':=F-F'$. Then $\rho_1(F'')\in\pi\Bp$, and $c_m(\rho_2F'')\in\pi\cO$ by \eqref{g:eq:rho2}. Let $G:=F'(z,h^{-1})\in A_0[1/\pi]$. Its image in $\Ap$ is $\rho_1(F)-\rho_1(F'')\in\Bp$, so $G\in A_0$ by \eqref{g:eq:sat}. The expansion homomorphism $\epsilon\colon A_0\to\cO[[z]][1/z_1\cdots z_r]$ maps $G$ to $\rho_2(F')$. This gives the first statement. If $\rho_1(F)\notin\pi\Bp$, then $G\notin\pi A_0$. The reduction of $\epsilon$ is the map $\Fp[z^{\pm1},1/\bar h]\to\Fp[[z]][1/z_1\cdots z_r]$, which is injective, because it is the identity on $\Fp[z]$ and the target is a domain. So some coefficient of $\epsilon(G)$ is a unit, and $c_m(\rho_2F)\equiv c_m(\epsilon G)$ modulo $\pi$. The last statement follows, since $\Bp$ is $\pi$-adically separated.
\end{proof}

\begin{proposition}\label{g:prop:Ab}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Ab$ is a subring of the domain $\Ap$. It contains $A_h$ and $K[z^{\pm1},1/h]$, and it is stable under $\phi$ and the $\vth_k$.
\item $\Ab$ contains all $\sum c_{m,j}z^mh^{-j}$ with $|c_{m,j}|\,\epsilon^{\sum_k|m_k|+j}\to0$ for some $\epsilon>1$. The set of these elements is the image in $\Ap$ of the weak completion of $A_0$ in the sense of Monsky and Washnitzer \cite{MonskyWashnitzer,vanderPut}, tensored with $K$. It is stable under $\phi$ and the $\vth_k$.
\item The $\ev_i$ map $\Ab$ to $\Kq$ and extend those of $A_h$. An element of $\Ab$ with $\ev_0(f)=0$ for all $\bar z$ as in Lemma~\textup{\ref{g:lem:identity}} is $0$.
\item $\iota(\rho_1F):=\rho_2F$ defines an injective homomorphism $\iota\colon\Ab\to\La$ that commutes with $\phi$ and the $\vth_k$. On $A_h$ it is the inclusion $A_h\subset\cA\subset\cD\subset\La$ of Proposition~\textup{\I{prop:Bh}(c)}.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) $\Tl^\circ$ is a ring, so its image is one. An element of $B_h$ is a sum $\sum_t\pi^tx_t$ with $x_t\in\cO[z,1/h]$, so it is $\rho_1(F)$ with $F\in\cO\langle z,u\rangle\subset\Tl_\lambda$ for every $\lambda$; and polynomials lie in every $\Tl_\lambda$. For the derivations let $\tilde\vth_k:=z_k\partial_{z_k}-(\vth_kh)\,u^2\partial_u$ on $\Tl_\lambda$. As $\vth_kh\in\Z[z]$ and $\mu(m+d)\le\mu(m)$ for $d\in\N^r$, this operator does not increase $\|\ \|_\lambda$. We have $\rho_1\tilde\vth_k=\vth_k\rho_1$, because both sides are continuous and agree on monomials. For $\phi$ write $h(z^p)=h^p+pg$ with $g\in\Z[z]$ and put $v:=\sum_{i\ge0}(-p)^ig^iu^{p(i+1)}\in\Zp\langle z,u\rangle$, so that $\rho_1(v)=\phi(h^{-1})$. For $F\in\Tl_\lambda$ let $\tilde\phi(F):=\sum c_{m,j}z^{pm}v^j$. With $\lambda':=\lambda^{1/p}$ we have $\|z^{pm}v^j\|_{\lambda'}\le\lambda'^{-p\mu(m)}=\lambda^{-\mu(m)}$, so the series converges in $\Tl_{\lambda'}$. Again $\rho_1\tilde\phi=\phi\rho_1$, since both are continuous homomorphisms that agree on $z^{\pm1}$ and $u$.

(b) With $\lambda:=\epsilon^{-1}$ we have $\lambda^{-\mu(m)}\le\epsilon^{\sum|m_k|+j}$, so these elements lie in $\Ab$. The weak completion of $A_0$ consists of the overconvergent series in $z,w,u$ modulo $z_kw_k-1$ and $uh-1$. The monomial $z^aw^bu^j$ is mapped to $z^{a-b}h^{-j}$, and $|a|+|b|\ge\sum_k|a_k-b_k|$, so the image is the set described. The stability under the $\vth_k$ is clear. The map $\phi$ sends $z^mh^{-j}$ to $z^{pm}\phi(h^{-1})^j$. With $h(z^p)=h^p+pg$ as in (a), $\phi(h^{-1})=\sum_{i\ge0}(-p)^ig^ih^{-p(i+1)}$. If $\epsilon'>1$ and $\epsilon'^{\,p+\deg g}<p$, then the terms of this series, multiplied out, satisfy the bound $|c_{m,j}|\,\epsilon'^{\sum|m_k|+j}\le\epsilon'^{\,p}$. So $\phi$ maps the elements that satisfy the condition with $\epsilon$ to such elements with $\epsilon'$, if in addition $\epsilon'^{\,p}\le\epsilon$.

(c) follows from Section~\ref{g:ss:Ab} and Lemma~\ref{g:lem:identity}, as $\Ab\subset\Ap$. (d) $\iota$ is well defined and injective by Lemma~\ref{g:lem:val}. The maps $\rho_2\tilde\vth_k$ and $\vth_k\rho_2$, and also $\rho_2\tilde\phi$ and $\phi\rho_2$, are continuous from $\Tl_\lambda$ to $\Lf^\varrho$ for $\varrho\in(\lambda^{1/p},1)^r$ and agree on monomials. Here one uses $\rho_2(v)=\phi(h^{-1})$: the coefficient maps of $\Lf^\varrho$ are continuous, so the series for $v$ has the same sum in $\Lf^\varrho$ as in $\Zp[[z]]$. For $f\in A_h$ write $f=\rho_1(F)$ with $F\in K\langle z,u\rangle$. Then $\iota(f)$ and the image of $f$ in $\cA$ both have the coefficients \eqref{g:eq:rho2}.
\end{proof}

In terms of functions, $\Ab$ consists of the restrictions to $\{|z_k|=1,\,|h|=1\}$ of analytic functions on $\{\lambda\le|z_k|\le1,\,|h|=1\}$ for some $\lambda<1$. We do not use this.

\subsection{Horizontal endomorphisms near \texorpdfstring{$z=0$}{z=0}}
An \emph{expansion pair} is one of the pairs
\[
  (\cD_0,\mathsf N)=(K[[z]],\Lf)\qquad\text{or}\qquad(\cD_0,\mathsf N)=(\cD,\La).
\]
In both cases $\cA\subset\cD_0\subset K[[z]]$, $\cD_0\subset\mathsf N$, the elements of $\mathsf N$ are determined by their coefficients $c_m$, $m\in\Z^r$, and $c_m(\vth_kf)=m_kc_m(f)$. Let $\mathsf S$ be an $A_h$-algebra with derivations $\vth_k$ and an endomorphism $\phi$ that extend those of $A_h$. We call $\mathsf S$ \emph{expandable} if for one of the pairs there is an injective homomorphism $\iota\colon\mathsf S\to\mathsf N$ that commutes with $\vth_k$ and $\phi$ and is the inclusion $A_h\subset\cD_0\subset\mathsf N$ on $A_h$. The following rings are expandable:
\begin{itemize}
\item $A_h$, $\cA$, $K[[z]]$, and the fields $\Frac(A_h)$ and $\Frac(K[[z]])$, for the first pair. For the fields use that $\Lf$ is a field, that $\phi$ is injective on $K[[z]]$, and that derivations and injective endomorphisms extend uniquely to the field of fractions;
\item $\cD$, $\La$ and $\Ab$, for the second pair, by Proposition~\ref{g:prop:Ab}(d).
\end{itemize}

For an $A_h$-algebra $\mathsf S$ with derivations as above, $H^+_h\otimes_{A_h}\mathsf S$ carries $\nabla_k(x\otimes c)=\nabla_kx\otimes c+x\otimes\vth_kc$, and $\phi^*H_h^+\otimes_{A_h}\mathsf S$ carries the extension of $(\phi^*\nabla)_k$. \emph{Horizontal} means: linear and compatible with these operators for all $k$. The map $\alpha\colon H_h^+\to\phi^*H_h^+$ is horizontal and bijective: the first statement is Theorem~\I{thm:T6}(f) for the differential base $B_h$ (Proposition~\I{prop:Bh}(a)), restricted to $H_h^+$, and the second one is Theorem~\I{thm:Hh}(d). We abbreviate $\Rbar_K:=\Rbar\otimes K$, write $\mu_\delta$ for the multiplication by $\delta\in\Rbar_K$, and $\Lambda':=\Lambda\circ\Gam$ on $\Rbar_K$.

\begin{lemma}\label{g:lem:frame}
Let $(\cD_0,\mathsf N)$ be an expansion pair. The map $T^+$ of \Ieq{eq:Tplus} restricts to an isomorphism $T^+_{\cD_0}\colon\Rbar_K\otimes_K\cD_0\to H^+_h\otimes_{A_h}\cD_0$ with $\nabla_kT^+=T^+(\vth_k+N_k)$. With $\phi^*T^+_{\cD_0}:=T^+_{\cD_0}\otimes_{\cD_0,\phi}\cD_0$ we have $p^{-1}\alpha\circ T^+_{\cD_0}=\phi^*T^+_{\cD_0}\circ\Lambda'$. The same holds after base change to $\mathsf N$; we write $T^+_{\mathsf N}$ and $\phi^*T^+_{\mathsf N}$.
\end{lemma}
\begin{proof}
The $\nabla^\beta[1]$ are an $\cA$-basis of $H$ (Theorem~\I{thm:T4}(d)). First, the entries of $T$ and $T^{-1}$ in the bases $N^\beta$ and $\nabla^\beta[1]$ lie in $\cD_0$. For $\cD_0=K[[z]]$ there is nothing to show. For $\cD_0=\cD$ this is Proposition~\I{prop:convergence}: the coefficients of the entries of $T^{-1}$ grow at most like a power of $|d|$, so these entries are in $\cD$; the determinant $w$ of $T^{-1}$ is a unit of $\cO[[z]]\subset\cD$, and $T=w^{-1}\operatorname{adj}(T^{-1})$.

So $T$ restricts to an isomorphism $R_K\otimes\cD_0\to H\otimes_\cA\cD_0$. By Theorem~\I{thm:summand}, $H=H^+\oplus P'$. As these modules are projective and $\cD_0\subset K[[z]]$, Proposition~\I{prop:Hhp}(a) gives $H^+\otimes_\cA\cD_0=(H\otimes_\cA\cD_0)\cap\Hhp$. In the same way $n_0R_K\otimes\cD_0=(R_K\otimes\cD_0)\cap(n_0R_K)[[z]]$. By definition $T$ maps $(n_0R_K)[[z]]$ onto $\Hhp$. Hence $T$ maps $n_0R_K\otimes\cD_0$ onto $H^+\otimes_\cA\cD_0$, which is $H_h^+\otimes_{A_h}\cD_0$ by Theorem~\I{thm:Hh}(b). Now compose with $n_0\colon\Rbar_K\to n_0R_K$. The differential equation holds in $\Hhp$. The matrix of $T\otimes_\phi1$ in the bases $N^\beta$ and $\nabla^\beta[1]\otimes1$ is $\phi(T)=T(z^p)$; so $\phi^*T^+_{\cD_0}$ becomes the map $\phi^*T^+$ of \cite{Cr1} over $K[[z]]$. Since $\phi^*H_h^+\otimes_{A_h}K[[z]]=\phi^*\Hhp$ (Theorem~\I{thm:Hh}(b) and Proposition~\I{prop:Hhp}(b)) and $\phi^*H_h^+$ is projective, the last formula is \Ieq{eq:main}. The differential equation extends to $\mathsf N$ by the Leibniz rule. The last formula extends by base change, because $\cD_0\to\mathsf N$ commutes with $\phi$, so that $T^+_{\mathsf N}\otimes_{\mathsf N,\phi}\mathsf N=\phi^*T^+_{\cD_0}\otimes_{\cD_0}\mathsf N$.
\end{proof}

\begin{proposition}\label{g:prop:endo}
Let $\mathsf S$ be expandable, for the pair $(\cD_0,\mathsf N)$, and let $\End^\nabla(\mathsf S)$ be the $K$-algebra of the horizontal endomorphisms of $H_h^+\otimes_{A_h}\mathsf S$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For $e\in\End^\nabla(\mathsf S)$ there is a unique $\delta(e)\in\Rbar_K$ with $e_{\mathsf N}=T^+_{\mathsf N}\circ\mu_{\delta(e)}\circ(T^+_{\mathsf N})^{-1}$, where $e_{\mathsf N}$ is the base change along $\iota$. The map $\delta\colon\End^\nabla(\mathsf S)\to\Rbar_K$ is an injective homomorphism of $K$-algebras. It is bijective if $\iota(\mathsf S)\supset\cD_0$.
\item Suppose that $\alpha$ is bijective over $\mathsf S$, and for $e\in\End^\nabla(\mathsf S)$ let $\phi^*e:=e\otimes_{\mathsf S,\phi}\mathsf S$, an endomorphism of $\phi^*H_h^+\otimes_{A_h}\mathsf S$. Then $\delta(\End^\nabla(\mathsf S))$ is a graded subspace of $\Rbar_K$, and if $\delta(e)$ is homogeneous of degree $d$, then
\begin{equation}\label{g:eq:twist}
  \phi^*(e)\circ\alpha=p^{-d}\,\alpha\circ e .
\end{equation}
\end{enumerate}
\end{proposition}
\begin{proof}
An $\mathsf S$-linear endomorphism $e$ of $H_h^+\otimes_{A_h}\mathsf S$ is horizontal if and only if $e_{\mathsf N}$ is, because $[\nabla_k,e]$ lies in $\End(H_h^+)\otimes_{A_h}\mathsf S$, which is contained in $\End(H_h^+)\otimes_{A_h}\mathsf N$.

(a) $e_{\mathsf N}$ is horizontal, so $D:=(T^+_{\mathsf N})^{-1}e_{\mathsf N}T^+_{\mathsf N}\in\End_K(\Rbar_K)\otimes_K\mathsf N$ commutes with $\vth_k+N_k$. Applied to constants this says $\vth_k(D)=DN_k-N_kD$. For the coefficients $D_m\in\End_K(\Rbar_K)$ we get
\[
  (m_k+\ad N_k)\,D_m=0\qquad(m\in\Z^r,\ k=1,\dots,r).
\]
$N_k$ is nilpotent on $\Rbar_K$, so $\ad N_k$ is nilpotent, as a difference of two commuting nilpotent operators. Hence $D_m=0$ for $m\ne0$, and $D=D_0$ is constant and commutes with all $N_k$. The ring $R$ is generated by the classes $n_i$, and $n_i=\sum_k\ell^{(k)}_iN_k$ by \Ieq{eq:niNk}. So $D_0$ commutes with all multiplications, $D_0(x)=xD_0(1)$, and $\delta(e):=D_0(1)$ has the required property. It is clear that $\delta$ is a homomorphism and that $\delta(e)$ is unique. If $\delta(e)=0$, then $e_{\mathsf N}=0$, and $e=0$ because $\End(H_h^+)$ is a finitely generated projective $A_h$-module and $\iota$ is injective. If $\iota(\mathsf S)\supset\cD_0$, then $T^+_{\cD_0}\mu_\delta(T^+_{\cD_0})^{-1}$ is defined over $\mathsf S$ for every $\delta\in\Rbar_K$, and it is horizontal since $\mu_\delta$ commutes with $\vth_k+N_k$.

(b) Put $\Psi(e):=\alpha^{-1}\circ\phi^*(e)\circ\alpha$. As $\iota\phi=\phi\iota$, base change along $\phi\colon\mathsf N\to\mathsf N$ of $e_{\mathsf N}T^+_{\mathsf N}=T^+_{\mathsf N}\mu_{\delta(e)}$ gives $(\phi^*e)_{\mathsf N}\,\phi^*T^+_{\mathsf N}=\phi^*T^+_{\mathsf N}\,\mu_{\delta(e)}$. With Lemma~\ref{g:lem:frame},
\[
  \Psi(e)_{\mathsf N}=T^+_{\mathsf N}\,\Lambda'^{-1}\mu_{\delta(e)}\Lambda'\,(T^+_{\mathsf N})^{-1}=T^+_{\mathsf N}\,\mu_{\Lambda^{-1}(\delta(e))}\,(T^+_{\mathsf N})^{-1},
\]
because $\Lambda$ is a ring automorphism of $\Rbar_K$ and multiplications commute. So $\Psi(e)$ is horizontal, and $\delta(\Psi(e))=\Lambda^{-1}(\delta(e))$. Hence $\delta(\End^\nabla(\mathsf S))$ is stable under $\Lambda^{-1}$, which has the distinct eigenvalues $p^{-d}$ on the parts of degree $d$; so it is graded. If $\delta(e)$ has degree $d$, then $\Psi(e)=p^{-d}e$ by the injectivity of $\delta$, which is \eqref{g:eq:twist}.
\end{proof}

\subsection{The argument with weights}
\begin{proposition}\label{g:prop:weights}
Let $e\in\End_{\Ap}(H_h^+\otimes_{A_h}\Ap)$, $0\ne g\in\Ap$ and $d\ge1$ with
\begin{equation}\label{g:eq:twist-g}
  g\cdot\phi^*(e)\circ\alpha=p^{-d}\,\phi(g)\cdot\alpha\circ e\qquad\text{as maps }H_h^+\otimes\Ap\to\phi^*H_h^+\otimes\Ap .
\end{equation}
Then $e=0$.
\end{proposition}
\begin{proof}
Let $q=p^a$ and $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$; then $\bar z\in\mathcal U(\Fq)$ since $h\in\dd$. By Theorem~\I{thm:points}(a), $H_h^+\otimes_{\ev_i}\Kq=H^+_{y_i}$. Since $\ev_i\circ\phi=\ev_{i+1}$, the base change of $\phi^*H_h^+$ along $\ev_i$ is $H^+_{y_{i+1}}$, and that of $\alpha$ is the map $\alpha_i$ (Proposition~\I{prop:Bh}(b)), which is bijective by Theorem~\I{thm:points}(b). Moreover $\ev_a=\ev_0$. Let $e_i$ be the endomorphism of $H^+_{y_i}$ induced by $e$, and $g_i:=\ev_i(g)=\sigma^i(g_0)$. Then $\phi^*(e)$ induces $e_{i+1}$ and $\phi(g)$ is mapped to $g_{i+1}$, so
\[
  g_i\,e_{i+1}\alpha_i=p^{-d}g_{i+1}\,\alpha_ie_i\qquad(i\in\Z/a).
\]
Suppose $g_0\ne0$. Then all $g_i\ne0$, and going once around the cycle we get, since the factors $g_{i+1}/g_i$ cancel,
\[
  e_0\,\alpha^{(a)}=q^{-d}\,\alpha^{(a)}\,e_0\qquad\text{on }H^+_{\hat z}.
\]
With $A:=q^{-1}\alpha^{(a)}|_{H^+_{\hat z}}$ this is $Ae_0=q^de_0A$, hence $P(A)e_0=e_0P(q^dA)$ for every polynomial $P$. Let $P$ be the characteristic polynomial of $A$. Then $e_0P(q^dA)=0$. By Theorem~\I{thm:purity}(a) and Theorem~\I{thm:cohom}(b), see also Theorem~C(i) of Part~I, the eigenvalues of $A$ are algebraic numbers all of whose complex conjugates have the absolute value $q^{(n-1)/2}$. If $P(q^dA)$ were not invertible, there would be eigenvalues $\beta$, $\beta'$ of $A$ with $\beta'=q^d\beta$, and an embedding of $\Q(\beta,\beta')$ into $\C$ would give $q^{(n-1)/2}=q^{d+(n-1)/2}$, which is false for $d\ge1$. So $e_0=0$.

Thus $ge$ has the image $0$ in $\End(H^+_{\hat z})$ for all such $\bar z$. The module $\End_{A_h}(H_h^+)\otimes_{A_h}\Ap$ is a direct summand of some $\Ap^m$, compatibly with base change along $\ev_0$. So $ge=0$ by Lemma~\ref{g:lem:identity}, and $e=0$ since $\Ap$ is a domain and the module is torsion-free.
\end{proof}

\subsection{The theorem}
\begin{theorem}\label{g:thm:unique}
Let $\Delta$, $\cT$ satisfy \hyp{U}, $n\ge2$, let $p$ be odd, $h\in\dd$ and $p\nmid h(0)$. Let $\mathsf S$ be one of the rings $A_h$, $\Frac(A_h)$, $\Ab$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Every horizontal endomorphism of $H_h^+\otimes_{A_h}\mathsf S$ is the multiplication by an element of $K$.
\item Every horizontal map $H_h^+\otimes_{A_h}\mathsf S\to\phi^*H_h^+\otimes_{A_h}\mathsf S$ is $c\,p^{-1}\alpha$ with $c\in K$. It is an isomorphism if and only if $c\ne0$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Let $e\in\End^\nabla(\mathsf S)$ and $\delta(e)=\sum_d\delta_d$ with $\delta_d\in\Rbar_{d}\otimes K$. By Proposition~\ref{g:prop:endo}(b) there are $e^{(d)}\in\End^\nabla(\mathsf S)$ with $\delta(e^{(d)})=\delta_d$, and they satisfy \eqref{g:eq:twist}. Let $d\ge1$.

If $\mathsf S=\Ab$, then \eqref{g:eq:twist} holds over $\Ab\subset\Ap$, and Proposition~\ref{g:prop:weights} with $g=1$ says that $e^{(d)}$ is $0$ after base change to $\Ap$. So $e^{(d)}=0$, because $\End(H_h^+)$ is projective and $\Ab\subset\Ap$. If $\mathsf S=\Frac(A_h)$, choose $0\ne g\in A_h$ such that $e':=g\,e^{(d)}$ maps $H_h^+$ into itself. Then $\phi^*(e')=\phi(g)\,\phi^*(e^{(d)})$, and \eqref{g:eq:twist} gives $g\,\phi^*(e')\alpha=p^{-d}\phi(g)\,\alpha e'$ in the torsion-free module $\Hom_{A_h}(H_h^+,\phi^*H_h^+)$, hence \eqref{g:eq:twist-g} over $\Ap$. So $e'=0$ and $e^{(d)}=0$. The case $\mathsf S=A_h$ follows from this one, as $H_h^+\subset H_h^+\otimes\Frac(A_h)$.

So $\delta(e)=\delta_0\in\Rbar_0\otimes K$, and $\Rbar_0=\Z$ since $n_0\ne0$ in the torsion-free ring $R$ (Lemma~\I{lem:Rn}(b)). The multiplication by $c:=\delta_0\in K$ has the same image under $\delta$, and $\delta$ is injective.

(b) If $F$ is horizontal, then $(p^{-1}\alpha)^{-1}\circ F$ is a horizontal endomorphism, so it is some $c\in K$ by (a). The last statement holds because $H_h^+\neq0$.
\end{proof}

The proof for $A_h$ and $\Frac(A_h)$ does not use Proposition~\I{prop:convergence}; for $\Ab$ it is used through Lemma~\ref{g:lem:frame}. What is used from the theory of weights is that $H^+_{\hat z}$ is pure (Theorem~\I{thm:purity}(a)), not that $P^+_{\bar z}$ has integral coefficients or is the whole factor $P^W_{\bar z}$.

\begin{corollary}\label{g:cor:determined}
Let $U'$ be the matrix of a horizontal isomorphism $H_h^+\otimes_{A_h}\mathsf S\to\phi^*H_h^+\otimes_{A_h}\mathsf S$, where $\mathsf S$ is one of the rings of Theorem~\textup{\ref{g:thm:unique}}, in the frame $T^+$, over $\Lf$ or $\La$. Then $U'=c\,\Lambda\circ\Gam$ with $c\in K^\times$. In particular, for $n=4$ we have $\Lambda^{-1}U'(1)=c\,(1+\chi\,\zeta_p(3)\,\pt)$. For all these isomorphisms the components of this element of degrees $1$ and $2$ vanish, and the ratio of its component in $K\,\pt$ to that of degree $0$ is $\chi\,\zeta_p(3)$.
\end{corollary}
\begin{proof}
By Theorem~\ref{g:thm:unique}(b) the isomorphism is $c\,p^{-1}\alpha$, and by Lemma~\ref{g:lem:frame} the matrix of $p^{-1}\alpha$ is $\Lambda\circ\Gam$.
\end{proof}

\subsection{Bounded power series are not enough}\label{g:ss:cubic}
Over $\cA=\cO[[z]]\otimes K$ Proposition~\ref{g:prop:endo} and Lemma~\ref{g:lem:frame} hold, but the analogue of Theorem~\ref{g:thm:unique} is false in general. For $n=4$ it is false for every $\Delta$ and $\cT$: by Proposition~\ref{g:prop:bounded} there is a horizontal endomorphism $e$ over $\cA$ with $\delta(e)=\pt$. The simplest example is in dimension $2$. For the cubic curves (Example (iii) of Section~\I{ss:ring-examples}) $\Rbar_K=K\oplus K\mathsf H$, and in Section~\I{sec:open}, question 2, the horizontal endomorphisms $e_c=T^+\circ\mu_{1+c\mathsf H}\circ(T^+)^{-1}$, $c\in K$, of $H^+$ over $\cA$ are written down: in the basis $(\omega,\nabla\omega)$ the entries of $e_c-1$ are, up to sign, $c\,h$ times $\varpi_0^2$, $\varpi_0\,\vth\varpi_0$ and $(\vth\varpi_0)^2$, where $h=1+27z$ and
\[
  \varpi_0=\sum_{d\ge0}(-1)^d\frac{(3d)!}{d!^3}z^d .
\]
The argument of Proposition~\ref{g:prop:weights} breaks down because there is no homomorphism $\cA\to\Kq$ over $K$ with $z\mapsto\hat z$ if $\bar z\ne0$: the minimal polynomial of the unit $\hat z$ over $K$ is a unit of $\cO[[z]]$. At $\bar z=0$, the only Teichm\"uller point at which bounded series can be evaluated, $q^{-1}\alpha^{(a)}$ is $\operatorname{diag}(1,q)$ on $K\oplus K\mathsf H$, which is not pure, and $\mu_{\mathsf H}$ does satisfy $A\mu_{\mathsf H}=q\,\mu_{\mathsf H}A$.

Theorem~\ref{g:thm:unique} says that $e_c$ with $c\ne0$ is not defined over $\Frac(A_h)$ or over $\Ab$. So $\varpi_0^2\notin\Frac(A_h)$ and $\varpi_0^2\notin\iota(\Ab)$. (By the equation $h\vth^2\varpi_0=-z(27\vth+6)\varpi_0$, if $\varpi_0^2$ were in $\iota(\Ab)$, then so would be $\varpi_0\vth\varpi_0=\frac12\vth(\varpi_0^2)$ and $(\vth\varpi_0)^2=\frac12\vth^2(\varpi_0^2)+h^{-1}z(27\varpi_0\vth\varpi_0+6\varpi_0^2)$.) For $p\ge5$ the first of these statements can be checked directly. Suppose $f_2\varpi_0^2=f_1$ with $f_1,f_2\in A_h$, $f_2\neq0$. After scaling, $f_2\in B_h\smallsetminus\pi B_h$. The series $f_1=f_2\varpi_0^2$ has coefficients in $\cO$ and is not $0$ modulo $\pi$. As $B_h/\pi\to\Fp[[z]]$ is injective, $f_1\in B_h\smallsetminus\pi B_h$. So the reduction $\bar\varpi_0$ has $\bar\varpi_0^2\in\Fp(z)$. If $d=d_0+pd_1$ with $0\le d_0<p$, then $\frac{(3d)!}{d!^3}\equiv\frac{(3d_0)!}{d_0!^3}\cdot\frac{(3d_1)!}{d_1!^3}$ modulo $p$. For $3d_0<p$ this is the theorem of Lucas. For $3d_0\ge p$ there is a carry in the addition $d+d+d$ in base $p$ and in $d_0+d_0+d_0$, so both sides are $0$ by Kummer's theorem. Hence $\bar\varpi_0(z)=\overline W(z)\,\bar\varpi_0(z)^p$, where $\overline W$ is the reduction of the truncation of $\varpi_0$ at degree $p-1$. As $(3d)!/d!^3$ is divisible by $p$ for $p/3<d<p$, and the coefficient of $z$ is $-6$, we have $1\le\deg\overline W<p/3$. If $\bar\varpi_0^2=a/b$ in lowest terms, then $a^{(p-1)/2}\,\overline W=b^{(p-1)/2}$ up to a constant. So $a$ is constant and $\deg\overline W$ is a multiple of $\frac{p-1}2$. This is impossible, because $1\le\deg\overline W\le\frac{p-1}3$.

\section{The family and the two parts of its cohomology}\label{g:sec:family}

From now on $n=4$. Section~\I{ss:cy3} attaches to each point $\bar z$ over a finite field a Calabi--Yau threefold $\hat X_{\bar z}$. We put these threefolds into one family over $\mathbb S$ and split the relative cohomology $H^3$ into a toric part and a part that comes from the boundary.

\subsection{The monomial section}
\begin{lemma}\label{g:lem:section}
There are $c_1,\dots,c_r\in\Z^{N+1}$ with $c_k\cdot\ell^{(k')}=\delta_{kk'}$ and $c_{k,0}=0$. The Laurent monomials $a_i(z):=\prod_kz_k^{c_{k,i}}$ satisfy
\[
  a(z)^{\ell^{(k)}}=z_k\qquad\text{and}\qquad a_0(z)=1 .
\]
If $c'_1,\dots,c_r'$ is another choice with $c'_k\cdot\ell^{(k')}=\delta_{kk'}$ and $a'$ is the corresponding vector, then there are Laurent monomials $\lambda,\tau_1,\dots,\tau_4$ in $z$ with $a_i'=\lambda\,\tau^{v_i}a_i$, so that $\sum a_i'x^{v_i}=\lambda\sum a_i(\tau x)^{v_i}$.
\end{lemma}
\begin{proof}
By Lemma~\I{lem:rho} there are $c_k$ with the first property, and the vectors orthogonal to $\LL$ are the integral combinations of the rows $(\vh_{0,j},\dots,\vh_{N,j})$, $j=0,\dots,4$. The row with $j=0$ is $(1,\dots,1)$. So we may replace $c_k$ by $c_k-c_{k,0}(1,\dots,1)$. Then $a(z)^{\ell^{(k)}}=\prod_{k'}z_{k'}^{c_{k'}\cdot\ell^{(k)}}=z_k$. For the last statement write $c'_k-c_k$ as the combination of the rows with coefficients $y_{k,0},\dots,y_{k,4}$, and put $\lambda=\prod_kz_k^{y_{k,0}}$, $\tau_j=\prod_kz_k^{y_{k,j}}$.
\end{proof}

We fix the $c_k$ of the lemma and put
\[
  f_z:=\sum_{i=0}^Na_i(z)x^{v_i}=1+\sum_{i\ge1}a_i(z)x^{v_i}.
\]
Another choice of the $c_k$ with $c_{k,0}=0$ changes $f_z$ by the translation $x\mapsto\tau x$ of the torus $\mathbb T:=\Gm^4$, because then $\lambda=1$. All constructions below are compatible with this translation.

\subsection{The family}
Let $\Sigma''$ be a fan as in Proposition~\I{prop:mpcp}. It is complete, simplicial and projective and refines the normal fan of $\Delta$; its rays are generated by the lattice points $u$ of $\partial\Delta^*$; and all its cones of dimension at most $3$ are unimodular. For $\tau\in\Sigma''$ let $G(\tau)$, $U_\tau$, $O_\tau$ and $V(\tau)$ be as in Section~\I{sec:zeta}: the face of $\Delta$ that belongs to $\tau$, the affine chart, the orbit and the orbit closure. We write $V(u)$ for $V(\R_{\ge0}u)$. These schemes are used here over $\Z$, with $U_\tau=\Spec\Z[\tau^\vee\cap\Z^4]$. The toric scheme $\PP_{\Sigma''}$ is proper and flat over $\Z$. It is projective: strictly convex support functions of $\Sigma''$ form an open cone given by rational inequalities, so there is one with integral values on $\Z^4$; it is the support function of a lattice polytope $P''$ with the normal fan $\Sigma''$, and $\PP_{\Sigma''}=\operatorname{Proj}\bigoplus_{k\ge0}\Z[kP''\cap\Z^4]$. Indeed for a vertex $v$ of $P''$, with the cone $\tau$ of $\Sigma''$, the part of degree $0$ of the localisation at the element $x^v$ of degree $1$ is $\Z[\tau^\vee\cap\Z^4]$; and a power of every monomial of positive degree is a product of such $x^v$, so these charts cover. For $\tau\in\Sigma''$ let $m_\tau$ be a vertex of $G(\tau)$, and
\[
  g_\tau:=x^{-m_\tau}f_z .
\]
Every $u\in\tau$ attains its minimum on $\Delta$ at $m_\tau$, so $g_\tau$ is a regular function on $U_\tau\times\mathbb S$. For $\tau,\tau'\in\Sigma''$ with $\rho=\tau\cap\tau'$ the forms in $\rho$ have the same values at $m_\tau$ and $m_{\tau'}$, so $g_{\tau'}/g_\tau=x^{m_\tau-m_{\tau'}}$ is a unit on $U_\rho\times\mathbb S$. Hence the zero schemes of the $g_\tau$ glue to a closed subscheme $\cX\subset\PP_{\Sigma''}\times\mathbb S$. For $\sigma\in\Sigma''$ and lattice points $u$ of $\partial\Delta^*$ put
\[
  \cX_\sigma:=\cX\cap(V(\sigma)\times\mathbb S),\qquad\cDD_u:=\cX\cap(V(u)\times\mathbb S),\qquad\cZ:=\cX\cap(\mathbb T\times\mathbb S)=\{f_z=0\}.
\]
We use the same letters for base changes of $\mathbb S$, in particular to $U_h$ and $S$, and write $\cX_s$, $\cDD_{u,s}$, $\cZ_s$ for the fibres over a point $s$.

\begin{proposition}\label{g:prop:family}
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\sigma\in\Sigma''$ the scheme $\cX_\sigma$ is smooth and projective over $\mathbb S$, of relative dimension $3-\dim\sigma$ or empty. $\cX$ is contained in the union of the charts $U_\tau\times\mathbb S$ with $\dim\tau\le3$.
\item $\cX\smallsetminus\cZ=\bigcup_u\cDD_u$ is a relative divisor with normal crossings and smooth components, and $\cZ$ is smooth and affine over $\mathbb S$.
\item The fibres of $\cX\to\mathbb S$ are geometrically connected with $H^1(\cX_s,\cO)=H^2(\cX_s,\cO)=0$. The Poincar\'e residue
\begin{equation}\label{g:eq:Omega}
  \Omega:=\Res\Bigl(\frac1{f_z}\,\frac{dx_1\wedge\dots\wedge dx_4}{x_1\cdots x_4}\Bigr)
\end{equation}
extends from $\cZ$ to a nowhere vanishing section of $\Omega^3_{\cX/\mathbb S}$. So the fibres are Calabi--Yau threefolds.
\item Let $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$. The fibre of $\cX$ over $\bar z$, with its divisors, is the threefold $\hat X_{\bar z}$ of Section~\textup{\I{ss:cy3}} with the divisors $D_u$. The fibre $\cX_{\hat z}$ over the Teichm\"uller point $\hat z\in\mathbb S(W(\Fq))$ is a smooth projective lift of $\hat X_{\bar z}$, and the $\cDD_{u,\hat z}$ are lifts of the $D_u$ that form a relative divisor with normal crossings.
\end{enumerate}
\end{proposition}
\begin{proof}
Let $s\in\mathbb S$ with residue field $\kappa$, of any characteristic. The coordinates $z_k(s)$ are not $0$, and $h(z(s))\neq0$ implies $\dd\kappa=\kappa$. So $f_{z(s)}$ is non-degenerate (Proposition~\I{prop:nondeg}). Proposition~\I{prop:closure} applies to it and to $\Sigma''$, because the cones with $\dim G(\tau)\ge1$ have dimension at most $3$ and are unimodular. We apply it over an algebraic closure $\bar\kappa$ of $\kappa$; the zero schemes of the $g_\tau$ commute with this extension.

(a) If $\dim\tau=4$, then $G(\tau)$ is a vertex $v_i$ and $g_\tau$ restricts to the unit $a_i(z)$ on $O_\tau\times\mathbb S$. So a point of $\cX$ in $U_\tau\times\mathbb S$ lies in the chart of a proper face of $\tau$. This proves the second statement. Now let $\tau$ have dimension $c\le3$, with generators $u_1,\dots,u_c$, and choose coordinates $y_1,\dots,y_c,y_{c+1}^{\pm1},\dots,y_4^{\pm1}$ on $U_\tau$ such that $y_i=0$ is the equation of $V(u_i)$ for $i\leq c$. Let $\sigma$ be a face of $\tau$. The scheme $Y:=(V(\sigma)\cap U_\tau)\times\mathbb S$ is smooth over $\mathbb S$ with integral fibres. On the fibre over $s$ the function $g_\tau$ is not $0$, since on $O_\sigma$ it is a monomial times $f_{G(\sigma)}$, whose coefficients are not $0$. So $g_\tau$ is not a zero divisor on the fibres of $Y$, and its zero scheme $\cX_\sigma\cap Y$ is flat over $\mathbb S$ \cite[\S22]{Matsumura}. Consider a geometric point $x$ of the fibre of this zero scheme over $s$, in the orbit of a face $\tau'$ of $\tau$ with $\sigma\subset\tau'$. The $y_i$, $i\le c$, that vanish at $x$ are those with $u_i\in\tau'$. Their differentials and that of $g_\tau$ are linearly independent at $x$: by Proposition~\I{prop:closure}(b) the zero scheme of $g_\tau$ on the fibre of $U_\tau$ is smooth of dimension $3$, so $dg_\tau\neq0$ at $x$, and by part~(c) of that proposition the $y_i$ with $u_i\in\tau'$ are part of a system of local parameters of it at $x$. The $y_i$ with $u_i\in\sigma$ are among them. So the fibres are smooth of dimension $3-\dim\sigma$, or empty. A flat scheme of finite presentation with smooth fibres is smooth \cite[17.5.1]{EGAIV4}. Where $g_\tau$ is a unit there is nothing to show. Finally $\cX_\sigma$ is closed in $\PP_{\Sigma''}\times\mathbb S$, which is projective over $\mathbb S$.

(b) Let $x$ be a point of $\cX\cap(O_\tau\times\mathbb S)$. The functions $y_1,\dots,y_c$ vanish at $x$. So on the fibre through $x$ the differentials of $g_\tau,y_1,\dots,y_c$ are linearly independent at $x$, by the statement used in (a). So there is $j>c$ with $\partial g_\tau/\partial y_j\ne0$ at $x$. The three functions $y_i$, $i\ne j$, define a morphism from a neighbourhood of $x$ in $\cX$ to $\Af^3_{\mathbb S}$ that is \'etale at $x$, and $\bigcup_u\cDD_u$ is there the inverse image of $y_1\cdots y_c=0$. The scheme $\cZ$ is closed in $\mathbb T\times\mathbb S$.

(c) Let $D_\PP=\sum_uV(u)$. For every $\tau\in\Sigma''$ and every generator $u$ of $\tau$ we have $\langle u,m_\tau\rangle=-1$, the minimum of $u$ on $\Delta$. So $D_\PP$ is a Cartier divisor, $x^{-m_\tau}$ generates $\cO(-D_\PP)$ on $U_\tau$, and multiplication by $f_{z(s)}$ is an isomorphism of $\cO(-D_\PP)$ with the ideal of $\cX_s$ in $\PP_{\Sigma'',\kappa}$. The proof of Proposition~\I{prop:Xhat}(b) shows that $H^i(\PP_{\Sigma''},\cO)=0$ for $i>0$ and $H^i(\PP_{\Sigma''},\cO(-D_\PP))=0$ for $i<4$ over any field; its arguments involve only the fan. The exact sequence $0\to\cO(-D_\PP)\to\cO\to\cO_{\cX_s}\to0$ gives $H^0(\cX_s,\cO)=\kappa$ and $H^1(\cX_s,\cO)=H^2(\cX_s,\cO)=0$, and the same over an algebraic closure of $\kappa$. So the fibres are geometrically connected. For the $3$-form use the coordinates of (a). We have $dx_1\wedge\dots\wedge dx_4/(x_1\cdots x_4)=\pm\bigwedge_idy_i/y_i$. As $\langle u_i,\cdot\rangle$ has on $\Delta$ the minimum $-1$, and this is attained at $m_\tau$, we have $x^{-m_\tau}=\epsilon\,y_1\cdots y_c$ with a monomial $\epsilon$ in the $y_i^{\pm1}$, $i>c$. So
\[
  \frac1{f_z}\bigwedge_{i=1}^4\frac{dx_i}{x_i}=\pm\frac{\epsilon}{g_\tau}\cdot\frac{dy_1\wedge\dots\wedge dy_4}{y_{c+1}\cdots y_4},
\]
which has a pole of order one along $\cX$ and no other pole on $U_\tau\times\mathbb S$, and its residue generates $\Omega^3_{\cX/\mathbb S}$.

(d) $a(\bar z)$ is a vector $\bar a$ with $\bar a^{\ell^{(k)}}=\bar z_k$, and by Lemma~\I{lem:abar}(a) another choice changes $\hat X_{\bar z}$ only by a translation with an element of the torus over $\Fq$. Moreover $h(\hat z)$ is a unit of $W(\Fq)$, since $h(\bar z)\neq0$. Now use (a) and (b).
\end{proof}

\subsection{The toric part and the boundary part}
We work over $S$, a smooth affine scheme over $K$. Put
\begin{equation}\label{g:eq:parts}
\begin{gathered}
  \cE:=H^3_\dR(\cX/S),\\
  \cEp:=\bigcap_u\ker\bigl(\cE\to H^3_\dR(\cDD_u/S)\bigr),\qquad\cEb:=\ker\bigl(\cE\to H^3_\dR(\cZ/S)\bigr).
\end{gathered}
\end{equation}
We call $\cEp$ the \emph{toric part} and $\cEb$ the \emph{boundary part}. For a $2$-face $\Theta$ of $\Delta$ let $\Theta^*$ be the dual edge of $\Delta^*$, and let $l^*$ be the number of lattice points in the relative interior.

\begin{proposition}\label{g:prop:split}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\cEp$ and $\cEb$ are horizontal direct summands of $\cE$, and their formation commutes with passage to the fibres. We have $\cE=\cEb\oplus\cEp$, and each of the two is the orthogonal complement of the other for the cup product $\cE\times\cE\to H^6_\dR(\cX/S)$.
\item $\rank\cEp=r^+$ and $\rank\cEb=2\sum_\Theta l^*(\Theta)\,l^*(\Theta^*)$, where $\Theta$ runs over the $2$-faces of $\Delta$.
\item The restriction to $\cZ$ maps $\cEp$ isomorphically onto the image $\cEp_\cZ$ of $\cE\to H^3_\dR(\cZ/S)$, which is a horizontal direct summand. The image of $H^3_\dR(\mathbb T\times S/S)$ in $H^3_\dR(\cZ/S)$ meets $\cEp_\cZ$ in $0$, and this is true on every fibre over a closed point.
\item $\Omega\in\cEp$. For every closed point $s$ and every embedding of its residue field into $\C$ the space $\cEb_s\otimes\C$ is the complexification of a rational sub-Hodge structure of $H^3(\cX_s(\C),\Q)$ of type $(2,1)+(1,2)$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{g:lem:GM}(a), (c) the modules $H^3_\dR(\cX/S)$, $H^3_\dR(\cDD_u/S)$ and $H^3_\dR(\cZ/S)$, the restriction maps between them and the cup products are compatible with passage to the fibres; the modules are locally free, and the maps are horizontal. So by Lemma~\ref{g:lem:GM}(d) $\cEp$ and $\cEb$ are horizontal direct summands with
\[
  \cEp_s=\bigcap_u\ker\bigl(H^3_\dR(\cX_s)\to H^3_\dR(\cDD_{u,s})\bigr),\qquad\cEb_s=\ker\bigl(H^3_\dR(\cX_s)\to H^3_\dR(\cZ_s)\bigr).
\]
By Lemma~\ref{g:lem:GM} and Poincar\'e duality on the fibres, $H^6_\dR(\cX/S)$ is a line bundle with connection, and the cup product on $\cE$ is a perfect horizontal pairing with values in it. Let $s$ be a closed point. We embed its residue field, a finite extension of $K$, into $\C$, and use (D4) to pass to singular cohomology. Put $X=\cX_s(\C)$, $D_u=\cDD_{u,s}(\C)$, $Z=\cZ_s(\C)$.

\emph{Step 1: $\cEb_s$ and $\cEp_s$ are orthogonal complements.} By (H2), $\mathcal W:=\ker(H^3(X,\Q)\to H^3(Z,\Q))$ is the sum of the images of the Gysin maps $H^1(D_u)(-1)\to H^3(X)$. The Gysin map is the transpose of the restriction $H^3(X)\to H^3(D_u)$ for the pairings on $X$ and on $D_u$, which is perfect also if $D_u$ is not connected. So $\mathcal W^\perp$ is the intersection of the kernels of the restrictions. In particular $\mathcal W$ and $\mathcal W^\perp$ are rational sub-Hodge structures of $H^3(X,\Q)$.

\emph{Step 2: $\cEb_s\cap\cEp_s=0$.} By Proposition~\ref{g:prop:family}(c), $h^{0,1}(X)=0$, so $H^1(X)=H^5(X)=0$, and every class in $H^3(X,\C)$ is primitive. If $x\in\mathcal W_\C\cap\mathcal W_\C^\perp$, then its components $x^{i,j}$ are in $\mathcal W_\C\cap\mathcal W^\perp_\C$ as well, and so are their complex conjugates. Hence $\int_Xx^{i,j}\,\overline{x^{i,j}}=0$, and $x^{i,j}=0$ by (H3).

Since the pairing is perfect, $\cE_s=\cEb_s\oplus\cEp_s$. This holds at every closed point. A section of a locally free sheaf on $S$ that vanishes at all closed points is $0$, so $\cEb$ and $\cEp$ are orthogonal. The map $\cEb\oplus\cEp\to\cE$ of locally free modules is bijective at all closed points, hence an isomorphism. Finally $\cEp\subset(\cEb)^\perp$ are direct summands of the same rank, hence equal, and likewise for $\cEb$.

(b) $S$ is connected, so we may compute at one closed point. Choose $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\neq0$ for some $q=p^a$, and let $s=\hat z$. By Proposition~\ref{g:prop:family}(d), $\cX_{\hat z}$ and the $\cDD_{u,\hat z}$ are smooth and projective over $W(\Fq)$ with special fibres $\hat X_{\bar z}$ and $D_u$. Choose an embedding $\Kq\to\C$. By (H1) over $\Spec W(\Fq)$, the dimension of the kernel of $H^3(X,\Q)\to\bigoplus_uH^3(D_u,\Q)$ is the dimension of the kernel of $H^3(\hat X_{\bar z},\Ql)\to\bigoplus_uH^3(D_u,\Ql)$ in $\ell$-adic cohomology over $\overline{\mathbb F}_q$. By Lemma~\I{lem:weight-ss} this kernel is $\gr^W_3H^3_c(Z_{\bar z})$, and its dimension is $\deg P^W_{\bar z}=r^+$ by Theorem~\I{thm:fourfold}(b). In the same way $\rank\cE=\dim H^3(\hat X_{\bar z},\Ql)=r^++2\sum_\Theta l^*(\Theta)l^*(\Theta^*)$.

(c) The first statement follows from (a) and the constancy of ranks. At a closed point, $\cEp_{\cZ,s}$ is the image of a pure Hodge structure of weight $3$ in $H^3(Z)$, while $W_5H^3((\C^\times)^4)=0$. Indeed the $3$-forms $\dlog x_i\wedge\dlog x_j\wedge\dlog x_k$ are logarithmic on $(\PP^1)^4$, so their classes lie in $F^3$, and they are $(2\pi i)^3$ times rational classes. They span the cohomology. So $H^3((\C^\times)^4,\C)=F^3=\overline{F^3}$, and in the graded piece of weight $w<6$ we have $F^3\cap\overline{F^3}=0$. Since morphisms of mixed Hodge structures are strictly compatible with the weight filtrations \cite[2.3.5]{HodgeII}, the image of $H^3((\C^\times)^4)$ meets $W_3H^3(Z)$, and in particular $\cEp_{\cZ,s}$, in $0$. For the global statement we need that $H^3_\dR(\mathbb T\times S/S)\to H^3_\dR(\cZ/S)$ commutes with passage to the fibres. The complex of global relative forms on $\mathbb T\times S$ is graded by the characters of $\mathbb T$, and only its part of degree $0$ has cohomology. So $H^3_\dR(\mathbb T\times S/S)$ is free on the four classes $\dlog x_i\wedge\dlog x_j\wedge\dlog x_k$, which are horizontal, because these absolute forms are closed, and the same holds on every fibre. As $\cZ$ is affine of relative dimension $3$, $H^3_\dR(\cZ/S)$ is the cokernel of $d$ on the global relative $2$-forms, which commutes with passage to the fibres; this agrees with Lemma~\ref{g:lem:GM}(c), since both identifications are restrictions of forms. The map in question is the restriction of global forms, and it is horizontal by Lemma~\ref{g:lem:GM}(a). So by Lemma~\ref{g:lem:GM}(d), $\cEp_\cZ$ and the image of $H^3_\dR(\mathbb T\times S/S)$ are local direct summands whose formation commutes with passage to the fibres. So a section of their intersection vanishes at all closed points, and it is $0$.

(d) The restriction of $\Omega$ to $\cDD_u$ is a relative $3$-form on a scheme of relative dimension $2$, so it is $0$. The Gysin maps are morphisms of Hodge structures from $H^1(D_u)(-1)$, whose types are $(2,1)$ and $(1,2)$.
\end{proof}

So $\cEp$ is all of $\cE$ if and only if $l^*(\Theta)\,l^*(\Theta^*)=0$ for all $2$-faces $\Theta$. We call $\Delta$ \emph{favourable} in this case. This is also the condition that $H^2(\PP_\Sigma,\Q)\to H^2(X,\Q)$ is surjective, for a non-degenerate anticanonical hypersurface $X\subset\PP_\Sigma$: by Batyrev's formula \cite[Thm.\ 4.4.2]{Batyrev} (where the last sum runs over the $2$-faces of the polytope that is dual to the Newton polytope of $X$; the arXiv version has a misprint in this index) and Lemma~\I{lem:Rbar1}(c), $h^{1,1}(X)=\rank\Rbar_1+\sum_\Theta l^*(\Theta)l^*(\Theta^*)$, and by the proof of that lemma the image is $\Rbar_1\otimes\Q$. The quintic and the octic are favourable. The decomposition depends on $\Sigma''$ only in the following weak sense: the image $\cEp_\cZ\subset H^3_\dR(\cZ/S)$, which is isomorphic to $\cEp$, does not. Indeed, at every closed point it is $W_3H^3(\cZ_s)$, the part of lowest weight, because $W_mH^m$ of the complement of a divisor with normal crossings is the image of $H^m$ of the compactification (\cite[Cor.\ 3.2.17]{HodgeII}, (H2)).

\section{Dwork cohomology and the toric part}\label{g:sec:ident}

We identify the interior part $H^+_B$ of Dwork's cohomology over $B=K[z,1/h]$, after restriction to $S$, with the toric part $\cEp$ of $H^3$ of the family. The map is a formal Laplace transform followed by the residue along $\cZ$. Over $\C$ the connection between the module of the cone and the cohomology of the hypersurface is well known: see Batyrev \cite{Batyrev93}, Stienstra \cite{Stienstra97}, and Iritani \cite{Iritani}. Theorem~6.9 there identifies the ambient part of the quantum cohomology of the mirror with the part of $H^{n-1}$ of the hypersurface that restricts to $0$ on the toric boundary, and Theorem~6.13 identifies this part with the submodule of the hypergeometric system that is generated by the interior points. This is the analogue over $\C$ of the map $j$ below. We need an isomorphism over $\OS$ that is explicit on the elements of Dwork's module, with control of the elements that come from the torus.

\subsection{An algebraic model of the interior part}
Since $h\in\dd$, Proposition~\I{prop:dd} and Theorem~\I{thm:T3} apply to $B$: the module $H_B$ is projective of rank $V=4!\vol(\Delta)$, and $H_B\otimes_BB'=H_{B'}$ for every $B$-algebra $B'$.

\begin{proposition}\label{g:prop:model}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H_B^+=\sum_\beta B\,\nabla^\beta\omega$ is stable under the $\nabla_k$ and is a direct summand of $H_B$ of rank $r^+$.
\item $H_B^+\otimes_BA_h=H_h^+$ in $H_B\otimes_BA_h=H_h$, with the connection and the class $\omega$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) For the first statement we repeat the proof of Proposition~\I{prop:Hplus-gen}, which uses only formal identities. Recall that $\nabla_k$ is induced by $\sum_ic_{k,i}\DD_i$ for any $c_k\in\Z^{N+1}$ with $c_k\cdot\ell^{(k')}=\delta_{kk'}$, where $\DD_i=\tvth_i+\pi e_i$ and $\tvth_i$ is the derivation $\tvth_i(ce_m)=((\ell_i\cdot\vth)c+\psi(m)_ic)e_m$ of $S_B$; that the $\DD_i$ commute with each other and with the $D_j$; and that $\DD_i$ acts on $H_B$ as $\sum_k\ell^{(k)}_i\nabla_k$. Over $B$ and $\OS$, which are not complete, we take this as the definition of $\nabla_k$; the identities are checked as in Part~I, and the definition is compatible with the base changes to $K[[z]]$ and $A_h$. For $u\in\N^{N+1}$ and $e^u:=\prod_ie_i^{u_i}$ we have $\tvth_i(e^u)=u_ie^u$, so $(\DD_i-u_i)e^u=\pi e^{u+\eps_i}$. By induction
\[
  \pi^{|u|+1}e_0e^u=\prod_{i\ge1}\prod_{l=0}^{u_i-1}(\DD_i-l)\,\prod_{l=1}^{u_0}(\DD_0-l)\,(\pi e_0).
\]
As $e_m=e^{\psi(m)}$, these elements span $e_0S_B$ over $B$. So the image of $e_0S_B$ in $H_B$ is contained in $\sum_\beta B\,\nabla^\beta\omega$. It is stable under the $\nabla_k$, because $\DD_i(e_0x)=e_0(\DD_i+\delta_{i0})x$, and it contains $\omega$. So the two are equal, and
\begin{equation}\label{g:eq:e0S}
  H_B^+\ \text{ is the image of }\ e_0S_B\ \text{ in }\ H_B .
\end{equation}

Let $P:=H_B/H_B^+$. By Lemma~\I{lem:fitting-diff} the Fitting ideals of $P$ are stable under the $\vth_k$. An ideal of $B=K[z]_h$ that is stable under the $\vth_k$ is generated by its intersection with $K[z]$, which is again stable. The monomials are simultaneous eigenvectors of the $\vth_k$ with different systems of eigenvalues, and $K$ has characteristic $0$. So a stable ideal of $K[z]$ is spanned by monomials. Hence $\Fitt_j(P)$ is generated by an ideal $\mathfrak b_j\subset K[z]$ that is spanned by monomials.

As $h(0)\ne0$ we have $B\subset K[[z]]$. By right exactness $H_B\otimes_BK[[z]]=\Hhat$, and the image of $H_B^+\otimes_BK[[z]]$ is the span of the $\nabla^\beta\omega$, that is, $\Hhp$ (Proposition~\I{prop:Hhp}(a)). This is a direct summand of $\Hhat$ of rank $r^+$. So $P\otimes_BK[[z]]$ is free of rank $t:=V-r^+$. It follows that $\mathfrak b_j=0$ for $j<t$, and that $\mathfrak b_t$ generates the unit ideal of $K[[z]]$. So $\mathfrak b_t$ contains an element with non-zero constant term, and then it contains $1$. By Quoted result~\I{q:fitting}, $P$ is projective of rank $t$.

(b) $H_B\otimes_BA_h=H_h$ is the base change of $H_B$. By (a), $H_B^+$ is a direct summand of $H_B$, so $H_B^+\otimes_BA_h$ is a direct summand of $H_h$. It is the $A_h$-span of the $\nabla^\beta\omega$, which is $H_h^+$ by Theorem~\I{thm:Hh}(a).
\end{proof}

Put $H_S^+:=H_B^+\otimes_B\OS$. By the proposition it is a horizontal direct summand of $H_{\OS}$ of rank $r^+$, and by \eqref{g:eq:rings}
\begin{equation}\label{g:eq:same-model}
  H_S^+\otimes_{\OS}\mathsf S=H_h^+\otimes_{A_h}\mathsf S\qquad\text{for }\mathsf S=A_h[1/(z_1\cdots z_r)],\ \Ab,\ \Ap .
\end{equation}

\subsection{The Laplace transform}
Let $f=f_z$ be as in Section~\ref{g:sec:family}, and write $\frac{dx}x=\frac{dx_1\wedge\dots\wedge dx_4}{x_1\cdots x_4}$. By Theorem~\I{thm:SB}(f), $e_m\mapsto a(z)^{\psi(m)}x^m$ is an isomorphism of $S_{\OS}$ with the monoid ring $\OS[x^M]$, whose elements we write $\sum_kx_0^kg_k$ with Laurent polynomials $g_k$ in $x_1,\dots,x_4$ supported in $k\Delta$. We use it as an identification. Then
\begin{equation}\label{g:eq:translate}
\begin{gathered}
  W_0=x_0f,\qquad W_j=x_0\,x_j\partial_{x_j}f,\qquad D_0=x_0\partial_{x_0}+\pi x_0f,\qquad D_j=x_j\partial_{x_j}+\pi x_0(x_j\partial_{x_j}f),\\
  e_0=x_0,\qquad\omega=[\pi x_0],\qquad\nabla_k=\vth_k+\pi x_0\,\vth_k(f),
\end{gathered}
\end{equation}
where $j\geq1$ and $\vth_k$ acts on coefficients. The last formula describes the lift $\sum_ic_{k,i}\DD_i$ of $\nabla_k$ to $S_{\OS}$, with the $c_k$ of Lemma~\ref{g:lem:section}. From now on $\nabla_k$ on $S_{\OS}$ is this lift; it preserves $e_0S_{\OS}$. We have $\sum_ic_{k,i}(\ell_i\cdot\vth)=\vth_k$, and $\vth_k(a^{\psi(m)})=(c_k\cdot\psi(m))\,a^{\psi(m)}$, and $\sum_ic_{k,i}e_i=x_0\sum_ic_{k,i}a_ix^{v_i}=x_0\vth_k(f)$.

Let $S^{\ge1}\subset\OS[x^M]$ be the span of the $x_0^kx^m$ with $k\ge1$, let $\mathcal V:=(\mathbb T\times S)\smallsetminus\cZ$, and define
\[
  \mathsf P\colon S^{\ge1}\to\cO(\mathcal V),\qquad\mathsf P(x_0^kg):=(k-1)!\,(-\pi)^{-k}\,g\,f^{-k}.
\]
This is $\int_0^\infty x_0^kg\,e^{\pi x_0f}\,dx_0/x_0$, computed formally. We write $[\eta]$ for the class of a relative $4$-form $\eta$ in $H^4_\dR(\mathcal V/S)$.

\begin{lemma}\label{g:lem:laplace}
On $S^{\ge1}$ we have $\mathsf P\circ D_0=0$, $\mathsf P\circ D_j=x_j\partial_{x_j}\circ\mathsf P$ for $j\geq1$, and $\mathsf P\circ\nabla_k=\vth_k\circ\mathsf P$. Hence $\xi\mapsto[\mathsf P(\xi)\frac{dx}x]$ kills $\sum_{j=0}^4D_jS^{\ge1}$ and is compatible with $\nabla_k$ and the Gauss--Manin connection.
\end{lemma}
\begin{proof}
$D_0(x_0^kg)=kx_0^kg+\pi x_0^{k+1}fg$ is mapped to $k!\,(-\pi)^{-k}gf^{-k}+\pi\,k!\,(-\pi)^{-k-1}gf^{-k}=0$. For $j\ge1$, $D_j(x_0^kg)=x_0^kx_j\partial_{x_j}g+\pi x_0^{k+1}g\,x_j\partial_{x_j}f$ is mapped to
\[
  (k-1)!\,(-\pi)^{-k}\bigl(f^{-k}x_j\partial_{x_j}g-k\,g\,f^{-k-1}x_j\partial_{x_j}f\bigr)=x_j\partial_{x_j}\mathsf P(x_0^kg).
\]
With \eqref{g:eq:translate} the same computation with $\vth_k$ in place of $x_j\partial_{x_j}$ gives the third formula. Let $\iota_j$ be the contraction with $x_j\partial_{x_j}$. Then $x_j\partial_{x_j}(\varphi)\frac{dx}x=d\bigl(\varphi\,\iota_j\tfrac{dx}x\bigr)$, so its class is $0$. On $H^4_\dR(\mathcal V/S)$ the Gauss--Manin connection is $[\varphi\frac{dx}x]\mapsto[\vth_k(\varphi)\frac{dx}x]$ by Lemma~\ref{g:lem:GM}(b), as $\mathcal V$ is affine.
\end{proof}

The formula $\mathsf P\circ D_j=x_j\partial_{x_j}\circ\mathsf P$ holds on $S^{\geq1}$ only. The element $1\in S_{\OS}$ is not in the domain of $\mathsf P$, and $D_j(1)=\pi W_j$ is not mapped to an exact form in general:
\begin{equation}\label{g:eq:W-images}
  \mathsf P(W_0)=-\pi^{-1},\qquad\mathsf P(W_j)\frac{dx}x=-\pi^{-1}\,\frac{x_j\partial_{x_j}f}f\,\frac{dx}x=-\pi^{-1}\,\dlog f\wedge\iota_j\frac{dx}x\quad(j\ge1).
\end{equation}
So $[\mathsf P(\cdot)\frac{dx}x]$ does not descend to a map on $H_{\OS}$. The next lemma describes what it computes over a field.

\begin{lemma}\label{g:lem:laplace-iso}
Let $k\supset K$ be a field and $f=\sum_ia_ix^{v_i}$ with $a_i\in k$ a Laurent polynomial with Newton polytope $\Delta$. Then $\xi\mapsto[\mathsf P(\xi)\frac{dx}x]$ induces an isomorphism
\[
  S^{\ge1}_k\Big/\sum_{j=0}^4D_jS^{\ge1}_k\ \longrightarrow\ H^4_\dR(\Gm^4\smallsetminus\{f=0\}).
\]
\end{lemma}

For non-degenerate $f$ this is a theorem of Batyrev \cite[\S7]{Batyrev93}, who works over $\C$. We need only that the map is injective, and give a proof.

\begin{proof}
Let $\Sigma'$ be a complete unimodular fan that refines the normal fan of $\Delta$ \cite[\S11.1]{CLS}, $\PP'$ its toric variety over $k$, $D'$ the toric boundary, and $D_\Delta:=\sum_u(-\min_\Delta u)V(u)$, where $u$ runs over the generators of the rays. The closure $X'$ of $\{f=0\}$, with multiplicities, satisfies $\operatorname{div}(f)=X'-D_\Delta$. Put $\mathcal V':=\PP'\smallsetminus X'$. The results on toric varieties quoted in (1) and (2) are stated over $\C$. They hold over $k$, because $\PP'$ and $D_\Delta$ are defined over $\Q$ and the cohomology of coherent sheaves commutes with extension of the field.

(1) For a Laurent polynomial $g$ the function $gf^{-k}$ is a section of $\cO(kX')$ if and only if $g$ is a section of $\cO(kD_\Delta)$, that is, if the support of $g$ is contained in $k\Delta$ \cite[Prop.\ 4.3.3]{CLS}. A regular function on $\mathcal V'$ has poles only along the support of $X'$, so it is a section of $\cO(kX')$ for some $k$. Hence $\mathfrak A:=\Gamma(\mathcal V',\cO)=\bigcup_kf^{-k}\langle x^m:m\in k\Delta\rangle$.

(2) $\cO(kD_\Delta)$ is generated by global sections, so its higher cohomology vanishes \cite[Thm.\ 9.2.3]{CLS}, and $H^i(\mathcal V',\cO)=\varinjlim_kH^i(\PP',\cO(kX'))=0$ for $i>0$, since the inclusion $\mathcal V'\to\PP'$ is affine and cohomology commutes with direct limits.

(3) The sheaf $\Omega^1_{\PP'}(\log D')$ is free with the basis $\dlog x_j$ \cite[\S5]{BatyrevCox}, \cite[\S15]{Danilov}. By (D1) for the divisor $D'\cap\mathcal V'$ in $\mathcal V'$ and by (2), the cohomology of $\Gm^4\smallsetminus\{f=0\}$ is that of the complex $\mathfrak A\otimes\bigwedge^\bullet\langle\dlog x_j\rangle$. In degree $4$ this gives $\mathfrak A/\sum_{j\ge1}x_j\partial_{x_j}\mathfrak A$.

(4) $\mathsf P\colon S_k^{\ge1}\to\mathfrak A$ is surjective; the constants are in the image because $1=f/f$. Its kernel is $D_0S_k^{\ge1}$. By the computation in the proof of Lemma~\ref{g:lem:laplace}, which holds for every $f$ over $k$, it contains this space. Conversely let $\xi=\sum_{k=1}^{L}x_0^kg_k$ with $\mathsf P(\xi)=0$. If $L=1$, then $\xi=0$. If $L\ge2$, multiplication with $f^L$ shows that $f$ divides $g_L$, say $g_L=fg'$. Newton polytopes are additive and that of $f$ is $\Delta$, so the Newton polytope of $g'$ is contained in $(L-1)\Delta$. Then $\xi-\pi^{-1}D_0(x_0^{L-1}g')$ is in the kernel and has degree at most $L-1$ in $x_0$. Now use induction.

(5) By the same computation, $\mathsf P(D_jS_k^{\ge1})=x_j\partial_{x_j}\mathfrak A$ for $j\ge1$. With (3) and (4) the lemma follows.
\end{proof}

\subsection{Residues of interior classes}
\begin{lemma}\label{g:lem:interior}
Let $s$ be a closed point of $S$, with residue field $k$, and let $\xi\in e_0S_k$, that is, $\xi$ is a combination of monomials $x_0^kx^m$ with $m$ in the interior of $k\Delta$. Put $\eta:=\mathsf P(\xi)\frac{dx}x$. Then the residue of $[\eta]$ along $\cZ_s$ lies in the image $\cEp_{\cZ,s}$ of $\cEp_s$ in $H^3_\dR(\cZ_s)$.
\end{lemma}
\begin{proof}
Let $\PP^\circ\subset\PP_{\Sigma'',k}$ be the union of the $U_\tau$ with $\dim\tau\le3$, a smooth open subset that contains $\cX_s$. We show that $\eta$ is a regular $4$-form on $\PP^\circ\smallsetminus\cX_s$. In the coordinates of the proof of Proposition~\ref{g:prop:family}, $f=x^{m_\tau}g_\tau$, and
\[
  x^mf^{-k}\,\frac{dx}x=\pm\,x^{m-km_\tau}\,g_\tau^{-k}\,\bigwedge_i\frac{dy_i}{y_i}.
\]
(The monomials in $e_0S_k$ are the $x_0^kx^m$ with $m\in(k-1)\Delta$. As $\Delta$ is reflexive, these $m$ are the lattice points in the interior of $k\Delta$.) The order of $x^{m-km_\tau}$ along $V(u_i)$, $i\le c$, is $\langle u_i,m\rangle-k\langle u_i,m_\tau\rangle=\langle u_i,m\rangle+k$, since $u_i$ has its minimum $-1$ on $\Delta$ at $m_\tau$. As $m$ is an interior lattice point of $k\Delta$ and $\min_{k\Delta}u_i=-k$, this integer is at least $1$. So the form has no pole along the $V(u_i)$.

So $\eta$ is a global section of $\Omega^4$ on the smooth fourfold $\PP^\circ\smallsetminus\cX_s$. It is closed, and it defines a class $[\eta]\in H^4_\dR(\PP^\circ\smallsetminus\cX_s)$, its image under the map $H^0(\Omega^4)\to H^4_\dR$ that is induced by the inclusion $\Omega^4[-4]\to\Omega^\bullet$. This map is compatible with pull-backs. Let $\rho:=\Res[\eta]\in H^3_\dR(\cX_s)$ be the residue along $\cX_s$. The divisor $V(u)\cap\PP^\circ$ is smooth and meets $\cX_s$ transversally in $\cDD_{u,s}$, and $g_\tau$ restricts to an equation of $\cDD_{u,s}$. So the restriction to $V(u)\cap\PP^\circ$ maps the complex of logarithmic forms with poles along $\cX_s$ to that with poles along $\cDD_{u,s}$, and it commutes with the Poincar\'e residue. Hence
\[
  \rho|_{\cDD_{u,s}}=\Res\bigl([\eta|_{V(u)\cap\PP^\circ\smallsetminus\cDD_{u,s}}]\bigr)=0,
\]
because $\eta$ restricts to a $4$-form on a variety of dimension $3$. So $\rho\in\cEp_s$. In the same way the residue commutes with the restriction to the open subset $\mathbb T$, and $\Res_{\cZ_s}[\eta]=\rho|_{\cZ_s}$.
\end{proof}

\subsection{The isomorphism}
\begin{theorem}\label{g:thm:ident}
There is a horizontal isomorphism of $\OS$-modules
\[
  j\colon H_S^+\longrightarrow\cEp\subset H^3_\dR(\cX/S)\qquad\text{with}\qquad j(\omega)=-\Omega .
\]
It is the only horizontal map with this value at $\omega$. For $\xi\in e_0S_{\OS}$ the restriction of $j[\xi]$ to $\cZ$ is the residue of $[\mathsf P(\xi)\frac{dx}x]$. Moreover $\cEp=\DS\cdot\Omega$.
\end{theorem}
\begin{proof}
\emph{Construction.} Let $\varrho\colon S^{\ge1}\to H^3_\dR(\cZ/S)$ be the residue along $\cZ$ of $[\mathsf P(\cdot)\frac{dx}x]$. It is $\OS$-linear and horizontal and kills $\sum_{j=0}^4D_jS^{\ge1}$, by Lemmas~\ref{g:lem:laplace} and~\ref{g:lem:GM}(a). It is compatible with passage to the fibres. Indeed $\mathbb T\times S$, $\mathcal V$ and $\cZ$ are affine, so $H^4_\dR(\mathcal V/S)$, the cohomology of degree $4$ of the global relative forms on $\mathbb T\times S$ with logarithmic poles along $\cZ$, and $H^3_\dR(\cZ/S)$ are cokernels of $d$ in the top degree, and their formation commutes with $\otimes\,k(s)$. The first two agree by (D1), and on logarithmic forms the residue is given by a formula that commutes with base change.

An element of a finitely generated projective $\OS$-module that vanishes in the fibres at all closed points of $S$ is $0$, because the intersection of the maximal ideals of $\OS$ is $0$. By Lemma~\ref{g:lem:interior} the values of $\varrho$ on $e_0S_{\OS}$ are in $\cEp_\cZ$ at every closed point. The quotient $H^3_\dR(\cZ/S)/\cEp_\cZ$ is projective. So $\varrho(e_0S_{\OS})\subset\cEp_\cZ$.

\emph{$\varrho$ is zero on $e_0S_{\OS}\cap\sum_jD_jS_{\OS}$.} An element $\xi$ of this space is of the form $\sum_jD_j\eta_j+\pi\sum_jc_jW_j$ with $\eta_j\in S^{\ge1}$ and $c_j\in\OS$, because $D_j(1)=\pi W_j$. We have $\varrho(D_j\eta_j)=0$. By \eqref{g:eq:W-images}, $\varrho(W_0)=0$, as $\frac{dx}x$ has no pole along $\cZ$, and $\varrho(W_j)=-\pi^{-1}\bigl(\iota_j\frac{dx}x\bigr)|_\cZ$ for $j\ge1$. So $\varrho(\xi)$ is in the image of $H^3_\dR(\mathbb T\times S/S)$. It is also in $\cEp_\cZ$. By Proposition~\ref{g:prop:split}(c) it is $0$ at every closed point, hence $\varrho(\xi)=0$.

So $\varrho$ induces a horizontal map $H_S^+\to\cEp_\cZ$, and $j$ is its composite with the inverse of $\cEp\cong\cEp_\cZ$. Here we use that $H_S^+$ is the image of $e_0S_{\OS}$ in $H_{\OS}$, by \eqref{g:eq:e0S}. From $\mathsf P(\pi x_0)=-1/f$ and \eqref{g:eq:Omega} we get $\varrho(\pi x_0)=-\Omega|_\cZ$. By Proposition~\ref{g:prop:split}(d), $\Omega\in\cEp$; so $j(\omega)=-\Omega$.

\emph{$j$ is injective on fibres.} Let $s$ be a closed point with residue field $k$, and let $\xi\in e_0S_k$ represent a class in $H_S^+\otimes k$ that is mapped to $0$. Then the residue of $[\mathsf P(\xi)\frac{dx}x]$ along the smooth hypersurface $\cZ_s$ is $0$. By (D3) this class comes from $H^4_\dR(\Gm^4)=k\cdot[\frac{dx}x]$, so it is a multiple of $[\mathsf P(W_0)\frac{dx}x]=-\pi^{-1}[\frac{dx}x]$. By Lemma~\ref{g:lem:laplace-iso}, $\xi-cW_0\in\sum_jD_jS_k^{\ge1}$ for some $c\in k$. As $\pi W_0=D_0(1)$, $\xi$ has the class $0$ in $H_k=H_{\OS}\otimes k$. The map $H_S^+\otimes k\to H_{\OS}\otimes k$ is injective, because $H_S^+$ is a direct summand. So the class of $\xi$ in $H^+_S\otimes k$ is $0$.

\emph{End of the proof.} $H_S^+$ and $\cEp$ are projective of the same rank $r^+$, by Propositions~\ref{g:prop:model} and~\ref{g:prop:split}(b), and $j$ is injective on the fibres at all closed points. So $j$ is an isomorphism. By Proposition~\ref{g:prop:model}(a), $H_S^+=\DS\cdot\omega$. This gives the uniqueness and the last statement.
\end{proof}

\begin{remark}\label{g:rem:pi}
On the integral form of Part I (Theorem~\I{thm:T3}(f)), where $e_m$ corresponds to $\pi^{\deg m}e_m$, the class of $x_0^kx^m$, with $m$ in the interior of $k\Delta$, is mapped by $j$ to a class whose restriction to $\cZ$ is the residue of $(k-1)!\,(-1)^k\,x^mf^{-k}\frac{dx}x$. So no power of $\pi$ is left. The value $-1$ of the constant belongs to the normalisation of $\mathsf P$ and of the residue. It is a constant because $a_0(z)=1$. For another monomial section, and with $\Omega$ replaced by the residue of $\frac1f\frac{dx}x$, one would get the factor $-a_0(z)$. The constant term in $x$ of the expansion $\sum_{k\ge0}(-1)^k\bigl(\sum_{i\ge1}a_i(z)x^{v_i}\bigr)^k$ of $1/f_z$ is
\[
  \sum_{d}(-1)^{\ell_0\cdot d}\frac{(-\ell_0\cdot d)!}{\prod_{i\ge1}(\ell_i\cdot d)!}\,z^d=\varpi_0(z),
\]
the holomorphic solution \Ieq{eq:period}. So $\Omega$ is the usual normalisation of the holomorphic $3$-form.
\end{remark}

\section{Frobenius on the toric part}\label{g:sec:frob}

Let $\cE^\dagger:=\cE\otimes_{\OS}\Ad$, and similarly for $\cEp$ and $\cEb$. The schemes $\cX$, $\cDD_u$ and the inclusions $\cDD_u\subset\cX$ are base changes from $\mathbb S$, so they are defined over $\Zp$. By Lemma~\ref{g:lem:rig} for $\cX\to U_h$ and $m=3$ we have the horizontal isomorphism $\Frf\colon\phi^*\cE^\dagger\to\cE^\dagger$. The conjectures of \cite{CdOvS,CdOK} are about the inverse of the Frobenius in the normalisation in which the composite of its $a$ steps at a Teichm\"uller point of degree $a$ has the numerator of the zeta function as its characteristic polynomial; see Section~\ref{g:ss:dictionary}(1). So we put
\begin{equation}\label{g:eq:G}
  \Gin:=p^3\,\Frf^{-1}\colon\cE^\dagger\to\phi^*\cE^\dagger .
\end{equation}
This is a horizontal isomorphism. By \eqref{g:eq:cycle}, at a Teichm\"uller point $\hat z$ of degree $a$, that is, for $\bar z\in(\Fq^\times)^r$ with $q=p^a$,
\begin{equation}\label{g:eq:G-cycle}
  \Gin^{(a)}:=\Gin_{y_{a-1}}\circ\dots\circ\Gin_{y_0}=q^3\,\Phi_q^{-1}\qquad\text{on }\cE_{\hat z}=H^3_\cris(\hat X_{\bar z}/W(\Fq))\otimes\Kq .
\end{equation}

\begin{proposition}\label{g:prop:Fstable}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\Frf(\phi^*\cEp{}^\dagger)=\cEp{}^\dagger$ and $\Frf(\phi^*\cEb{}^\dagger)=\cEb{}^\dagger$. So $\cE^\dagger=\cEb{}^\dagger\oplus\cEp{}^\dagger$ is a decomposition of $F$-isocrystals.
\item Let $\hat z$ be a Teichm\"uller point over $\bar z\in(\Fq^\times)^r$. Then
\[
  \det\bigl(1-t\Phi_q\,|\,\cEb_{\hat z}\bigr)=\prod_\Theta P_1(\bar C_\Theta,qt)^{l^*(\Theta^*)},\qquad
  \det\bigl(1-t\Phi_q\,|\,\cEp_{\hat z}\bigr)=\det\bigl(1-t\,q^3\Phi_q^{-1}\,|\,\cEp_{\hat z}\bigr)=P^+_{\bar z}(t) .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $b\colon\cE\to\bigoplus_uH^3_\dR(\cDD_u/S)$ be the restriction. By Lemma~\ref{g:lem:rig} for the smooth projective schemes $\cDD_u\to U_h$ and the inclusions $\cDD_u\subset\cX$, $b\circ\Frf=\Frf_{\cDD}\circ\phi^*b$ over $\Ad$, where $\Frf_\cDD$ is an isomorphism. So $\Frf^{-1}(\ker b)=\ker(\phi^*b)$. Kernel and image of $b$ are direct summands, hence $\ker(\phi^*b)=\phi^*(\ker b)$, and the first equality follows.

For the second one let $\psi\colon\phi^*\cEb{}^\dagger\to\cE^\dagger/\cEb{}^\dagger$ be the map induced by $\Frf$. We evaluate it at a Teichm\"uller point $y_0=\hat z$. By Lemma~\ref{g:lem:rig}, $\Frf_{y_0}=\Fr_0^*$ is a bijection from the cohomology of $\cX_{y_1}$ to that of $\cX_{y_0}$ that is multiplicative, and by the first part it maps $\cEp_{y_1}$ onto $\cEp_{y_0}$. Let $x\in\cEb_{y_1}$. For $y'\in\cEp_{y_1}$ we have $\Fr_0^*x\cup\Fr_0^*y'=\Fr_0^*(x\cup y')=0$. So $\Fr_0^*x$ is orthogonal to $\cEp_{y_0}$, and it lies in $\cEb_{y_0}$ by Proposition~\ref{g:prop:split}(a). Hence $\psi$ is $0$ at all Teichm\"uller points. As $\psi$ is an element of a finitely generated projective module over $\Ad\subset\Ap$, Lemma~\ref{g:lem:identity} gives $\psi=0$. So the isomorphism $\Frf$ maps each summand of $\phi^*\cE^\dagger$ into the corresponding summand of $\cE^\dagger$, and hence onto it.

(b) By (a) and \eqref{g:eq:cycle}, $\Phi_q$ maps each of $\cEp_{\hat z}$ and $\cEb_{\hat z}$ onto itself. We write $H^m(\cdot)$ for $H^m_\cris(\cdot/W(\Fq))\otimes\Kq$, $X=\hat X_{\bar z}$, and $b_u\colon H^3(X)\to H^3(D_u)$ for the restrictions. By (F3) and Proposition~\ref{g:prop:split}(a), $\cEp_{\hat z}=\bigcap_u\ker b_u$, the cup product on $H^3(X)$ is non-degenerate, and $\cEb_{\hat z}$ is the orthogonal complement of $\cEp_{\hat z}$. Let $\mathcal I$ be the set of the lattice points $u$ in the relative interiors of the edges $\Theta^*$, for the $2$-faces $\Theta$ with $l^*(\Theta)\ge1$. By (F4), the characteristic polynomials of $\Phi_q$ on $H^m(X)$ and $H^m(D_u)$ are those of $\Fr$ on $\ell$-adic cohomology. By \eqref{g:eq:cycle} for $\cX$ and the $\cDD_u$ the map $\Phi_q$ is bijective on these spaces, so they have the same dimensions as the $\ell$-adic groups. Let $u$ be a lattice point of $\partial\Delta^*$, and $G(u)$ the face of $\Delta$ on which it is minimal. If $G(u)$ is not a $2$-face, then $H^1(D_u)=H^3(D_u)=0$ in $\ell$-adic cohomology by Lemma~\I{lem:surfaces}(a). The same is true if $G(u)=\Theta$ is a $2$-face with $l^*(\Theta)=0$, as in the proof of Theorem~\I{thm:fourfold}(a). Indeed $D_u$ is smooth and projective, so $H^1(D_u)$ has weight $1$; it injects into $H^1$ of the open subset $Z_\Theta\times\Gm$ by \Ieq{eq:H1-inj}, which is dense, because the other strata have dimension at most $1$; and $Z_\Theta\otimes\overline{\mathbb F}_q$ is the complement of finitely many points in a projective line (Lemma~\I{lem:genus} for the polynomial $f_\Theta$, which is non-degenerate by Lemma~\I{lem:faces-smooth}(a)), so $H^1(Z_\Theta\times\Gm)$ has weight $2$. Hence $H^1(D_u)=0$, and $H^3(D_u)=0$ by duality. With Lemma~\I{lem:surfaces}(b) for the other $2$-faces we get
\begin{itemize}
\item $H^1(D_u)=H^3(D_u)=0$ for $u\notin\mathcal I$;
\item $\det(1-t\Phi_q|H^1(D_u))=P_1(\bar C_\Theta,t)$ for $u\in\mathcal I$ in the interior of $\Theta^*$. In this case $D_u$ is geometrically irreducible, $\dim H^4(D_u)=1$, and $\Phi_q=q^2$ on this space;
\item $\dim H^6(X)=1$ and $\Phi_q=q^3$ on this space.
\end{itemize}
Choose isomorphisms $t_X\colon H^6(X)\to\Kq$ and $t_u\colon H^4(D_u)\to\Kq$ for $u\in\mathcal I$. The pairing $H^1(D_u)\times H^3(D_u)\to H^4(D_u)$ is perfect, by (F3) and Poincar\'e duality for the de Rham cohomology of the lift, which is geometrically connected since $\dim H^4(D_u)=1$. Define $a_u\colon H^1(D_u)\to H^3(X)$ by
\[
  t_X\bigl(a_u(\xi)\cup y\bigr)=t_u\bigl(\xi\cup b_u(y)\bigr)\qquad(y\in H^3(X)).
\]
The sum of the images of the $a_u$, $u\in\mathcal I$, is the orthogonal complement of $\bigcap_{u\in\mathcal I}\ker b_u=\cEp_{\hat z}$, so it is $\cEb_{\hat z}$. As $\Phi_q$ is multiplicative and commutes with $b_u$ (see (F3) and the remarks after it),
\[
  t_X\bigl(a_u(\Phi_q\xi)\cup\Phi_qy\bigr)=t_u\bigl(\Phi_q\xi\cup\Phi_qb_uy\bigr)=q^2\,t_X\bigl(a_u(\xi)\cup y\bigr)=q^{-1}\,t_X\bigl(\Phi_qa_u(\xi)\cup\Phi_qy\bigr),
\]
so $\Phi_q\circ a_u=q\,a_u\circ\Phi_q$, since $\Phi_q$ is bijective on $H^3(X)$ and the pairing is non-degenerate. By Lemma~\I{lem:surfaces}(b), Lemma~\I{lem:genus} and Proposition~\ref{g:prop:split}(b),
\[
  \dim\bigoplus_{u\in\mathcal I}H^1(D_u)=\sum_\Theta l^*(\Theta^*)\cdot2\,l^*(\Theta)=\dim\cEb_{\hat z}.
\]
So $\sum_ua_u\colon\bigoplus_{u\in\mathcal I}H^1(D_u)\to\cEb_{\hat z}$ is bijective, and the first formula follows. The characteristic polynomial on $\cE_{\hat z}$ is $P_3(X,t)$, which is $P^+_{\bar z}(t)$ times the product over $\Theta$ by Theorem~\I{thm:fourfold}(a), (b). This gives $\det(1-t\Phi_q|\cEp_{\hat z})=P^+_{\bar z}(t)$. Finally the pairing $\langle x,y\rangle=t_X(x\cup y)$ is non-degenerate on $\cEp_{\hat z}$ and $\langle\Phi_qx,\Phi_qy\rangle=q^3\langle x,y\rangle$. So $q^3\Phi_q^{-1}$ is the adjoint of $\Phi_q$ on $\cEp_{\hat z}$ and has the same characteristic polynomial.
\end{proof}

We write $\Gin^+\colon\cEp{}^\dagger\to\phi^*\cEp{}^\dagger$ for the restriction of $\Gin$.

\begin{remark}\label{g:rem:boundary}
(i) An eigenvalue of $\Phi_q$ on $\cEb_{\hat z}$ is of the form $q\gamma$, where $\gamma$ and $q/\gamma$ are eigenvalues of Frobenius on $H^1$ of a curve. So it has a $q$-adic valuation in $[1,2]$ in every $p$-adic embedding. In particular the unit roots of $P_3(\hat X_{\bar z},t)$ are those of $P^+_{\bar z}$, with the same multiplicities.

(ii) By definition $\cEb$ is the kernel of the restriction to $\cZ$ in algebraic de Rham cohomology. At a Teichm\"uller point $\cEb_{\hat z}$ is also the kernel of $H^3_\rig(\hat X_{\bar z}/\Kq)\to H^3_\rig(Z_{\bar z}/\Kq)$, because by Baldassarri and Berthelot \cite[App., Thm.\ A.1, Cor.\ A.4]{BaldassarriBerthelot} the rigid cohomology of $Z_{\bar z}$ is computed by the logarithmic de Rham complex of $\cX_{\hat z}$, by restriction of forms; compare \cite[Cor.~2.6]{BaldassarriChiarellotto}. We do not use this. It says nothing about the relative rigid cohomology of the family $\cZ$.
\end{remark}

\section{Dwork's operator is the inverse Frobenius}\label{g:sec:compare}

\begin{theorem}\label{g:thm:compare}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, let $p$ be odd, $h\in\dd$ and $p\nmid h(0)$. Let $j\colon H_S^+\to\cEp$ be the isomorphism of Theorem~\textup{\ref{g:thm:ident}}, and $\phi^*j$ its pull-back along $\phi$ in the sense of \eqref{g:eq:phi-pull}. After base change to $\Ab$ the diagram
\[
\xymatrix@C=4em{H_h^+\otimes_{A_h}\Ab\ar[r]^-{p^{-1}\alpha}\ar[d]_{j}&\phi^*H_h^+\otimes_{A_h}\Ab\ar[d]^{\phi^*j}\\
\cEp\otimes_{\OS}\Ab\ar[r]^-{\Gin^+}&\phi^*\cEp\otimes_{\OS}\Ab}
\]
commutes, where $\Gin^+=p^3\Frf^{-1}$ is the inverse Frobenius on the toric part of the relative rigid cohomology. In particular, for every $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\ne0$,
\[
  q^3\,\Phi_q^{-1}|_{\cEp_{\hat z}}=j_{\hat z}\circ q^{-1}\alpha^{(a)}\circ j_{\hat z}^{-1}.
\]
\end{theorem}

The vertical maps make sense by \eqref{g:eq:same-model}. The proof has two steps. By uniqueness the diagram commutes up to a constant $c\in K^\times$. Then $c=1$ follows from the traces at sufficiently many Teichm\"uller points. Dwork \cite[Example~1, p.~92]{Dwork89} determined the Frobenius matrix of the quartic pencil of K3 surfaces by the same strategy: uniqueness up to a constant, and then the constant from one special fibre. For families with one parameter Doran et al.\ \cite[Prop.\ 3.2.2, Thm.\ 4.4.2]{DKSSVW} find such a constant from the unit roots at ordinary fibres, and use fields of all degrees to conclude that it is $1$, as we do below. That Dwork's cohomology with its Frobenius is rigid cohomology is also known in general in several forms: see Li \cite[Thm.\ 1.1]{LiPeigen} for a single Laurent polynomial on a torus, Li and Zhang \cite{LiZhang} for exponentially twisted de Rham cohomology, and Fu, Li, Wan and Zhang \cite{FLWZ} and Liu and Zhang \cite{LiuZhang} for the hypergeometric systems of Gelfand, Kapranov and Zelevinsky, whose rank is $4!\vol(\Delta)$. One could try to deduce Theorem~\ref{g:thm:compare} from such results. This would require a comparison of the interior part with the cohomology of the compact fibres that respects Frobenius. The argument below avoids this and uses only the characteristic polynomials of Part~I.

\subsection{The first step}
By \eqref{g:eq:same-model}, $H_S^+\otimes_{\OS}\Ab=H_h^+\otimes_{A_h}\Ab$, with the connections. As $A_h\to\Ab$ commutes with $\phi$, we also have $\phi^*H_S^+\otimes\Ab=\phi^*H_h^+\otimes_{A_h}\Ab$. The maps $j$ and $\phi^*j$ are horizontal; for the connection $(\phi^*\nabla)_k=p\nabla_k\otimes1+1\otimes\vth_k$ is the pull-back of $\nabla$ along $\phi$. The map $\Gin=p^3\Frf^{-1}$ is horizontal by Lemma~\ref{g:lem:rig}(a). It maps $\cEp{}^\dagger$ onto $\phi^*\cEp{}^\dagger$ by Proposition~\ref{g:prop:Fstable}(a), and these are stable under the connections by Proposition~\ref{g:prop:split}(a); so $\Gin^+$ is horizontal. So the composite $\beta:=(\phi^*j)^{-1}\circ\Gin^+\circ j$ is a horizontal isomorphism from $H_h^+\otimes\Ab$ to $\phi^*H_h^+\otimes\Ab$. By Theorem~\ref{g:thm:unique}(b) there is $c\in K^\times$ with
\begin{equation}\label{g:eq:up-to-c}
  \Gin^+\circ j=c\cdot(\phi^*j)\circ p^{-1}\alpha\qquad\text{over }\Ab .
\end{equation}
The evaluations $\ev_i\colon\Ab\to\Kq$ of Proposition~\ref{g:prop:Ab}(c) are the restrictions of those of $\Ap$. They are $K$-linear, satisfy $\ev_i\circ\phi=\ev_{i+1}$, and restrict to the evaluations of $\OS$, $\Ad$ and $A_h$. So $\phi^*j$ becomes $j_{y_{i+1}}$ at $y_i$, and by Proposition~\ref{g:prop:Fstable}(a) the fibre $\Gin^+_{y_i}$ is the restriction of $\Gin_{y_i}$ to the toric parts. Hence $\Gin_{y_i}\circ j_{y_i}=c\,j_{y_{i+1}}\circ p^{-1}\alpha_i$. Going once around the cycle, with \eqref{g:eq:G-cycle}, we get
\begin{equation}\label{g:eq:cycle-c}
  q^3\,\Phi_q^{-1}\circ j_{\hat z}=j_{\hat z}\circ c^a\,q^{-1}\alpha^{(a)}\qquad\text{on }H^+_{\hat z}.
\end{equation}

\subsection{The trace modulo \texorpdfstring{$p$}{p}}
Let $\hw\in\Fp[z]$ be the polynomial
\begin{equation}\label{g:eq:hw}
  \hw(z):=\sum_d\frac{(p-1)!}{(p-1+\ell_0\cdot d)!\,\prod_{i\ge1}(\ell_i\cdot d)!}\,z^d,
\end{equation}
where $d$ runs over the elements of $\N^r$ with $\ell_i\cdot d\ge0$ for all $i\ge1$ and $-\ell_0\cdot d\le p-1$. Its constant term is $1$. From $(p-1)!/(p-1-m)!\equiv(-1)^mm!$ modulo $p$ we see that $\hw$ is the reduction of the truncation of the period $\varpi_0(z)$ of \Ieq{eq:period} at $-\ell_0\cdot d\le p-1$. For an anticanonical hypersurface in a smooth projective toric variety the constant term of $f^{p-1}$, which is $\hw$ by Step~4 below, is the Hasse--Witt matrix by Huang, Lian, Yau and Yu \cite[Cor.\ 2.3]{HLYY}. The variety $\PP_{\Sigma''}$ need not be smooth, and we do not use this.

\begin{proposition}\label{g:prop:trace}
In the situation of Theorem~\textup{\ref{g:thm:compare}} let $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\neq0$. Then $\Tr\bigl(q^{-1}\alpha^{(a)}\,|\,H^+_{\hat z}\bigr)$ is an integer, and
\[
  \Tr\bigl(q^{-1}\alpha^{(a)}\,|\,H^+_{\hat z}\bigr)\equiv\operatorname{N}_{\Fq/\Fp}\bigl(\hw(\bar z)\bigr)\pmod p .
\]
\end{proposition}
\begin{proof}
Let $f=f_{\bar z}$ be the polynomial with the coefficients $\bar a_i=a_i(\bar z)$, so $\bar a_0=1$, and $\hat X=\hat X_{\bar z}$. For a face $G$ of $\Delta$ with $d_G\ge1$ let $N_G:=\#Z_G(\Fq)$ as in Part~I.

\emph{Step 1: strata.} By Proposition~\I{prop:closure}(a), and since $q-1\equiv-1$,
\[
  \#\hat X(\Fq)=\sum_{\substack{\tau\in\Sigma''\\ d_{G(\tau)}\ge1}}N_{G(\tau)}\,(q-1)^{4-\dim\tau-d_{G(\tau)}}\equiv\sum_{d_G\ge1}(-1)^{4-d_G}N_G\sum_{G(\tau)=G}(-1)^{\dim\tau}\pmod q .
\]
The inner sum is $(-1)^{4-d_G}$ by Lemma~\I{lem:euler-cones}. So $\#\hat X(\Fq)\equiv\sum_{d_G\ge1}N_G$.

\emph{Step 2: $N_G$ modulo $p$.} Let $v$ be a vertex of $G$, and $\Lambda_G=\Z^4\cap\R(G-v)$, $T_G=\Spec\Fq[\Lambda_G]$, $g_G=x^{-v}f_G$ as in Section~\I{sec:points}. In $\Fp$ we have $N_G=\sum_{y\in T_G(\Fq)}(1-g_G(y)^{q-1})$. For $\lambda\in\Lambda_G$ the sum $\sum_yy^\lambda$ is $(-1)^{d_G}$ if $\lambda\in(q-1)\Lambda_G$, and $0$ otherwise. An exponent $m$ of $f_G^{q-1}$ lies in $(q-1)G$, and it contributes if $m-(q-1)v\in(q-1)\Lambda_G$. Then $w:=m/(q-1)$ lies in $(v+\Lambda_G)\cap G=G\cap\Z^4$. So the exponents that contribute are the $(q-1)w$ with $w\in G\cap\Z^4$. Let $\kappa(w)$ be the coefficient of $x^{(q-1)w}$ in $f^{q-1}$. If $w\in G$, this is also the coefficient in $f_G^{q-1}$: as $G$ is a face, a sum of $q-1$ lattice points of $\Delta$ lies in $(q-1)G$ only if all of them lie in $G$. So
\[
  N_G\equiv(-1)^{d_G}\Bigl(1-\sum_{w\in G\cap\Z^4}\kappa(w)\Bigr)\pmod p .
\]
If $G=\{v_i\}$ is a vertex, the right side is $1-\bar a_i^{q-1}=0$. So we may include the vertices in the sum of Step 1.

\emph{Step 3: summation over the faces.} We have $\sum_{G\ne\emptyset}(-1)^{d_G}=1$. For a lattice point $w$ let $G_w$ be the smallest face that contains it. Then $\sum_{G\supseteq G_w}(-1)^{d_G}$ is $0$ if $G_w\ne\Delta$, and $1$ if $G_w=\Delta$, by Euler's relation, because the interval between $G_w$ and $\Delta$ in the face lattice is the face lattice of a polytope. The only lattice point in the interior of $\Delta$ is $0$. Hence $\#\hat X(\Fq)\equiv1-\kappa(0)$ modulo $p$.

\emph{Step 4: $\kappa(0)$ is a norm.} Let $g:=f^{p-1}$, and let $g^{(i)}$ be the polynomial whose coefficients are the $p^i$-th powers of those of $g$. Then $f^{q-1}=\prod_{i=0}^{a-1}g^{(i)}(x^{p^i})$. Suppose $\sum_ip^im_i=0$ with $m_i\in(p-1)\Delta\cap\Z^4$. Then $m_0\in p\Z^4$, and $m_0/p$ is a lattice point of $\frac{p-1}p\Delta$, which is contained in the interior of $\Delta$. So $m_0=0$, and by induction all $m_i=0$. Therefore $\kappa(0)$ is the norm of the constant term of $f^{p-1}$. This constant term is
\[
  \sum_u\frac{(p-1)!}{\prod_iu_i!}\,\bar a^u,\qquad u\in\N^{N+1},\ |u|=p-1,\ \sum_iu_iv_i=0 .
\]
For these $u$ we have $u-(p-1)\eps_0\in\LL$, say $u=(p-1)\eps_0+\sum_kd_k\ell^{(k)}$. Then $\ell_i\cdot d=u_i\geq0$ for $i\ge1$, so $d\in\N^r$ by Proposition~\I{prop:I}(a), and $\bar a^u=\bar z^d$ as $\bar a_0=1$. So the constant term is $\hw(\bar z)$, and $\kappa(0)=\operatorname N_{\Fq/\Fp}(\hw(\bar z))$.

\emph{Step 5: the other cohomology groups.} By Proposition~\I{prop:Xhat}(a), (b) and duality, $H^0(\hat X)=\Ql$, $H^6(\hat X)=\Ql(-3)$ and $H^1(\hat X)=H^5(\hat X)=0$. By Proposition~\I{prop:exact}(b), $H^4_c(Z)$ is pure of weight $2$. So by Lemma~\I{lem:weight-ss} the map $H^4(\hat X)\to\bigoplus_uH^4(D_u)$ is injective. On $H^4(D_u)$ the eigenvalues of $\Fr$ are $q^2$ times roots of unity. So this holds for $H^4(\hat X)$, and by duality the eigenvalues on $H^2(\hat X)$ are $q$ times roots of unity. Hence the traces of $\Fr$ on $H^2(\hat X)$ and $H^4(\hat X)$, which are integers \cite[Thm.\ 1.6]{WeilI}, are divisible by $q$: a sum of roots of unity that is rational is an integer. By the trace formula $\Tr(\Fr|H^3(\hat X))\equiv1-\#\hat X(\Fq)\equiv\kappa(0)$ modulo $p$.

\emph{Step 6: the toric part.} By Theorem~\I{thm:fourfold}(a), (b), $P_3(\hat X,t)$ is $P^+_{\bar z}(t)$ times a product of polynomials in $1+qt\,\Z[t]$, and $P^+_{\bar z}\in\Z[t]$. Comparing the coefficients of $t$ we see that $\Tr(q^{-1}\alpha^{(a)}|H^+_{\hat z})$ is an integer that is congruent to $\Tr(\Fr|H^3(\hat X))$ modulo $q$.
\end{proof}

\subsection{The constant is \texorpdfstring{$1$}{1}}
\begin{proof}[Proof of Theorem~\textup{\ref{g:thm:compare}}]
We show $c=1$ in \eqref{g:eq:up-to-c}. By Proposition~\ref{g:prop:Fstable}(b) and \eqref{g:eq:cycle-c}, for every $\bar z\in(\Fq^\times)^r$ with $h(\bar z)\neq0$,
\[
  P^+_{\bar z}(t)=\det\bigl(1-t\,q^3\Phi_q^{-1}|\cEp_{\hat z}\bigr)=\det\bigl(1-t\,c^aq^{-1}\alpha^{(a)}|H^+_{\hat z}\bigr)=P^+_{\bar z}(c^at) .
\]
The coefficient of $t$ gives $(c^a-1)\,\Tr(q^{-1}\alpha^{(a)}|H^+_{\hat z})=0$. The reduction of $z_1\cdots z_r\,h\,\hw$ modulo $p$ is not zero, because $h(0)$ and $\hw(0)$ are units. A non-zero polynomial over $\Fp$ has a non-zero value at some point of $\Fq^r$ if $q$ is larger than its degree. So for all large $a$ there is $\bar z\in(\Fq^\times)^r$, $q=p^a$, with $h(\bar z)\ne0$ and $\hw(\bar z)\neq0$. For this $\bar z$ the trace is not divisible by $p$ by Proposition~\ref{g:prop:trace}, in particular it is not $0$. Hence $c^a=1$ for all large $a$, and $c=c^{a+1}/c^a=1$. The last statement of the theorem is \eqref{g:eq:cycle-c}.
\end{proof}

\begin{remark}
The coefficient of the highest power of $t$ alone would give only $c^{ar^+}=1$. The exponent $3$ in $\Gin=p^3\Frf^{-1}$ is forced by the same comparison: with another power of $p$ the characteristic polynomials would not match.
\end{remark}

\section{The constant of the geometric Frobenius}\label{g:sec:constant}

\subsection{The frame at \texorpdfstring{$z=0$}{z=0}}
The Frobenius structure $\Gin^+$ on the toric part is defined over $\Ad$, that is, near the torus $|z_1|=\dots=|z_r|=1$, while the frame of the Frobenius method lives near $z=0$. Theorem~\ref{g:thm:compare} connects the two. Write $A_h[1/z]:=A_h[1/(z_1\cdots z_r)]$, a subring of $\Ab$, and
\[
  \cK:=K[[z]][1/(z_1\cdots z_r)]\supset A_h[1/z]\supset\OS .
\]
The rings $\cK$ and $A_h[1/z]$ are stable under $\phi$ and the $\vth_k$, and $\phi^*P\otimes\cK$ is defined as in \eqref{g:eq:phi-pull}. Over $\cK$ we have the frame
\begin{equation}\label{g:eq:Tg}
  \Tg:=j\circ T^+\colon(\Rbar\otimes K)\otimes_K\cK\ \longrightarrow\ \cEp\otimes_{\OS}\cK,
\end{equation}
defined by \eqref{g:eq:same-model} and $H_h^+\otimes_{A_h}K[[z]]=\Hhp$.

\begin{theorem}\label{g:thm:constant}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, fix an admissible basis of $\LL$, and let $p$ be odd, $h\in\dd$, $p\nmid h(0)$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The inverse Frobenius $\Gin^+$ on the toric part descends to $A_h[1/z]$: there is a unique $A_h[1/z]$-linear map $\Gin^+_0\colon\cEp\otimes A_h[1/z]\to\phi^*\cEp\otimes A_h[1/z]$ that agrees with $\Gin^+$ over $\Ab$. It is a horizontal isomorphism, and it maps the $A_h$-submodule $\mathcal M:=\sum_\beta A_h\nabla^\beta\Omega$ of $\cEp\otimes A_h[1/z]$ onto $\phi^*\mathcal M:=\sum_\beta A_h(\nabla^\beta\Omega\otimes1)\subset\phi^*\cEp\otimes A_h[1/z]$.
\item $\Tg$ satisfies $\nabla_k\Tg=\Tg(\vth_k+N_k)$, and $\Tg^{-1}(\Omega)=-I^+(z)$ is a power series with the constant term $-1$. Every $\cK$-linear isomorphism $\Tg'\colon(\Rbar\otimes K)\otimes\cK\to\cEp\otimes\cK$ with $\nabla_k\Tg'=\Tg'(\vth_k+N_k)$ for which $\Tg'^{-1}(\Omega)$ is a power series with constant term in $K^\times\cdot1$ is a multiple of $\Tg$ by an element of $K^\times$.
\item In the frame $\Tg$ the inverse Frobenius is constant:
\begin{equation}\label{g:eq:geo-constant}
  (\phi^*\Tg)^{-1}\circ\Gin^+_0\circ\Tg=U(0)=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr),
\end{equation}
where $\chi=\int_Xc_3$ is the Euler number of the mirror $X\subset\PP_\Sigma$.
\end{enumerate}
\end{theorem}
\begin{proof}
(a) Put $\Gin_0^+:=(\phi^*j)\circ p^{-1}\alpha\circ j^{-1}$ over $A_h[1/z]$. By Theorem~\ref{g:thm:compare} it agrees with $\Gin^+$ over $\Ab$. It is unique, since the modules are projective and $A_h[1/z]\to\Ab$ is injective. It is horizontal as a composite of horizontal maps. As $j(\nabla^\beta\omega)=-\nabla^\beta\Omega$, we have $\mathcal M=j(H_h^+)$ and $\phi^*\mathcal M=(\phi^*j)(\phi^*H_h^+)$, and $p^{-1}\alpha$ is an isomorphism $H_h^+\to\phi^*H_h^+$ (Theorem~\I{thm:Hh}(d)).

(b) The first statement holds because $j$ is horizontal with $j(\omega)=-\Omega$ and $(T^+)^{-1}\omega=I^+$, $I^+(0)=1$. Let $\Tg'$ be as described. The coefficients $D_m\in\End_K(\Rbar\otimes K)$ of $D:=\Tg^{-1}\Tg'=\sum_{m\in\Z^r}D_mz^m$ satisfy $(m_k+\ad N_k)D_m=0$. As in the proof of Proposition~\ref{g:prop:endo}(a), $D_m=0$ for $m\ne0$, and $D=D_0$ commutes with all $N_k$, hence with all multiplications, since the $N_k$ generate $\Rbar\otimes K$. So $D=\mu_\delta$ with the unit $\delta=D_0(1)$ of $\Rbar\otimes K$. This does not use that the $N_k$ are linearly independent. Then $\Tg'^{-1}(\Omega)=\delta^{-1}\Tg^{-1}(\Omega)$ has the constant term $-\delta^{-1}$. So $\delta\in K^\times$.

(c) We have $\phi^*\Tg=\phi^*j\circ\phi^*T^+$, where $\phi^*T^+$ is the base change of $T^+$ along $\phi\colon K[[z]]\to K[[z]]$. This is the map $\phi^*T^+$ of Part~I, which is defined there by the matrix $T(z^p)$ in the bases $N^\beta$ and $\nabla^\beta[1]\otimes1$. So by (a) the left side is $(\phi^*T^+)^{-1}\circ p^{-1}\alpha\circ T^+$, which is $U(0)$ by \eqref{g:eq:I-main} and Corollary~\I{cor:threefold}.
\end{proof}

The normalisation in (b) is needed. For the frame $\Tg\circ\mu_\delta$ with a unit $\delta\in\Rbar\otimes K$ the constant is
\[
  \mu_\delta^{-1}\circ U(0)\circ\mu_\delta=\Lambda\circ\mu_{\delta'},\qquad\delta'=\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr)\,\frac{\delta}{\Lambda^{-1}(\delta)},
\]
because $\Lambda$ is a ring automorphism of $\Rbar\otimes K$. For $\delta=1+c\,\pt$ the coefficient $\chi\,\zeta_p(3)$ changes by $(1-p^{-3})c$. For $\delta=\exp(\sum_kc_kN_k)$ the new factor is $\exp\bigl((1-\frac1p)\sum_kc_kN_k\bigr)$. It has the part $(1-\frac1p)\sum_kc_kN_k$ of degree $1$, and it is $1$ if and only if the class $\sum_kc_kN_k$ is $0$ in $\Rbar_1\otimes K$. The condition on $\Tg^{-1}(\Omega)$ says that the vector of periods
\[
  z^N\,\Tg^{-1}(\Omega)=-\,z^NI^+(z)
\]
is the one given by the Frobenius method: the holomorphic period has constant term $1$ up to the overall factor, and no constants of integration occur in the logarithmic solutions. This is the frame used in \cite{CdOvS,CdOK}.

\begin{corollary}\label{g:cor:matrix}
Let $s_1,\dots,s_{r^+}\in H_h^+$ and $g\in A_h$ be as in Theorem~\textup{\I{thm:Uplus}}, for example suitable $\nabla^\beta\omega$, and $s_i':=j(s_i)$. Over $A_h[1/(z_1\cdots z_r\,\phi(g))]$ the inverse Frobenius is given by $\Gin^+_0(s_j')=\sum_iU^+_{ij}\,\phi^*s'_i$ with the matrix
\[
  U^+(z)=\Eo(z^p)^{-1}\,\Lambda\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr)\,\Eo(z)
\]
of Part I. If $\bar z\in(\Fq^\times)^r$, $h(\bar z)\neq0$ and $\ev_0(g)\ne0$, then $U^+(\hat z^{p^i})$ is the matrix of $p^3(\Fr_i^*)^{-1}$ from the toric part of $H^3_\cris(\hat X_{\bar z^{p^i}})\otimes\Kq$ to that of $H^3_\cris(\hat X_{\bar z^{p^{i+1}}})\otimes\Kq$ in the bases given by the $s'_i$.
\end{corollary}
\begin{proof}
The first statement is Theorem~\ref{g:thm:constant}(a) with Theorem~\I{thm:Uplus}. For the second one note that $\ev_i(\phi(g))=\ev_{i+1}(g)=\sigma^{i+1}(\ev_0(g))\neq0$ and $\ev_i(g)\ne0$. So the $s'_j$ give bases of the fibres at the $y_i$, and $\ev_i$ extends to $\Ap[1/\phi(g)]$, which contains $\Ad$ and $A_h[1/(z_1\cdots z_r\phi(g))]$. Hence $\Gin^+_0$ and $\Gin^+$ have the same fibre at $y_i$, by Theorem~\ref{g:thm:compare}. The toric part of $H^3_\cris(\hat X_{\bar z^{p^i}})\otimes\Kq$ is the intersection of the kernels of the restrictions to the $H^3_\cris(D_u)\otimes\Kq$, which is $\cEp_{y_i}$ under (F3). So the fibre is $p^3(\Fr_i^*)^{-1}$ on the toric parts, by Lemma~\ref{g:lem:rig}(a) and Proposition~\ref{g:prop:Fstable}(a).
\end{proof}

\begin{corollary}\label{g:cor:any-frobenius}
Every horizontal map $\cEp{}^\dagger\to\phi^*\cEp{}^\dagger$ is $c\,\Gin^+$ with $c\in K$, and every horizontal endomorphism of $\cEp$, over $\OS$ or over $\Ad$, is the multiplication by an element of $K$. So $\Frf$ is, up to a constant factor, the only Frobenius structure on $\cEp$ over $\Ad$ for the lift $\phi$, and $j$ is up to a constant factor the only horizontal map $H^+_S\to\cEp$.
\end{corollary}
\begin{proof}
Use $j$, the inclusions of $\OS$ and $\Ad$ into $\Ab$, and Theorem~\ref{g:thm:unique}. The modules in question are projective, so scalar endomorphisms over $\Ab$ that are defined over the smaller ring are scalars there.
\end{proof}

Theorem~\ref{g:thm:unique} is false over the ring $\cA=\cO[[z]]\otimes K$ of bounded power series, for every $\Delta$ and $\cT$ as above.

\begin{proposition}\label{g:prop:bounded}
Let $n=4$, let $\Delta$, $\cT$ satisfy \hyp{U}, and let $p$ be odd. There is a horizontal endomorphism $e\ne0$ of the $\cA$-module $H^+$ with $e^2=0$ that is $T^+\circ\mu_\pt\circ(T^+)^{-1}$ over $K[[z]]$. For every $t\in K$ the map $p^{-1}\alpha\circ(1+te)\colon H^+\to\phi^*H^+$ is a horizontal isomorphism, and in the frame $T^+$ it is the constant
\[
  \Lambda\,\bigl(1+(\chi\,\zeta_p(3)+t)\,\pt\bigr).
\]
\end{proposition}
\begin{proof}
For $y\in\Rbar_K$ let $y_0\in K$ be its component of degree $0$, and for $x\in H^+\otimes_\cA K[[z]]$ let $\lambda(x):=((T^+)^{-1}x)_0$. Since the $N_k$ have degree $1$, $\lambda(\nabla_kx)=\vth_k\lambda(x)$. We have $\lambda(\omega)=\varpi_0\in\Z[[z]]$ by \Ieq{eq:period}, so $\lambda(\nabla^\beta\omega)=\vth^\beta\varpi_0\in\Z[[z]]$, and $\lambda$ maps $H^+=\sum_\beta\cA\,\nabla^\beta\omega$ to $\cA$. As $y\cdot\pt=y_0\,\pt$, the endomorphism $e:=T^+\mu_\pt(T^+)^{-1}$ of $H^+\otimes_\cA K[[z]]$ is given by
\begin{equation}\label{g:eq:e-pt}
  e(x)=\lambda(x)\,T^+(\pt).
\end{equation}
It is horizontal, since $\mu_\pt$ commutes with $\vth_k+N_k$, and $e\neq0$, $e^2=0$. We have to show that $T^+(\pt)\in H^+$.

\emph{A pairing.} Let $g_{\mu\nu}$ be the transition functions of an ample line bundle on $\cX$ over $S$. The forms $\dlog g_{\mu\nu}$ are a \v Cech cocycle of closed absolute $1$-forms. So the class $c\in H^2_\dR(\cX/S)$ of this cocycle is horizontal, and so is $c^3\in H^6_\dR(\cX/S)$ by Lemma~\ref{g:lem:GM}(a). We take a finite affine covering on which the bundle is trivial. By Lemma~\ref{g:lem:GM}(c) the fibre of $c$ at a closed point $s$ is the class of the restricted cocycle, and the fibre of $c^3$ is its cube. For an embedding of the residue field of $s$ into $\C$, this class is $\pm2\pi i$ times the first Chern class \cite[(2.2.5.1), (2.2.5.2)]{HodgeII}, so $c^3\ne0$ on every fibre. Hence $H^6_\dR(\cX/S)=\OS\,c^3$. The cup product on $\cE$ is perfect, as was shown in the proof of Proposition~\ref{g:prop:split}, and $\cEb$ and $\cEp$ are orthogonal to each other (part~(a) there). So its restriction to $\cEp$ is a perfect pairing with values in $\OS\,c^3$. We transport it to $H_S^+$ by $j$ and get a perfect pairing $\langle\ ,\ \rangle\colon H_S^+\times H_S^+\to\OS$ with $\vth_k\langle x,y\rangle=\langle\nabla_kx,y\rangle+\langle x,\nabla_ky\rangle$. We extend it to the rings $\cK$ and $\cA':=\cA[1/(z_1\cdots z_r)]\subset\cK$, which contain $\OS$, because $1/h\in\Zp[[z]]$, and $A_h[1/z]$. By \eqref{g:eq:same-model}, $H_S^+\otimes_{\OS}\cA'=H_h^+\otimes_{A_h}\cA'$ with the connections, and the same holds for $\cK$.

\emph{The pairing with $T^+(\pt)$.} For $b\in\Rbar_K$ put $Q(b):=\langle T^+(\pt),T^+(b)\rangle\in\cK$. Since $N_k\,\pt=0$, we have $\vth_kQ(b)=Q(N_kb)$. If $g\in\cK$ and all $\vth_kg$ are in $K$, then $g\in K$ and $\vth_kg=0$, as one sees from the coefficients. So by descending induction on the degree of a homogeneous $b$, beginning with $N_kb=0$ in degree $3$, we get $Q(b)\in K$ and $Q(N_kb)=0$. The $N_k$ generate the ideal of the elements of positive degree in $\Rbar_K$. So $Q(b)=\kappa\,b_0$ with $\kappa:=Q(1)\in K$, that is,
\[
  \langle T^+(\pt),x\rangle=\kappa\,\lambda(x)\qquad\text{for all }x\in H_S^+\otimes_{\OS}\cK .
\]
Here $\kappa\ne0$, because the pairing is perfect and $T^+(\pt)\neq0$.

\emph{$T^+(\pt)$ is bounded.} The $\nabla^\beta\omega$ generate $H_S^+\otimes_{\OS}\cA'$, so $\kappa\lambda$ is a linear form on this module with values in $\cA'$. Hence there is $w\in H_S^+\otimes_{\OS}\cA'$ with $\langle w,x\rangle=\kappa\lambda(x)$ for all $x$. Since these $x$ generate $H_S^+\otimes_{\OS}\cK$ over $\cK$ and the pairing is perfect, $w=T^+(\pt)$. So $T^+(\pt)$ lies in $H_h^+\otimes_{A_h}\cA'$ and in $H_h^+\otimes_{A_h}K[[z]]$. We have $\cA'\cap K[[z]]=\cA$, and $H_h^+$ is a direct summand of a free module. So $T^+(\pt)\in H_h^+\otimes_{A_h}\cA=H^+$, and $e$ maps $H^+$ into itself by \eqref{g:eq:e-pt}.

Finally $1+te$ is invertible with the inverse $1-te$, and $p^{-1}\alpha\colon H^+\to\phi^*H^+$ is a horizontal isomorphism, by base change from $A_h$ (Theorem~\I{thm:Hh}). Moreover $(1+te)\circ T^+=T^+\circ\mu_{1+t\,\pt}$. By \eqref{g:eq:I-main} the matrix of $p^{-1}\alpha\circ(1+te)$ in the frame $T^+$ is $\Lambda\circ\Gam\circ\mu_{1+t\,\pt}$, and $(1+\chi\,\zeta_p(3)\,\pt)(1+t\,\pt)=1+(\chi\,\zeta_p(3)+t)\,\pt$.
\end{proof}

So for $n=4$ the coefficient of $\pt$ is not determined by the differential equation and the boundedness of the coefficients at $z=0$. Integrality with respect to a lattice does not determine it either, whenever there is such a lattice. Indeed let $L\subset H^+$ be a finitely generated $\cO[[z]]$-submodule with $L\otimes\Q=H^+$ and $p^{-1}\alpha(L)\subset\phi^*L$. Then $p^se(L)\subset L$ for some $s$, and $p^{-1}\alpha\circ(1+te)$ maps $L$ into $\phi^*L$ for every $t\in p^s\cO$. So integrality with respect to $L$ leaves the coefficient free in a $p$-adic neighbourhood. We do not show that there is such an $L$ for $p^{-1}\alpha$. The proposition confirms, for the families considered here, what was observed in computations and proved for quantum connections; see Section~\ref{g:ss:known}. Kedlaya \cite[Rem.\ 2.3.11]{Kedlaya} remarks that for equations on the projective line the constants are typically determined, up to a common factor, by the condition that the coefficients are bounded. Here they are not. A condition of compatibility with the cup product would not help: the pairing is alternating, so \eqref{g:eq:e-pt} gives $\langle e(x),y\rangle+\langle x,e(y)\rangle=\kappa\lambda(x)\lambda(y)-\kappa\lambda(x)\lambda(y)=0$ and $\langle e(x),e(y)\rangle=0$, and $1+te$ preserves the pairing. The coefficient is determined by the continuation to the Teichm\"uller points, with the weights there. There is no contradiction to Theorem~\ref{g:thm:unique}, for the following reason.

\begin{corollary}\label{g:cor:period}
In the situation of Proposition~\textup{\ref{g:prop:bounded}} let $h\in\dd$ with $p\nmid h(0)$. The period $\varpi_0$ lies neither in $\Frac(A_h)$ nor in $\iota(\Ab)$.
\end{corollary}
\begin{proof}
Let $\mathsf S$ be $\Frac(A_h)$ or $\iota(\Ab)$, a subring of $\mathsf N:=\Lf$ or $\mathsf N:=\La$ that contains $\OS$ and is stable under the $\vth_k$. The ring $\cA'$ is contained in $\mathsf N$, compatibly with the maps from $\OS$ and with the $\vth_k$ (for $\La$ see Proposition~\ref{g:prop:Ab}(d)). The statement means that the image of $\varpi_0\in\cA$ in $\mathsf N$ does not lie in $\mathsf S$. By the proof of Proposition~\ref{g:prop:bounded}, $\lambda$ restricts to an $\cA'$-linear form $H_S^+\otimes_{\OS}\cA'\to\cA'$. Let $\lambda_{\mathsf N}$ be its $\mathsf N$-linear extension to $H_h^+\otimes_{A_h}\mathsf N$. As $H_h^+$ is projective, $H_h^+\otimes_{A_h}\mathsf S$ is contained in $H_h^+\otimes_{A_h}\mathsf N$, and it is generated over $\mathsf S$ by the $\nabla^\beta\omega$.

Suppose $\varpi_0\in\mathsf S$. Then $\lambda_{\mathsf N}(\nabla^\beta\omega)=\vth^\beta\varpi_0\in\mathsf S$, so $\lambda_{\mathsf N}$ maps $H_h^+\otimes_{A_h}\mathsf S$ to $\mathsf S$. By \eqref{g:eq:same-model} and since $\mathsf S$ contains $\OS$ and $A_h$, the pairing of the last proof extends to $\mathsf S$ and to $\mathsf N$, and it is perfect there. So $\kappa\lambda_{\mathsf N}=\langle w,\cdot\rangle$ with $w\in H_h^+\otimes_{A_h}\mathsf S$. On the other hand $T^+(\pt)\in H^+$ by Proposition~\ref{g:prop:bounded}, and $\langle T^+(\pt),x\rangle=\kappa\lambda(x)$ for $x\in H_S^+\otimes_{\OS}\cA'$. Both sides are linear, so $\langle T^+(\pt),x\rangle=\kappa\lambda_{\mathsf N}(x)$ for $x\in H_h^+\otimes_{A_h}\mathsf N$, and $w=T^+(\pt)$ there. Hence $e(x):=\lambda_{\mathsf N}(x)\,T^+(\pt)$ maps $H_h^+\otimes_{A_h}\mathsf S$ into itself. It is horizontal, because $\lambda_{\mathsf N}\nabla_k=\vth_k\lambda_{\mathsf N}$, as one sees on the generators, and $\nabla_kT^+(\pt)=0$. It is not $0$, because $e(\omega)=\varpi_0\,T^+(\pt)$, $\varpi_0$ is a unit of $\Z[[z]]$, and $H^+\to H_h^+\otimes_{A_h}\mathsf N$ is injective. And $e^2=0$, because $\lambda(T^+(\pt))=0$. This contradicts Theorem~\ref{g:thm:unique}(a).
\end{proof}

\subsection{Comparison with the conjecture}\label{g:ss:dictionary}
Candelas, de la Ossa and Kuusela \cite{CdOK} write $U_p(\varphi)=E(\varphi^p)^{-1}U_p(0)E(\varphi)$ for the matrix of the inverse Frobenius on $H^3$ of the fibres (in the normalisation of point (1) below), with
\[
  U_p(0)=u\,\Lambda\,e^{\alpha_i\epsilon_i}(I+\gamma\,\eta),
\]
with $u=1$, $\alpha_i=0$ and $\gamma=\chi(X)\,\zeta_p(3)$ \cite[(3.15), (3.16)]{CdOK}. For one parameter this is the conjecture of \cite{CdOvS}; for several parameters they find it in all the examples that they compute, in the coordinates of the Frobenius method. By Section~\I{ss:dictionary}, $\epsilon_k=N_k$, $\eta=\pt$, and $E(\varphi)=z^N\Tg^{-1}$ up to a constant factor, which cancels. Here $E(\varphi)$ is regarded as the linear map that sends a class to the vector of its periods, so the choice of a basis of $H^3$ on the fibres plays no role. So \eqref{g:eq:geo-constant} is this formula:
\begin{equation}\label{g:eq:u-alpha-gamma}
  u=1,\qquad\sum\nolimits_k\alpha_kN_k=0,\qquad\gamma=\chi(X)\,\zeta_p(3).
\end{equation}
In the normalisation of \cite{CdOvS} for one parameter it is $\gamma=\chi(X)\zeta_p(3)/Y$, where $Y$ is the triple intersection number of the generator. In Part~I this was proved for Dwork's operator on $H^+$. Now it is a statement about $p^3F^{-1}$ on the crystalline cohomology of the threefolds $\hat X_{\bar z}$ and on the relative rigid cohomology of the family. Five points must be kept in mind.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{The factor $p^3$.} In \cite{CdOvS,CdOK} the matrix $U_p$ is introduced as the matrix of the inverse $\Fr^{-1}$ of the Frobenius map $\Fr$ on $H^3$ (\cite[(1.2)]{CdOvS}, \cite[(2.5)]{CdOK}). This map $\Fr$ is linear over the lift $\phi$ of Frobenius (\cite[p.\ 19]{CdOvS}, \cite[(3.3)]{CdOK}) and multiplies the cup product by $p^3$ (\cite[(3.5b)]{CdOvS}, \cite[(3.4)]{CdOK}), as the pull-back does. So its inverse multiplies the cup product by $p^{-3}$. But the matrix $U_p(0)$ is required to multiply it by $p^3$ (\cite[p.\ 26]{CdOvS}, \cite[(3.12)]{CdOK}), and for fibres over $\Fp$ the polynomial $\det(1-tU_p)$ is to be the numerator of the zeta function, which has integral coefficients. Both are true for $p^3F^{-1}$, where $F$ is the pull-back by Frobenius, and false for $F^{-1}$. A multiple $cF^{-1}$ multiplies the cup product by $c^2p^{-3}$, so the first condition forces $c=\pm p^3$, and the zeta functions fix the sign. The map $F$ also satisfies both conditions, but it goes in the other direction, from the fibre at $z^p$ to the fibre at $z$. So the formulas are to be read for $p^3F^{-1}$, as we do here and as we did in Part~I. The differential equation is the same for both.
\item \emph{Toric part.} The statement is about $\cEp$. This is all of $H^3$ if and only if $\Delta$ is favourable, that is, $\sum_\Theta l^*(\Theta)l^*(\Theta^*)=0$. In general the complement $\cEb$ is described by Propositions~\ref{g:prop:split} and~\ref{g:prop:Fstable}. The Picard--Fuchs system generated by $\Omega$ does not see it, because $\DS\cdot\Omega=\cEp$.
\item \emph{Coordinates.} The coordinates are $z_k=a^{\ell^{(k)}}$, and the lift is $\phi(z_k)=z_k^p$. Signs $z_k\mapsto-z_k$ do not matter (Remark~\I{rem:per-basis}). In coordinates $\tilde z_k=b_kz_k$ with $b_k\in\Zp^\times$, and for the Frobenius structure for the lift $\tilde z_k\mapsto\tilde z_k^p$ that is obtained from $\Gin^+_0$ by the Taylor series of Remark~\I{rem:lift}, one gets $\sum_k\alpha_kN_k=-(1-\frac1p)\sum_k\log_p(b_k)\,N_k$ in $\Rbar_1\otimes K$, so one may take $\alpha_k=-(1-\frac1p)\log_pb_k$. In general the matrix $U_p(0)$ determines only this class, and not the numbers $\alpha_k$. If the $N_k$ are linearly independent in $\Rbar_1\otimes K$, then \eqref{g:eq:u-alpha-gamma} says that all $\alpha_k$ are $0$.
\item \emph{Redundant parameters.} The number $r$ of the $z_k$ is $N-4$, and the rank of $\Rbar_1$ is $r-\nu$, where $\nu$ is the number of lattice points of $\Delta$ in the relative interiors of facets (Lemma~\I{lem:Rbar1}(c)). If $\nu>0$, the automorphisms of $\PP_{\Sigma''}$ make $\nu$ of the $r$ parameters redundant, the $N_k$ are linearly dependent in $\Rbar\otimes\Q$, and the $z_k$ are not coordinates on a moduli space. Then \eqref{g:eq:geo-constant} is a statement about the family over $U_h$ in the frame $\Tg$, and it is not literally the formula of \cite{CdOK}, which is formulated for coordinates on the moduli space. If $\nu=0$, there is no such reservation.
\item \emph{Base.} The statement concerns the parameters with $z_k\ne0$ for which $f$ is non-degenerate for $\Delta$ modulo $p$. A fibre that is smooth modulo $p$ but degenerate for $\Delta$ is not covered. The prime $2$ is excluded.
\end{enumerate}

\begin{proof}[Proof of Corollary~\textup{\ref{g:thm:G}}]
By the first hypothesis and Proposition~\ref{g:prop:split}(b), $\cEb=0$ and $\cEp=\cE$. By Lemma~\I{lem:Rbar1}(a), (c) and the second hypothesis, the graded pieces of $\Rbar\otimes\Q$ have the dimensions $1,r,r,1$. So $\dim H^3(\cX_s)=r^+=2+2r$ for every closed point $s$ of $S$. As $h^{3,0}=1$, we get $h^{2,1}=r$. The matrix of the inverse Frobenius is given by Theorem~\ref{g:thm:constant}(c), and \eqref{g:eq:u-alpha-gamma} is its form in the notation of \cite{CdOK}. By Batyrev's formula \cite[Thm.\ 4.4.2]{Batyrev}, $h^{1,1}(X)=r$ under the two hypotheses. As $h^{1,0}(X)=h^{2,0}(X)=0$, the even cohomology of $X$ has the dimensions $1,r,r,1$. The image of $H^{2*}(\PP_\Sigma,\Q)$ in it maps onto $\Rbar\otimes\Q$ (Section~\I{ss:R}), which has the same dimensions. So $\Rbar\otimes\Q$ is the even cohomology of $X$ with rational coefficients, and $\epsilon_k$, $\eta$ have their usual meaning. As the $N_k$ are linearly independent in $\Rbar_1\otimes K$, the numbers $\alpha_i$ are determined.
\end{proof}

\subsection{Examples}\label{g:ss:examples}
The quintic ($\chi=-200$), the octic with two parameters ($\chi=-168$), and the mirrors of the hypersurfaces of bidegree $(3,3)$ in $\PP^2\times\PP^2$ ($\chi=-162$) and $(2,4)$ in $\PP^1\times\PP^3$ ($\chi=-168$) are favourable and have $\nu=0$. In the first, third and fourth case all proper faces of $\Delta$ are unimodular simplices. For the octic the only lattice point of $\Delta$ apart from $0$ and the vertices is in the relative interior of an edge. So in these examples Theorem~\ref{g:thm:constant} is about the whole of $H^3$ of the threefolds $\hat X_{\bar z}$, for every odd $p$, and proves \eqref{g:eq:u-alpha-gamma}. For the resolution of $\PP(1,1,1,1,4)$ (Section~\I{ss:examples}, Example (iv)) $\Delta$ is favourable, but $\nu=1$, and point (4) applies. For the resolution of $\PP(1,1,1,3,3)$ one has $\sum_\Theta l^*(\Theta)l^*(\Theta^*)=2$. The boundary part $\cEb$ has rank $4$ and comes from an elliptic curve (Section~\I{ss:zeta-examples}).

\section{Polytopes without a unimodular triangulation}\label{g:sec:orbifold}

In dimension $4$ Hypothesis \hyp{U} is a restriction. It fails, for example, for the mirror family of the sextic in $\PP(1,1,1,1,2)$. In this section we drop the unimodularity (U2) and put a condition on $p$ instead. The result extends Theorem~\I{thm:main}(ii) and Corollary~\I{cor:threefold} of Part~I, that is, the statement about Dwork's operator. We do not claim the analogues of Sections~\ref{g:sec:unique}--\ref{g:sec:constant} here; see Section~\ref{g:sec:open}.

\subsection{Setting and result}\label{g:ss:orb-setting}
Let $\Delta\subset\R^4$ be any reflexive polytope and $\cT$ a triangulation that satisfies (U1) and (U3): its vertices are all the lattice points of $\Delta$, every maximal simplex contains $0$, and it is regular. Such a triangulation always exists (Remark~\I{rem:U-restrictive}). We use the notation of Part~I as far as it makes sense. For a maximal simplex $s$ put $s'=s\smallsetminus\{0\}$ and
\[
  \qq_s:=\bigl|\det(\vh_j)_{j\in s}\bigr|,\qquad\qq:=\operatorname{lcm}_s\qq_s .
\]
So $\qq_s$ is the normalised volume of $s$, and (U2) says $\qq=1$. The lattice $\LL=\ker(\rho\colon\Z^{N+1}\to\Z^5)$ has rank $r=N-4$; now $\rho$ need not be surjective. For $i\notin s$ write $\vh_i=\sum_{j\in s}c_j\vh_j$ with $c_j\in\Q$ and put $\rel_{s,i}:=\eps_i-\sum_jc_j\eps_j\in\LL_\Q$. A $\Z$-basis $\ell^{(1)},\dots,\ell^{(r)}$ of $\LL$ is called \emph{admissible} if every $\rel_{s,i}$ is a combination of the $\ell^{(k)}$ with coefficients in $\Q_{\ge0}$. Such bases exist: the proof of Lemma~\I{lem:U3} uses only (U1) and (U3), so the open cone of the $h\in\Hom(\LL,\R)$ with $h(\rel_{s,i})>0$ for all $s$ and $i$ is not empty, and it contains a $\Z$-basis of $\Hom(\LL,\Z)$ by Lemma~\I{lem:open-cone}. If (U2) holds, this is Definition~\I{def:admissible}, by Theorem~\I{thm:T1}(c).

Fix an admissible basis, and put $z_k=a^{\ell^{(k)}}$. Let $R_\Q$ be the ring with the presentation \Ieq{eq:R} over $\Q$, with the classes $n_i=\sum_k\ell_i^{(k)}N_k$, and $R_K=R_\Q\otimes K$, $\Rbar_\Q=R_\Q/\Ann(n_0)$, $\Rbar_K=\Rbar_\Q\otimes K$, $r^+=\dim_\Q\Rbar_\Q$. The operators $\Lambda$ and $\Gam=\prod_i\Gamma_p(n_i)^{-1}$ are defined as before.

The cones over the simplices of $\cT$ in $\partial\Delta$ form a complete simplicial fan $\Sigma$. It is projective: let $g$ be the convex function on $\Delta$, linear on the simplices, that defines $\cT$ by (U3). As all maximal simplices contain $0$, $g-g(0)$ extends to a function that is linear on every cone of $\Sigma$ and strictly convex: the linear forms on two adjacent maximal cones differ, because the maximal domains of linearity of $g$ are the maximal simplices. The weights that define $\cT$ form an open cone given by rational inequalities. So $g$ may be taken with rational values at the lattice points of $\Delta$, and then a multiple of $g-g(0)$ is integral and is the support function of an ample Cartier divisor. The singular points of $\PP_\Sigma$ are among the finitely many torus-fixed points, and a generic anticanonical hypersurface $X\subset\PP_\Sigma$ is smooth and does not contain these points (Proposition~\ref{g:prop:orb-euler}). Let $\chi$ be its Euler number.

Put $\cA=\cO[[z]]\otimes K$. On a cover $y_k^{\qq}=z_k$ let $\cA_y=\cO[[y]]\otimes K$. In Section~\ref{g:ss:orb-ring} we define the Dwork cohomology $H_y$ of the pulled-back family, a free $\cA_y$-module with the connection $\nabla_k$ in the direction $\vth_k=z_k\partial/\partial z_k$, the class $\omega=[\pi e_0]$, and the Dwork operator $\alpha\colon H_y\to\phi^*H_y$. Put
\[
  H^+:=\cA[\nabla_1,\dots,\nabla_r]\,\omega\subset H_y .
\]

\begin{theorem}\label{g:thm:orbifold}
Let $\Delta\subset\R^4$ be a reflexive polytope, $\cT$ a triangulation with \textup{(U1)} and \textup{(U3)}, and fix an admissible basis. Let $p$ be an odd prime that divides none of the $\qq_s$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $H^+$ is a finitely generated projective $\cA$-module of rank $r^+$. The map $H^+\otimes_\cA\cA_y\to H_y$ is injective, and its image is a direct summand, the image of the interior ideal $e_0S_{\cA_y}$ in $H_y$.
\item $\alpha$ is horizontal and maps $H^+$ into $\phi^*H^+=H^+\otimes_{\cA,\phi}\cA$.
\item There is a unique $K[[z]]$-linear isomorphism $T^+\colon\Rbar_K[[z]]\to H^+\otimes_\cA K[[z]]$ with $\nabla_kT^+=T^+(\vth_k+N_k)$ and $(T^+)^{-1}\omega\equiv1$ modulo $(z)$. The series $(T^+)^{-1}\omega$ is $I^+(z)$ of \Ieq{eq:Iplus}, and
\[
  (\phi^*T^+)^{-1}\circ p^{-1}\alpha\circ T^+=\Lambda\circ\Gam=\Lambda\,\bigl(1+\chi\,\zeta_p(3)\,\pt\bigr).
\]
Here $\phi^*T^+\colon\Rbar_K[[z]]\to\phi^*H^+\otimes_\cA K[[z]]$ is the base change of $T^+$ along $\phi$, $\chi$ is the Euler number of $X$, and $\pt\in\Rbar_{\Q,3}$ is the class with $\int_X\pt=1$.
\end{enumerate}
\end{theorem}

So the statement of Corollary~B of Part~I holds for every reflexive polytope of dimension $4$ and all odd $p$ outside a finite set of primes that is read off from the triangulation. The new phenomenon is that $H_y$ is not generated by the class $[1]$ any more. It has \emph{twisted sectors}, which correspond to the lattice points in the open boxes of the simplices, and on which $\alpha$ involves values of $\Gamma_p$ at rational arguments. The interior part $H^+$ does not see them. The module at the degenerate point is the analogue, for the cone over $1\times\Delta$, of the presentation of the orbifold Chow ring by Borisov, Chen and Smith \cite[Thm.\ 1.1]{BorisovChenSmith}, and hypergeometric systems of this kind were studied by Borisov and Horja \cite{BorisovHorja}. For the mirror family of the sextic in $\PP(1,1,1,1,2)$, which has one parameter, the formula is known in substance from the work of Asakura and Hagihara \cite{AsakuraHagihara} (Section~\ref{g:ss:known}).

\subsection{Boxes}
\begin{lemma}\label{g:lem:box}
Let $s$ be a maximal simplex and $\eta_s$ the linear form on $\R^4$ with $\eta_s(v_j)=1$ for $j\in s'$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\eta_s$ is integral and $\eta_s\le1$ on $\Delta$, and $\conv(v_j:j\in s')\subset\partial\Delta$.
\item If $F\subset s'$ has at most three elements, then $(v_j)_{j\in F}$ is a $\Z$-basis of $\Z^4\cap\langle v_j:j\in F\rangle_\R$.
\item Let $0\ne b=\sum_{j\in s}c_j\vh_j\in\Z^5$ with $0\le c_j<1$. Then $c_0=0$, $0<c_j<1$ for all $j\in s'$, $\sum_jc_j=2$, and $s$ is the only maximal simplex with $b\in\sigma_s$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The first part of the proof of Lemma~\I{lem:boundary} does not use (U2) and shows that $\conv(v_j:j\in s')\subset\partial\Delta$ and $\eta_s\le1$ on $\Delta$. As this simplex has dimension $3$, $\{\eta_s=1\}\cap\Delta$ is a facet, and $\eta_s$ is integral because $\Delta$ is reflexive.

(b) Let $L:=\Z^4\cap\langle v_j:j\in F\rangle_\R$. By (a), $\eta_s$ maps $L$ onto $\Z$, and $L\cap\{\eta_s=1\}$ is the set of the lattice points of the affine span of the $v_j$, $j\in F$. The simplex $\conv(v_j:j\in F)$ is a face of $\cT$ and has no lattice points other than its vertices. A segment or a triangle with this property is unimodular in the lattice of its affine span (Pick's theorem). So the differences of the $v_j$ generate $L\cap\ker\eta_s$, and the $v_j$ generate $L$.

(c) The integral form $\hat\eta_s(m):=m_0-\eta_s(m_1,\dots,m_4)$ on $\Z^5$ has $\hat\eta_s(\vh_0)=1$ and $\hat\eta_s(\vh_j)=0$ for $j\in s'$. So $c_0=\hat\eta_s(b)\in\Z$ and $c_0=0$. If some $c_j$ with $j\in s'$ were $0$, then $\sum_{s'}c_jv_j$ would be a lattice point in the span of at most three $v_j$, and $c=0$ by (b). The number $e:=\sum_{s'}c_j$ is the first coordinate of $b$, so $e\in\{1,2,3\}$. If $e=1$, then $\sum_{s'}c_jv_j$ is a lattice point of $\conv(v_j:j\in s')$ that is not a vertex, which contradicts (U1). If $e=3$, the same holds for $\sum_{s'}(1-c_j)v_j$. So $e=2$. Finally $b$ is in the relative interior of $\cone(\vh_j:j\in s')$. If $b\in\sigma_t$, then $s'\subset t$ and $t=s$, since two maximal cones meet in the cone over the common vertices.
\end{proof}

Let $\mathfrak B$ be the set of all $b$ as in (c), for all $s$. We call them \emph{box elements}, and write $s(b)$ for the simplex and $c(b)=(c_j)\in\Q^{N+1}$ for the vector of the coefficients, extended by $0$. For given $s$ the box elements and $0$ represent the classes of $\Z^5/\bigoplus_{j\in s}\Z\vh_j$. So there are $\qq_s-1$ of them, and $\beta:=\#\mathfrak B=\sum_s(\qq_s-1)$.

As in Lemma~\I{lem:psi}, for every $y\in C$ there is a unique $\psi(y)\in\R_{\ge0}^{N+1}$ with $\rho(\psi(y))=y$ and support a face. If $m\in M\cap\sigma_s$, then $\psi(m)=c+u$ with $u\in\N^s$ and $c\in[0,1)^s$, and $c=0$ or $c=c(b)$ for a box element $b$ with $s(b)=s$. So $\psi(m)\in\qq^{-1}\N^{N+1}$, and
\begin{equation}\label{g:eq:psi0}
  \psi(m)_0=\hat\eta_s(m)=m_0-\eta_s(m_1,\dots,m_4)
\end{equation}
is an integer. It is at least $1$ if and only if $m$ is in the interior of $C$, because $\eta_s(m_1,\dots,m_4)$ is the gauge of $\Delta$ at $(m_1,\dots,m_4)$ (proof of Theorem~\I{thm:T1}(d)). We have $|\psi(m)|=\deg m$, $\psi(pm)=p\,\psi(m)$ and $\psi(\vh_i)=\eps_i$.

For $\lambda\in\LL_\Q$ let $\nu(\lambda)\in\Q^r$ be the vector of its coordinates, $\lambda=\sum_k\nu_k(\lambda)\ell^{(k)}$. For $u\in\Q_{\ge0}^{N+1}$ put $\rel(u):=u-\psi(\rho(u))\in\LL_\Q$ and $\nu(u):=\nu(\rel(u))$. As in Lemma~\I{lem:rel}, $\rel(u)=\sum_{i\notin s}u_i\rel_{s,i}$ if $\rho(u)\in\sigma_s$. Hence $\nu(u)\in\Q_{\ge0}^r$, and $\nu(u)=0$ if and only if $\supp u$ is a face. If $u=\psi(m)+u'$ with $m\in M$, $u'\in\qq^{-1}\N^{N+1}$ and $\rho(u')\in M$, then $\rel(u)\in\LL_\Q\cap\qq^{-1}\Z^{N+1}=\qq^{-1}\LL$, so $\nu(u)\in\qq^{-1}\N^r$.

\subsection{Dwork cohomology on the Kummer cover}\label{g:ss:orb-ring}
For a ring $B$ with elements $y_1,\dots,y_r$ and $\nu\in\qq^{-1}\N^r$ we write $z^\nu:=y^{\qq\nu}$, so $z_k=y_k^\qq$. Let $S_B$ be the free $B$-module with the basis $e_m$, $m\in M$, and the product
\[
  e_me_{m'}:=z^{\nu(\psi(m)+\psi(m'))}\,e_{m+m'} .
\]
It is commutative and associative by the computation of Lemma~\I{lem:cocycle}. For $\qq=1$ it is the ring of Part~I. If $a_i=\mathsf a_i^\qq$ with units $\mathsf a_i$ and $y_k=\mathsf a^{\ell^{(k)}}$, then $e_m\mapsto\mathsf a^{\qq\psi(m)}x^m$ is an isomorphism with $B[x^M]$ that maps $\sum e_i$ to $x_0f$, where $e_i:=e_{\vh_i}$. So this is the ring that belongs to the pull-back of the family to the cover $y_k^\qq=z_k$. From here on $B$ is a $\Z[1/\qq]$-algebra. As in Part~I we have $e^u=z^{\nu(u)}e_{\rho(u)}$ for $u\in\N^{N+1}$, the operators $\delta_j$, $W_j$, $D_j=\delta_j+\pi W_j$ and, with derivations $\vth_k$ such that $\qq\,\vth_ky_l=\delta_{kl}y_l$, so that $\vth_kz^\nu=\nu_kz^\nu$ for $\nu\in\qq^{-1}\N^r$,
\[
  \DD_i=\tvth_i+\pi e_i,\qquad\tvth_i(c\,e_m)=\bigl((\ell_i\cdot\vth)c+\psi(m)_i\,c\bigr)e_m .
\]
From now on $p$ is odd and $p\nmid\qq$. We take $B=\cO[[y]]$ with $\phi(y_k)=y_k^p$ and $\vth_k:=\qq^{-1}y_k\partial/\partial y_k$, which maps $\cO[[y]]$ into itself and is $z_k\partial/\partial z_k$ on $\cO[[z]]$. The numbers $\psi(m)_i$ are in $\Z_{(p)}$. Let $H_y:=S_{\cA_y}/\sum_jD_jS_{\cA_y}$, and $\nabla_k:=\sum_ic_{k,i}\DD_i$ with $c_k\in\Z^{N+1}$, $c_k\cdot\ell^{(k')}=\delta_{kk'}$; these exist, since $\LL$ is a direct summand of $\Z^{N+1}$. At $y=0$ let $H_0:=S_{(K,0)}/\sum_jD_jS_{(K,0)}$, with $\vth_k=0$, and $1_b:=\pi^2[e_b]\in H_0$ for $b\in\mathfrak B$.

\begin{proposition}\label{g:prop:orb-fibre}
Suppose $p\nmid\qq$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item For every $\Z_{(p)}$-algebra $B'$, with $y=0$,
\[
  S_{(B',0)}=B'[\cT]\oplus\bigoplus_{b\in\mathfrak B}e_b\cdot B'[e_j:j\in s(b)]
\]
as a module over the Stanley--Reisner ring $B'[\cT]$, with $e_ie_b=0$ for $i\notin s(b)$. The sequence $W_0,\dots,W_4$ is regular on it, and the quotient is a free $B'$-module, whose part of degree $d$ has the rank $\dim R_{\Q,d}+\beta\,\delta_{d,2}$ and is $0$ for $d>4$.
\item $W_0,\dots,W_4$ is regular on $S_{\cO[[y]]}$ with a free quotient of rank $V:=\sum_s\qq_s$. With this value of $V$, and with the ranks of \textup{(a)} in place of $h_d$, Theorem~\textup{\I{thm:T3}}, Theorem~\textup{\I{thm:T5}} and Theorem~\textup{\I{thm:T6}(a)--(f)} hold for the bases $(\cO[[y]],y)$ and $(\cO,0)$. Here a base is a ring with elements $y_k$, a Frobenius base has $\phi(y_k)=y_k^p$, and a differential base has $\qq\,\vth_ky_l=\delta_{kl}y_l$ and $\vth_k\phi=p\,\phi\vth_k$. In particular $H_y$ is a free $\cA_y$-module of rank $V$. By \textup{(d)} of the last theorem for $\cO[[y]]\to\cO$ we have $H_y/(y)H_y=H_0$, and Dwork's operator induces a horizontal map $\alpha\colon H_y\to\phi^*H_y$ with reduction $\alpha_0\colon H_0\to H_0$ modulo $(y)$.
\item $H_0=R_K[1]\oplus\bigoplus_{b\in\mathfrak B}K\cdot1_b$. On $R_K[1]$ the operator $\DD_i$ is the multiplication by $n_i$, and $\DD_i1_b=0$. For $b\in\mathfrak B$, $c=c(b)$ and $u\in\N^{s(b)}$
\begin{equation}\label{g:eq:B1}
  \pi^{2+|u|}[e_be^u]=\prod_{j\in s(b)}(-c_j)_{u_j}\cdot1_b .
\end{equation}
The image of $e_0S_{(K,0)}$ in $H_0$ is $(n_0R_K)[1]$.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) At $y=0$ we have $e_me_{m'}=e_{m+m'}$ if $m$ and $m'$ lie in a common cone, and $e_me_{m'}=0$ otherwise. The points $m\in M$ with $\psi(m)$ integral give $B'[\cT]$. The others are the $b+\rho(u)$ with $b\in\mathfrak B$, $u\in\N^{s(b)}$, and $e_{b+\rho(u)}=e_be^u$. Since $b$ is in no other maximal cone, $e_ie_b=0$ for $i\notin s(b)$. This is the decomposition.

Let $B'=k$ be a field of characteristic $0$ or $p$. In the proof of Theorem~\I{thm:T2a}(a) the condition (U2) is used only to see that the restrictions $\operatorname{res}_s(\Theta_j)$ are a basis of the linear forms in the $X_j$, $j\in s$. This is true because the determinant $\pm\qq_s$ is not zero in $k$. So the $W_j$ are a regular sequence on $k[\cT]$, with a quotient whose Hilbert series does not depend on $k$ and is that of $R_\Q$; in particular it vanishes in degrees $>4$. On $e_bk[e_j:j\in s(b)]$ the $W_j$ act as five linearly independent linear forms in five variables. So they are regular, and the quotient is $k\cdot e_b$, of degree $2$. As in the proof of Theorem~\I{thm:T2a}(b), (c), Lemma~\I{lem:lift} over $\Z_{(p)}$ with $\fa=(p)$ gives the statement for $\Z_{(p)}$, and then for all $\Z_{(p)}$-algebras.

(b) The first statement follows from (a) and Lemma~\I{lem:lift} with $\fa=(y)$, as in Theorem~\I{thm:T2b}; the total rank is $\dim R_\Q+\beta=\sum_s1+\sum_s(\qq_s-1)$. The proofs of the quoted theorems, including those of Lemma~\I{lem:conn}, Lemma~\I{lem:twist}, Proposition~\I{prop:estimates}, Proposition~\I{prop:commute} and of the lemmas in Section~\I{ss:comparison}, use only the following properties of $S_B$:
\begin{itemize}
\item the $e_m$ are a basis, there are finitely many of each degree, and the structure constants are monomials with coefficient $1$; those of $(pm,pm')$ are the $p$-th powers of those of $(m,m')$, because $\psi(pm)=p\,\psi(m)$;
\item $e_i^k=e_{k\vh_i}$, and $pM=M\cap p\Z^5$;
\item $\tvth_i$ is a derivation with $\tvth_i(e_{i'})=\delta_{ii'}e_{i'}$ and $\sum_i\vh_{i,j}\tvth_i=\delta_j$, and the $\psi(m)_i$ are $p$-integral;
\item $W_0,\dots,W_4$ is regular with a projective quotient that vanishes in degrees $>4$. The rank of its part of degree $d$ is computed from the Hilbert series of $S_B\otimes k$ for the residue fields $k$ of $B$, which is $(1-t)^{-5}\sum_d(\dim R_{\Q,d}+\beta\delta_{d,2})t^d$ by (a), since it depends only on the degrees of the $m\in M$.
\end{itemize}
All of these hold here. That the $\nabla_k$ do not depend on the choice of the $c_k$ follows because a vector in $\Q^{N+1}$ orthogonal to $\LL$ is a rational combination of the rows of $\rho$, and the $D_j$ act as $0$ on $H_y$.

(c) The operators $\delta_j$, $W_j$, $D_j$ and $\DD_i$ respect the decomposition in (a). So the Koszul complexes split, and the arguments in the proof of Theorem~\I{thm:T3} apply to each summand. Indeed they use only a graded module $P=\bigoplus_dP_d$ over $K$ with operators $\delta_j$ of degree $0$ and $W_j$ of degree $1$ such that the $W_j$ commute with each other, the $D_j=\delta_j+\pi W_j$ commute with each other, and the sequence of the $W_j$ is $P$-regular; and they give $\gr_d(P/\sum_jD_jP)\cong(P/\sum_jW_jP)_d$. Now use (a). Hence the quotient of $K[\cT]$ by the $D_j$ has the dimension $\dim R_\Q$, and that of each $e_bK[e_j:j\in s(b)]$ has the dimension $1$. With this dimension count the proof of Theorem~\I{thm:T4}(a), (b) applies to $K[\cT]$ and gives $R_K[1]$ with $\DD_i=n_i$. Let $b\in\mathfrak B$, $s=s(b)$, $c=c(b)$. For $i\in s$ there is $y\in\Q^5$ with $\sum_jy_j\vh_{i',j}=\delta_{ii'}$ for all $i'\in s$. As $e_{i'}e_b=0$ for $i'\notin s$,
\[
  \sum_jy_jD_j(e_be^u)=(c_i+u_i)\,e_be^u+\pi e_i\,e_be^u=\DD_i(e_be^u).
\]
So $\DD_i=0$ on the quotient $P_b$ of $e_bK[e_j:j\in s]$ for $i\in s$, and for $i\notin s$ we have $\DD_i(e_be^u)=0$ already in $S$. It follows that $\pi[e_be^{u+\eps_i}]=-(c_i+u_i)[e_be^u]$, which gives \eqref{g:eq:B1} by induction and shows that $P_b$ is spanned by $1_b$. As $\dim P_b=1$, $1_b\neq0$. In \eqref{g:eq:B1} we have $c_0=0$, so $[e_be^u]=0$ if $u_0\ge1$. The image of $e_0K[\cT]$ is $(n_0R_K)[1]$ by Lemma~\I{lem:falling}, as in Proposition~\I{prop:Hplus-gen}.
\end{proof}

In particular the operators $\nabla_k$ on $H_0$ commute and are nilpotent: they are $N_k$ on $R_K[1]$ and $0$ on the $1_b$. We write $N_k$ for them.

\subsection{The frame}\label{g:ss:orb-frame}
In Part I the frame $T$ was computed from the class $[1]$. This is not enough here. But there is an explicit formula for all monomials. For $w\in\Q^{N+1}$ with $\rho(w)\in\Z^5$ put
\[
  c_i:=\{-w_i\}\in[0,1),\qquad k_i:=w_i+c_i=\lceil w_i\rceil\in\Z .
\]
If $\supp c$ is a face, then $\rho(c)=\rho(k)-\rho(w)\in\Z^5$ is $0$ or a box element $b$ with $c=c(b)$. In the first case put $1_{\rho(c)}:=[1]$. Define
\begin{equation}\label{g:eq:E}
  E(w):=\prod_{i=0}^N\gfun(n_i-c_i;k_i)\cdot1_{\rho(c)}\in H_0,\qquad\text{and}\quad E(w):=0\ \text{ if $\supp c$ is not a face}.
\end{equation}
Here $\gfun(x;a)=\prod_{j=1}^a(x+j)^{-1}$ for $a\ge0$ and $\prod_{j=a+1}^0(x+j)$ for $a<0$, as in Section~\I{sec:interior}, and $n_i$ stands for the operator $\DD_i$ on $H_0$. If $c_i\ne0$, all factors $n_i-c_i+j$ are invertible. From $\gfun(x;a-1)=(x+a)\gfun(x;a)$ we get
\begin{equation}\label{g:eq:E-rec}
  (n_i+w_i)\,E(w)=E(w-\eps_i)\qquad(i=0,\dots,N),
\end{equation}
as $c$ is the same for $w$ and $w-\eps_i$. For $m\in M$ put
\[
  J_m:=\sum_{\lambda\in\qq^{-1}\LL}z^{\nu(\lambda)}\,E(\lambda-\psi(m)).
\]

\begin{proposition}\label{g:prop:orb-frame}
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $E(\lambda-\psi(m))\ne0$, then $\nu(\lambda)\in\qq^{-1}\N^r$. So $J_m\in H_0[[y]]$.
\item The $K[[y]]$-linear map with $\pi^{\deg m}e_m\mapsto J_m$ induces an isomorphism
\[
  \mathcal J\colon\Hhat_y:=H_y\otimes_{\cA_y}K[[y]]\to H_0[[y]],\qquad\mathcal J\circ\nabla_k=(\vth_k+N_k)\circ\mathcal J,\qquad\mathcal J\equiv\id\bmod(y).
\]
Its inverse $T$ is the only $K[[y]]$-linear map $H_0[[y]]\to\Hhat_y$ with $\nabla_kT=T(\vth_k+N_k)$ and $T\equiv\id$ modulo $(y)$.
\item If $m$ is in the interior of $C$, then $J_m\in(n_0R_K)[1][[y]]$.
\item $\mathcal J(\omega)=J_{\vh_0}=n_0I^+(z)$ is a power series in $z$, with $I^+$ as in \Ieq{eq:Iplus}.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) Let $w=\lambda-\psi(m)$, $E(w)\ne0$ and $I:=\{i:w_i<0\}$. We claim that $I$ is a face. If $\rho(c)=b$ is a box element, then $n_i1_b=0$ for all $i$. If $i\in I$ and $c_i=0$, then $k_i=w_i<0$ and $\gfun(n_i;k_i)$ is divisible by $n_i$, so $E(w)=0$, a contradiction. Hence $I\subset\supp c$. If $c=0$, then $E(w)$ is a multiple of $\prod_{i\in I}n_i$, which is not $0$, so $I$ is a face. Now write $w=w^+-w^-$ with $w^\pm\ge0$ of disjoint supports. Then $\rho(w^-)=m+\rho(w^+)$ and $\supp w^-=I$ is a face, so $w^-=\psi(m+\rho(w^+))$ and
\[
  \lambda=\psi(m)+w^+-\psi\bigl(\rho(\psi(m)+w^+)\bigr)=\rel(\psi(m)+w^+).
\]
So $\nu(\lambda)\ge0$, and $\lambda\in\qq^{-1}\LL$.

(b) We have $\Hhat_y=S_{K[[y]]}/\sum_jD_jS_{K[[y]]}$, because the $D_j$ are linear and the tensor product is right exact. Let $\mathcal J$ be the map on $S_{K[[y]]}$ with $\pi^{\deg m}e_m\mapsto J_m$. We have
\[
  \DD_i(\pi^{\deg m}e_m)=\psi(m)_i\,\pi^{\deg m}e_m+z^{\nu(\lambda_0)}\,\pi^{\deg m+1}e_{m+\vh_i}
\]
with $\lambda_0:=\rel(\psi(m)+\eps_i)=\psi(m)+\eps_i-\psi(m+\vh_i)\in\qq^{-1}\LL$.
The coefficient of $z^{\nu(\lambda)}$ in the image of this element is
\begin{align*}
  \psi(m)_iE(\lambda-\psi(m))+E\bigl(\lambda-\lambda_0-\psi(m+\vh_i)\bigr)
  &=\psi(m)_iE(\lambda-\psi(m))+E(\lambda-\psi(m)-\eps_i)\\
  &=(n_i+\lambda_i)E(\lambda-\psi(m))
\end{align*}
by \eqref{g:eq:E-rec}. As $(\ell_i\cdot\vth)z^{\nu(\lambda)}=\lambda_iz^{\nu(\lambda)}$, we get $\mathcal J\circ\DD_i=(\ell_i\cdot\vth+n_i)\circ\mathcal J$ on $S_{K[[y]]}$, by the Leibniz rule. Multiply by $\vh_{i,j}$ and sum over $i$: we have $\sum_i\vh_{i,j}\ell_i=0$, and $\sum_i\vh_{i,j}n_i$ is the action of $D_j$ on $H_0$, which is $0$. So $\mathcal J\circ D_j=0$, and $\mathcal J$ is defined on $\Hhat_y$ and satisfies the differential equations. Modulo $(y)$ only $\lambda=0$ contributes. If $\psi(m)=c+u$ with $u\in\N^{N+1}$, $c\in[0,1)^{N+1}$, then $E(-\psi(m))=\prod_i\gfun(n_i-c_i;-u_i)\,1_{\rho(c)}=\prod_i(n_i-c_i)_{u_i}1_{\rho(c)}$. This is $\pi^{\deg m}[e_m]$, by \Ieq{eq:eu} if $c=0$, and by \eqref{g:eq:B1} if $c\ne0$. So $\mathcal J\equiv\id$ modulo $(y)$. Both sides are free of rank $V$ over the local ring $K[[y]]$, so $\mathcal J$ is an isomorphism. The uniqueness of $T$ is shown as in Proposition~\I{prop:frame}: the coefficient $D_e$ of $y^e$ in $\mathcal JT'$, for another such map $T'$, satisfies $(\qq^{-1}e_k+\ad N_k)D_e=0$, so $D_e=0$ for $e\ne0$.

(c) Let $m$ be in the interior of $C$, $w=\lambda-\psi(m)$ and $E(w)\neq0$. For a maximal simplex $s$ let $\hat\eta_s$ be as in the proof of Lemma~\ref{g:lem:box}. It is $\ge0$ on $C$ and positive in the interior, $\hat\eta_s(\vh_i)\ge0$ for all $i$, and $\hat\eta_s(\vh_i)=0$ for $i\in s'$. Since $\rho(w)=-m$,
\begin{equation}\label{g:eq:hw-sum}
  -\hat\eta_s(m)=\sum_{i\notin s'}w_i\,\hat\eta_s(\vh_i).
\end{equation}
Suppose that $\rho(c)=b$ is a box element, and take $s=s(b)$. For $i\notin s'$ we have $c_i=0$ and $w_i=k_i$, and $w_i\ge0$ since otherwise $n_i1_b=0$ would give $E(w)=0$. So the right side of \eqref{g:eq:hw-sum} is $\ge0$, but the left side is negative. Hence $c=0$ and $w=k\in\Z^{N+1}$. If $w_0<0$, then $E(w)$ is divisible by $n_0$, as claimed. If $w_0\ge0$, then the face $I=\{i:w_i<0\}$ does not contain $0$, so $I\subset s'$ for some maximal $s$, and again the right side of \eqref{g:eq:hw-sum} is $\ge0$, a contradiction.

(d) $\vh_0$ is in the interior of $C$. By the proof of (c) only $\lambda$ with $\lambda-\eps_0\in\Z^{N+1}$ contribute to $J_{\vh_0}$, that is $\lambda=\sum_kd_k\ell^{(k)}\in\LL$, $d=\nu(\lambda)\in\N^r$, and $E(\lambda-\eps_0)=(n_0+\lambda_0)E(\lambda)=(n_0+\ell_0\cdot d)\prod_i\gfun(n_i;\ell_i\cdot d)$ by \eqref{g:eq:E-rec}. If $E(\lambda)\ne0$, then $\lambda=\rel(\lambda^+)$ by the proof of (a) with $m=0$, and $\lambda_0\le0$, because $(\rel_{s,i})_0=-\hat\eta_s(\vh_i)\le0$. If $E(\lambda)=0$, the term is $0$. So only the $d\in\N^r$ with $\ell_0\cdot d\le0$ contribute, and for these the claim is the identity \Ieq{eq:Iplus-coeff}, which holds in $R_\Q$.
\end{proof}

\subsection{The constant term}
\begin{proposition}\label{g:prop:orb-alpha0}
Suppose $p\nmid\qq$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\alpha_0(Q\,[1])=\Lambda(\Gam\,Q)\,[1]$ for $Q\in R_K$.
\item Let $b\in\mathfrak B$, $s=s(b)$, $c=c(b)$, and let $b'\in\mathfrak B$ be the box element of $s$ with $pb'\equiv b$ modulo $\bigoplus_{j\in s}\Z\vh_j$. Then
\[
  \alpha_0(1_b)=p^2\prod_{j\in s'}\frac1{\Gamma_p(1-c_j)}\cdot1_{b'} .
\]
\end{enumerate}
\end{proposition}
\begin{proof}
(a) By \Ieq{eq:alpha-em} at $y=0$, $\alpha_0(1)$ is the sum of the $\lambda_ue_{\rho(u)/p}$ over the $u\in\N^{N+1}$ with support in a maximal $s$ and $\rho(u)=pm'$, $m'\in M$. Then $\psi(m')=u/p$ lies in $\frac1{\qq_s}\Z^s\cap\frac1p\Z^s=\Z^s$, because $p\nmid\qq_s$. So $\alpha_0(1)=\sum_j\lambda_{pj}e^j$ is given by \Ieq{eq:alpha01} and lies in the completion of $K[\cT]$. The proof of Proposition~\I{prop:alpha01} now applies with the summand $R_K[1]$ of $H_0$, on which $\DD_i$ acts as the nilpotent $n_i$, and gives $\alpha_0[1]=\prod_iG(n_i)[1]=\Lambda(\Gam)[1]$ (Theorem~\I{thm:T7}(a)). Finally $\alpha_0N_k=pN_k\alpha_0$ by horizontality.

(b) Multiplication by $p$ is bijective on $\Z^5/\bigoplus_{j\in s}\Z\vh_j$, whose order is prime to $p$; so $b'$ exists and is unique. Let $c'=c(b')$. The numbers $\mu_j:=pc'_j-c_j$ are integers with $-1<\mu_j<p$ for $j\in s'$, so $0\le\mu_j\le p-1$, and $\mu_0=0$. By \Ieq{eq:alpha-em}, $\alpha_0(e_b)=\sum_u\lambda_ue_{(b+\rho(u))/p}$ over the $u\in\N^s$ with $b+\rho(u)\in pM$. The point $(b+\rho(u))/p$ has the class of $b'$, so $(c+u)/p=c'+u'$ with $u'\in\N^s$, that is $u=\mu+pu'$. As in the proof of Proposition~\I{prop:alpha01} the series converges in a space $L(b_0)$ with $\frac1{p-1}<b_0<\frac{p-1}p$, from which the map to $H_0$ is continuous. So we may pass to the classes term by term, and with \eqref{g:eq:B1}
\[
  \alpha_0(1_b)=\prod_{j\in s}G_{\mu_j}(-c'_j)\cdot1_{b'},\qquad G_\mu(x):=\sum_{i\ge0}\lambda_{\mu+pi}\,\pi^{-i}\,(x)_i\qquad(0\le\mu\le p-1).
\]
By Lemma~\I{lem:dwork-bound}, $\ord(\lambda_{\mu+pi}\pi^{-i})\ge i\kappa$, so $G_\mu$ converges uniformly on $\Zp$ and is continuous. For $a\in\N$ compare the coefficients of $x^{pa+\mu}$ in $\exp(\pi x)=\theta(x)\exp(\pi x^p)$:
\[
  G_\mu(a)=\sum_i\lambda_{\mu+pi}\,\pi^{-i}\frac{a!}{(a-i)!}=\frac{\pi^{\mu}(-p)^aa!}{(pa+\mu)!}=\frac{(-1)^{\mu+1}\pi^\mu}{\Gamma_p(pa+\mu+1)},
\]
because $\Gamma_p(pa+\mu+1)=(-1)^{pa+\mu+1}(pa+\mu)!/(p^aa!)$ and $p$ is odd. By continuity $G_\mu(x)=(-1)^{\mu+1}\pi^\mu\,\Gamma_p(px+\mu+1)^{-1}$ on $\Zp$. For $x=-c'_j$ the argument is $1-c_j$. The factor for $j=0$ is $G_0(0)=1$. Since $\sum_{s'}\mu_j=2p-2$ is even and $\pi^{2p-2}=p^2$, the claim follows.
\end{proof}

\subsection{Proof of the theorem}
Let $T=\mathcal J^{-1}$, and let $\phi^*T\colon H_0[[y]]\to\phi^*\Hhat_y$ be its base change along $\phi$; so $(\phi^*T)^{-1}(x\otimes1)=\phi(T^{-1}x)$, where $\phi$ acts on coefficients. We have $\alpha=(\phi^*T)\circ\alpha_0\circ T^{-1}$ over $K[[y]]$, as in Proposition~\I{prop:rigid}(b): since $\nabla_kT=T(\vth_k+N_k)$ and $\vth_k\phi=p\,\phi\vth_k$, we have $(\phi^*\nabla)_k\,\phi^*T=\phi^*T(\vth_k+pN_k)$. So $\Xi:=(\phi^*T)^{-1}\alpha T$ satisfies $\vth_k(\Xi)+pN_k\Xi-\Xi N_k=0$. For the coefficient $\Xi_e$ of $y^e$ this says that $\qq^{-1}e_k\Xi_e=\Xi_eN_k-pN_k\Xi_e$. The right side is a nilpotent operator applied to $\Xi_e$, because the $N_k$ are nilpotent on $H_0$. So $\Xi_e=0$ for $e\neq0$, and $\Xi=\Xi_0=\alpha_0$. Write $n_0R_K$ for $(n_0R_K)[1]\subset H_0$.

\emph{Step 1: the interior part over $\cA_y$.} Let $H_y^+:=\sum_\beta\cA_y\nabla^\beta\omega$. By Proposition~\ref{g:prop:orb-frame}(d), $T^{-1}(\nabla^\beta\omega)=(\vth+N)^\beta(n_0I^+)$ lies in $(n_0R_K)[[y]]$ and is $\equiv N^\beta n_0$ modulo $(y)$. The $N_k$ generate $R_K$. So by Nakayama's lemma $H_y^+\otimes K[[y]]$ has the image $\Hhat{}^+_y:=T((n_0R_K)[[y]])$ in $\Hhat_y$, a direct summand of rank $r^+$. The proof of Theorem~\I{thm:summand} applies to $H_y/H_y^+$, with Lemmas~\I{lem:fitting-diff} and~\I{lem:diff-ideal} for the derivations $\qq\vth_k=y_k\partial/\partial y_k$ of $\cA_y$. It shows that $H_y^+$ is a direct summand of $H_y$, projective of rank $r^+$, and that $H_y^+=H_y\cap\Hhat{}_y^+$. Let $P$ be the image of $e_0S_{\cA_y}$ in $H_y$. It is stable under the $\DD_i$, so it contains $H_y^+$. The ideal $e_0S_{\cA_y}$ is spanned by the $e_0e_m=e_{m+\vh_0}$, and $m+\vh_0$ is in the interior of $C$. By Proposition~\ref{g:prop:orb-frame}(c), $P\subset H_y\cap\Hhat{}_y^+=H_y^+$. So $P=H_y^+$.

\emph{Step 2: descent to $z$.} Every power series in $y$ is a unique sum $\sum_ay^ag_a(z)$ over $a\in\{0,\dots,\qq-1\}^r$. So
\[
  \cA_y=\bigoplus_ay^a\cA\qquad\text{and}\qquad\Hhat{}_y^+=\bigoplus_ay^a\,T\bigl((n_0R_K)[[z]]\bigr).
\]
By Proposition~\ref{g:prop:orb-frame}(d) and since $(n_0R_K)[[z]]$ is stable under the $\vth_k+N_k$, we have $H^+\subset T((n_0R_K)[[z]])$. So the sum $H_y^+=\sum_ay^aH^+$ is direct. This means that $H^+\otimes_\cA\cA_y\to H_y^+$ is bijective, and that $H^+$ is a direct summand of the $\cA$-module $H_y^+$. The latter is finitely generated and projective over $\cA_y$, which is finite and free over $\cA$. So $H^+$ is finitely generated and projective over $\cA$, and its rank is $r^+$, since $\Spec\cA_y\to\Spec\cA$ is surjective. This proves (a).

\emph{Step 3: $\alpha$.} Since $\phi$ maps $\cA$ into $\cA$, Step~2 gives $\phi^*H_y^+=H^+\otimes_{\cA,\phi}\cA_y=(\phi^*H^+)\otimes_\cA\cA_y=\bigoplus_ay^a\,\phi^*H^+$. For $x\in H^+$ and $g\in\cA$ we have $(\phi^*T)^{-1}(x\otimes g)=g\,\phi(T^{-1}x)\in(n_0R_K)[[z]]$; so $\phi^*H^+\subset(\phi^*T)((n_0R_K)[[z]])$. By Proposition~\ref{g:prop:orb-alpha0}(a), $\alpha_0(n_0Q)=p\,n_0\Lambda(\Gam Q)$, so $\alpha_0$ preserves $n_0R_K$. As at the end of the proof of Theorem~\I{thm:summand}, $\alpha(H_y^+)\subset\phi^*H_y\cap\phi^*\Hhat{}_y^+=\phi^*H_y^+$. Let $x\in H^+$. Then $\alpha(x)=\sum_ay^ax_a$ with $x_a\in\phi^*H^+$. On the other hand $\alpha(x)=(\phi^*T)\alpha_0(T^{-1}x)$ is in $(\phi^*T)((n_0R_K)[[z]])$, because $\alpha_0$ is $K$-linear and does not depend on $y$. So $x_a=0$ for $a\ne0$, and $\alpha(x)\in\phi^*H^+$. This is (b).

\emph{Step 4: the constant.} Put $T^+(Q):=T(Qn_0)$ for $Q\in\Rbar_K[[z]]$. The image of $H^+\otimes_\cA K[[z]]$ in $\Hhat_y$ is contained in $T((n_0R_K)[[z]])$ and equal to it by Nakayama's lemma, and both modules are free of rank $r^+$ over $K[[z]]$. So $T^+$ is an isomorphism onto $H^+\otimes_\cA K[[z]]$, with $(T^+)^{-1}\omega=I^+$. If $T'$ is another map as in (c), then the coefficients $D_d$ of $(T^+)^{-1}T'$ satisfy $(d_k+\ad N_k)D_d=0$. So $(T^+)^{-1}T'$ is a constant map that commutes with the $N_k$, hence the multiplication by some $\delta\in\Rbar_K$, and $\delta=1$ by the condition on $\omega$. Finally
\[
  \alpha(T^+Q)=(\phi^*T)\bigl(\alpha_0(n_0Q)\bigr)=p\,(\phi^*T)\bigl(n_0\Lambda(\Gam Q)\bigr)=p\,\phi^*T^+\bigl(\Lambda(\Gam Q)\bigr)
\]
for $Q\in\Rbar_K$, and then for $Q\in\Rbar_K[[z]]$, since both sides are $K[[z]]$-linear in $Q$ if $\Lambda\circ\Gam$ acts on the coefficients. As in Theorem~\I{thm:T7}, $\sum_in_i=0$ and $R_{\Q,d}=0$ for $d>4$ give $\Gam=1+\zeta_p(3)\,c_3$ with $c_3=\frac13\sum_{i=0}^Nn_i^3$. It remains to show that $c_3=\chi\,\pt$ in $\Rbar_\Q$. This is Proposition~\ref{g:prop:orb-euler}(b).

\subsection{The Euler number}\label{g:ss:orb-euler}
\begin{proposition}\label{g:prop:orb-euler}
\begin{enumerate}[label=\textup{(\alph*)}]
\item A generic anticanonical hypersurface $X\subset\PP_\Sigma$ is smooth, contains no torus-fixed point, and has $c_1(T_X)=0$.
\item The restriction of divisor classes to $X$ defines a linear form $\int_X$ on $R_{\Q,3}$ that induces an isomorphism $\Rbar_{\Q,3}\to\Q$. With $\pt\in\Rbar_{\Q,3}$ defined by $\int_X\pt=1$ and $\chi=\int_Xc_3(T_X)$ we have $\frac13\sum_{i=0}^Nn_i^3=\chi\,\pt$ in $\Rbar_\Q$.
\end{enumerate}
\end{proposition}
\begin{proof}
By Lemma~\ref{g:lem:box}(b) all cones of $\Sigma$ of dimension at most $3$ are unimodular. So the singular points of $\PP_\Sigma$ are among the finitely many torus-fixed points. Let $U\subset\PP_\Sigma$ be the smooth locus. The integral forms $\eta_s$ show that $-K_{\PP_\Sigma}=\sum_{i\ge1}D_i$ is a Cartier divisor. For a maximal simplex $s$ the character $x^{-\eta_s}$ is a section of $\cO(\sum_{i\ge1}D_i)$ with the divisor of zeros $\sum_{i\ge1}(1-\eta_s(v_i))D_i\ge0$ (Lemma~\ref{g:lem:box}(a)). This divisor does not meet the chart of $\cone(v_j:j\in s')$. These charts cover $\PP_\Sigma$; so $|-K_{\PP_\Sigma}|$ has no base points. Moreover $-K_{\PP_\Sigma}$ is the pull-back of the anticanonical divisor of the Fano variety of the fan over the faces of $\Delta$. It is nef and big. By Bertini's theorem a generic member $X$ is smooth on $U$ \cite[Thm.\ 4.1]{KollarPairs}, and since there are no base points, it does not contain any of the finitely many fixed points. So $X\subset U$, and $X$ is smooth.

Choose a smooth projective toric variety $\PP'$ with a toric morphism $\varpi\colon\PP'\to\PP_\Sigma$ that is an isomorphism over $U$; it is given by a refinement of $\Sigma$ that does not change the unimodular cones \cite[Thm.\ 11.1.9]{CLS}. We consider $X$ as a subvariety of $\PP'$. For $i\ge1$ a multiple $eD_i$ is a Cartier divisor, and we put $\xi_i:=\frac1ec_1(\varpi^*\cO(eD_i))\in H^2(\PP',\Q)$. If $\{v_i:i\in I\}$ are not the vertices of a simplex of $\cT$, then $\bigcap_{i\in I}D_i=\emptyset$, so the pull-backs of the canonical sections of the $\cO(eD_i)$, $i\in I$, have no common zero, and $\prod_{i\in I}\xi_i=0$: up to a factor it is the top Chern class of a sum of line bundles that has a section without zeros. As $0$ lies in every maximal simplex, a set of vertices is a face of $\cT$ if it is one after removing $0$. So the monomial relations of $R_\Q$ involve only the $n_i$ with $i\ge1$. The linear relations $\sum_{i\geq1}\eta(v_i)\xi_i=0$ hold because characters are rational functions. So $n_i\mapsto\xi_i$, $i\ge1$, defines a ring homomorphism $\kappa\colon R_\Q\to H^{2*}(\PP',\Q)$ with $\kappa(n_0)=-\sum_{i\ge1}\xi_i=-c_1(\varpi^*\cO(-K_{\PP_\Sigma}))=-[X]$, where the last equality holds because $X$ does not meet the centre of $\varpi$. For $x\in R_{\Q,3}$ put $\int_Xx:=\int_X\kappa(x)|_X=-\int_{\PP'}\kappa(n_0x)$. This vanishes on $\Ann(n_0)$. It is not $0$, because $\int_X(-n_0)^3=\int_{\PP'}c_1(\varpi^*\cO(-K_{\PP_\Sigma}))^4>0$. The space $\Rbar_{\Q,3}\cong n_0R_{\Q,3}\subset R_{\Q,4}$ has dimension at most $1$, because $\dim R_{\Q,4}=1$ (Step~1 of the proof of Lemma~\I{lem:Rn}, which uses only that the faces of $\cT$ without $0$ triangulate $\partial\Delta$, and the Hilbert series in Proposition~\ref{g:prop:orb-fibre}(a)). So $\int_X\colon\Rbar_{\Q,3}\to\Q$ is an isomorphism, and $\pt$ is defined. As $\kappa(n_i)|_X=c_1(\cO(D_i)|_X)$ for $i\ge1$, the form $\int_X$ does not depend on $\PP'$, and by its second description it does not depend on $X$.

On $U$ there is the Euler sequence $0\to\cO^{N-4}\to\bigoplus_{i\ge1}\cO(D_i)\to T_U\to0$ \cite[Thm.\ 8.1.6]{CLS}, since $U$ is smooth and the $v_i$ span $\R^4$ (completeness is not needed). Moreover $\xi_i|_X=c_1(\cO(D_i)|_X)$. With the normal bundle sequence of $X\subset U$ we get as in Section~\I{ss:chern}
\[
  3!\,\ch_3(T_X)=\Bigl(\sum_{i\ge1}\xi_i^3-\bigl(\textstyle\sum_{i\ge1}\xi_i\bigr)^3\Bigr)\Big|_X=\sum_{i=0}^N\kappa(n_i)^3\big|_X,\qquad c_1(T_X)=0 .
\]
Put $c_3:=\frac13\sum_{i=0}^Nn_i^3$ as above. Hence $c_3(T_X)=2\ch_3(T_X)=\kappa(c_3)|_X$, and $\int_Xc_3=\int_Xc_3(T_X)=\chi$, the topological Euler number. So $c_3=\chi\,\pt$ in $\Rbar_\Q$. This proves the proposition, and it completes the proof of Theorem~\ref{g:thm:orbifold}.
\end{proof}

\subsection{Examples and remarks}\label{g:ss:orb-examples}
(i) \emph{The sextic in $\PP(1,1,1,1,2)$.} Here $\Delta=\conv(u_1,\dots,u_5)$ with $u_1+u_2+u_3+u_4+2u_5=0$, in the lattice generated by the $u_i$. Its lattice points are $0,u_1,\dots,u_5$, so $r=1$ and $\ell=(-6;1,1,1,1,2)$. The simplices have the volumes $2,1,1,1,1$, so $\qq=2$, and the theorem applies to all odd $p$. We have $R_\Q=\Q[N]/(N^5)$ with $n_0=-6N$, $n_1=\dots=n_4=N$, $n_5=2N$, and
\[
  c_3=\tfrac13(-216+4+8)N^3=-68\,N^3,\qquad\int_XN^3=3,\qquad\chi=-204 .
\]
So $\Gam=1-68\,\zeta_p(3)N^3$ on $\Rbar$. In the normalisation of \cite{CdOvS} the coefficient is $\chi\,\zeta_p(3)/Y$ with $Y=3$. The holomorphic period is $\sum_d\frac{(6d)!}{d!^4(2d)!}z^d$. There is one box element, $b=\frac12(\vh_1+\dots+\vh_4)$, with $s'=\{1,2,3,4\}$. As $\Gamma_p(\frac12)^2=\pm1$, Proposition~\ref{g:prop:orb-alpha0}(b) gives $\alpha_0(1_b)=p^2\,1_b$. The hypergeometric operator of Gelfand, Kapranov and Zelevinsky that belongs to $\ell$ has the order $6=V$. It is $2\,(2\theta-1)\circ\mathcal L\circ\theta$ with $\theta=z\,d/dz$ and
\[
  \mathcal L=\theta^4-36z(6\theta+1)(3\theta+1)(3\theta+2)(6\theta+5).
\]
The class $[1]$ is annihilated already by $\mathcal L\circ\theta$, of order $5=\dim R_\Q$. To see this, note first that $J_0$ has no twisted component: for $\lambda=(k+\frac12)\ell$ the element $E(\lambda)$ contains the factor $\gfun(n_0;-6k-3)$ for $k\ge0$ and $\gfun(n_5;2k+1)$ for $k<0$, which is divisible by $n_0$ or $n_5$ and kills $1_b$. So $J_0\in R_K[[z]]$. On $R_K[[z]]$ the operator $2(\theta+N)-1$ is injective, since it multiplies the coefficient of $z^d$ by $2d-1+2N$. By the hypergeometric equation it annihilates $\mathcal L_N(\theta+N)J_0$, where $\mathcal L_N$ is $\mathcal L$ with $\theta$ replaced by $\theta+N$. So this series is $0$, and the claim follows because $\mathcal J$ is injective. The factor $2\theta-1$ belongs to the twisted sector, on which the monodromy around $z=0$ has the eigenvalue $-1$.

(ii) \emph{A quotient of the quintic.} Let $\Delta$ be the simplex of the quintic, $u_1+\dots+u_5=0$, in the lattice generated by the $u_i$ and $\frac15(u_2+2u_3+3u_4+4u_5)$. It has again only the lattice points $0,u_1,\dots,u_5$, all $\qq_s$ are equal to $5$, and $V=25$. Here $X$ is the quotient of a quintic by a free action of $\Z/5$, with $\chi=-40$ and $\int_XN^3=1$. The theorem applies to $p\ne2,5$, and $\chi\,\pt=-40N^3$ is the same element of $\Rbar_\Q$ as for the quintic itself, as it must be.

\begin{remark}\label{g:rem:lattice}
The second example shows that the excluded primes depend on the lattice. The class $\omega$, the operators $\nabla_k$ and the ring $R_\Q$ involve only the lattice $\Lambda_0=\rho(\Z^{N+1})$, and for this lattice the hypothesis on $p$ is weaker. If one replaces $\Z^4$ by the lattice generated by the $v_i$, the polytope is still reflexive with the same lattice points, the volumes $\qq_s$ are divided by $e=[\Z^5:\Lambda_0]$, and the monomials with exponents in $\Lambda_0$ span a direct summand of $S_B$ that is stable under $D_j$, $\DD_i$ and, if $p\nmid e$, under $\alpha$. So for $p\nmid\qq$ the module $H^+$ and its Dwork operator are the same for both lattices, and for the smaller lattice Theorem~\ref{g:thm:orbifold} holds under the weaker condition that $p$ divides none of the $\qq_s/e$. In the example this is the quintic, and $p=5$ is allowed.
\end{remark}

\begin{remark}\label{g:rem:wild}
Let $p$ divide some $\qq_s$. Then the forms $\operatorname{res}_s(\Theta_j)$ are linearly dependent modulo $p$, so the quotient of $e_b\Fp[e_j:j\in s]$ by the $W_j$ has infinite dimension for the box elements $b$ of $s$. Hence $(\cO,0)$ and $(\cO[[y]],y)$ are not regular bases, and the method does not apply at $z=0$. The right-hand side of the formula in Theorem~\ref{g:thm:orbifold}(c) makes sense for every odd $p$. We do not know whether the formula holds for a suitable operator if $p$ divides some $\qq_s/e$.
\end{remark}

\section{Open questions and external results}\label{g:sec:open}

\subsection{Open questions}
\begin{enumerate}
\item \emph{Polytopes without a unimodular triangulation.} Let $\Delta$ be any reflexive polytope of dimension $4$ and $p$ an odd prime that divides none of the volumes $\qq_s$. Is the operator $p^{-1}\alpha$ of Theorem~\ref{g:thm:orbifold} the inverse Frobenius on the toric part of $H^3$? The construction of the family $\cX$ in Section~\ref{g:sec:family} and the map $j$ of Section~\ref{g:sec:ident} use the fan $\Sigma''$ over the faces of $\Delta^*$ and not the triangulation $\cT$ of $\Delta$. What has to be redone is the continuation of $H^+$ to the Teichm\"uller points and the results of Part~I on weights and zeta functions, where \hyp{U2} is used. We expect that this can be done with the methods of Section~\ref{g:sec:orbifold}, and that Theorems~\ref{g:thm:D}--\ref{g:thm:F} hold in this generality. We do not claim it.
\item \emph{Primes that divide a volume.} For these primes the module at $z=0$ is not finitely generated in the way that the method needs (Remark~\ref{g:rem:wild}). Suppose that the answer to question~1 is positive for the other primes. Then the toric part has near $z=0$ a frame $\Tg$ as in Theorem~\ref{g:thm:constant}(b), which does not depend on $p$ and makes sense for all $p$. Let $p$ be an odd prime that divides a volume. Does $p^3\Frf^{-1}$ on the toric part extend to a punctured neighbourhood of $z=0$, and is it still the constant $\Lambda(1+\chi\,\zeta_p(3)\,\pt)$ in this frame?
\item \emph{Several large structure limits.} Different regular triangulations $\cT$ of the same polytope that satisfy \hyp{U} give different points $z=0$ in a compactification of the same parameter torus. One expects that the Frobenius on $\cEp$ does not depend on $\cT$. Indeed two admissible bases are bases of the same lattice $\LL$, so the coordinates are related by $z'=z^M$ with $M\in\mathrm{GL}_r(\Z)$, and $\phi$ is the same endomorphism of the torus; the monomials $a_i$ for the second basis, written in the coordinates $z$, satisfy the conditions of Lemma~\ref{g:lem:section} for the first one, so the two families of Laurent polynomials differ by a translation of the torus; and $\Sigma''$ does not involve $\cT$. The translation extends to $\PP_{\Sigma''}$ and preserves the toric divisors and $\Omega$. So the two families $\cX$ are isomorphic over the open set where both are defined. The Frobenius structures then correspond, if Lemma~\ref{g:lem:rig}(b) holds over this open set; we have stated it only for the sets $U_h$ with $h\in\dd$. Then Theorem~\ref{g:thm:constant} describes the same $F$-isocrystal at all these points. The mirrors $X$ for different $\cT$ have the same Euler number, by Batyrev's formulas \cite[Thm.\ 4.4.2, Cor.\ 4.5.1]{Batyrev}, which involve only $\Delta$. Can one describe the $p$-adic analogue of the connection matrices between the corresponding frames?
\item \emph{The boundary part.} On $\cEb$ the Frobenius is described fibre by fibre by curves (Proposition~\ref{g:prop:Fstable}). What is its limit at $z=0$? The corresponding classes of the mirror are the divisor classes of $X$ that do not come from $\PP_\Sigma$.
\item \emph{Other dimensions.} For $n\neq4$ replace $\hat X$ by a smooth projective compactification $\tilde X$ of $Z$ and $\cEp$ by the image of $H^{n-1}(\tilde X)$ in $H^{n-1}(Z)$, which has the rank $r^+$ by Theorem~\I{thm:alln}. Is $p^{-1}\alpha$ the operator $p^{n-1}F^{-1}$ on this part? Uniqueness holds for all $n$. If the answer is yes, then all odd zeta values $\zeta_p(k)$ with $3\le k\le n-1$ can occur in the constants of geometric Frobenius structures.
\item \emph{The degenerate fibre.} Theorem~\ref{g:thm:constant}(a) extends $p^3\Frf^{-1}$ to a neighbourhood of $z=0$ through Dwork's module. Is the resulting structure at $z=0$ the log-crystalline cohomology of a degenerate fibre? For hypergeometric families with one parameter this is the point of view of \cite{AsakuraHagihara}.
\item \emph{The quantum connection.} The Frobenius structure of \cite{BLP} on the quantum connection of $X$ has the same constant. Since a horizontal isomorphism that respects both structures is determined by its value at $z=0$, Theorem~\ref{g:thm:constant} and the mirror theorem should give an isomorphism of $F$-isocrystals between $\cEp$ and the ambient part of the quantum connection near $z=0$. We have not worked this out.
\item \emph{The prime $2$}, points $\bar z$ with some coordinates $0$, and degenerate fibres such as conifold fibres are not treated, as in Part~I.
\end{enumerate}

\subsection{External results}\label{g:ss:external}
Table~\ref{g:tab:external} lists the results from the literature on which Theorems~\ref{g:thm:D}--\ref{g:thm:H} depend in addition to those listed in Section~10 of Part~I. Standard facts of commutative algebra are not listed.

\begin{table}[!ht]
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}p{.50\textwidth}p{.46\textwidth}@{}}
\toprule
Result & Use\\\midrule
Part I, version 2 & Everywhere\\
Weak completions: noetherian, $\pi$ in the Jacobson radical \cite[2.2, 2.3]{vanderPut}, \cite{Fulton69} & $\Ad\subset\Ab$. Section~\ref{g:ss:rings}\\
Gauss--Manin connections: definition, integrability, base change \cite{KatzOda}, \cite[(4.0)--(4.6)]{Katz70} & Section~\ref{g:ss:dR}\\
Logarithmic de Rham complexes \cite[(8.10.2), (8.10.3)]{Katz70}, \cite[3.1.8, 3.1.11]{HodgeII}; proof in Section~\ref{g:ss:dR} & Cohomology of $\cZ$ and of the complement of $\cZ$. Sections~\ref{g:ss:dR}, \ref{g:sec:ident}\\
Coherent modules with connection are locally free \cite[Prop.\ 8.8]{Katz70} & Constancy of ranks. Section~\ref{g:ss:dR}\\
Residue sequence \cite[(3.1.5.2)]{HodgeII}, \cite{Stacks} & Theorem~\ref{g:thm:ident}\\
Algebraic de Rham cohomology, and Poincar\'e duality for it \cite{Grothendieck66} & Transfer to $\C$. Lemma~\ref{g:lem:rig}, Propositions~\ref{g:prop:split}, \ref{g:prop:Fstable}\\
Class of a line bundle in de Rham and in singular cohomology \cite[(2.2.5.1), (2.2.5.2)]{HodgeII} & Proposition~\ref{g:prop:bounded}\\
Hodge numbers $h^{1,1}(X)$ and $h^{2,1}(X)$ \cite[4.4.2, 4.5.1]{Batyrev} & Corollary~\ref{g:thm:G}\\
Frobenius has integral characteristic polynomials \cite[Thm.\ 1.6]{WeilI} & Proposition~\ref{g:prop:trace}\\
Completed divided power envelopes compute crystalline cohomology \cite[Thm.\ 7.23]{BerthelotOgus} & Section~\ref{g:ss:rigid}\\
Mixed Hodge structures and strictness \cite[2.3.5, 3.2.13, 3.2.17]{HodgeII}; Hodge--Riemann relations; smooth and proper base change (Quoted result~\I{q:hodge}) & Propositions~\ref{g:prop:split}, \ref{g:prop:Fstable}\\
Relative rigid cohomology is an overconvergent $F$-isocrystal; base change maps \cite[3.2, 3.3.3, 4.1.1, 4.1.4]{Tsuzuki03}, \cite[4.3, 8.3.4--8.3.6, 10.2.3, 10.5.2, 10.5.5, 12.2]{ChiarellottoTsuzuki} & Lemma~\ref{g:lem:rig}, hence Theorem~\ref{g:thm:E}(iii)\\
Overconvergent $F$-isocrystals as modules over the dagger algebra \cite{EtesseI,EtesseII,KedlayaFiniteness}; finitely generated modules with connection over it are projective \cite[Lemma 3.3.4]{KedlayaFiniteness} & Lemma~\ref{g:lem:rig}\\
Realisation of relative rigid by relative de Rham cohomology, over $\Zp$ \cite[\S2.4]{AsakuraMiyatani}, \cite[Cor.\ 4.1.7]{EGAIII1} & Lemma~\ref{g:lem:rig}\\
Rigid, crystalline and de Rham cohomology of a lift \cite[Prop.\ 1.8, 1.9]{Berthelot97}, \cite[Thm.\ 4.7]{Berthelot12}, \cite[Cor.\ 3.8]{BhattdeJong}, \cite[Thm.\ 2.4]{Kiehl67} & Lemma~\ref{g:lem:rig}\\
Characteristic polynomials in crystalline and $\ell$-adic cohomology \cite{KatzMessing} & Lemma~\ref{g:lem:rig}, Proposition~\ref{g:prop:Fstable}(b)\\
Toric varieties: sections and vanishing for nef divisors \cite[4.3.3, 9.2.3]{CLS}, logarithmic forms \cite[\S5]{BatyrevCox} & Lemma~\ref{g:lem:laplace-iso}\\
Flat with smooth fibres implies smooth \cite[17.5.1]{EGAIV4} & Proposition~\ref{g:prop:family}\\
Toric varieties: smooth refinements, Euler sequence \cite[11.1.9, 8.1.6]{CLS}; Bertini's theorem \cite[Thm.\ 4.1]{KollarPairs} & Proposition~\ref{g:prop:orb-euler}\\
\bottomrule
\end{tabular}
\medskip
\caption{External results}\label{g:tab:external}
\end{table}

The references \cite{Batyrev93,BaldassarriChiarellotto,MonskyWashnitzer} were not accessible to us. The first is cited for attribution, the second in a remark, and the third for a definition that is also in \cite{vanderPut}. No proof depends on them.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}